\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\DeclareFieldFormat{url}{\href{#1}{online}}

\newcommand{\rev}{def664d26651ddedf5e1630999b1272d18119af3ef8a6658285babaff447a76d}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\one}{\mathbf 1}
\newcommand{\cj}[1]{\overline{#1}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\phase}{phase}
\DeclareMathOperator{\dist}{d}

\newcommand{\Qbt}[2]{\mathcal Q_{#1}(#2)}
\newcommand{\Cfg}[2]{\mathcal C_{#1}(#2)}
\newcommand{\Hil}[2]{\mathcal H_{#1}(#2)}
\newcommand{\qon}[1]{Q(#1)}
\newcommand{\rd}[2]{\rho_{#2}(#1)}
\newcommand{\SX}[2]{S_{#2}(#1)}
\newcommand{\dfct}[2]{\delta(#1;#2)}
\newcommand{\amp}[2]{\mathrm{amp}_{#1}(#2)}
\newcommand{\ext}[2]{E_{#1}(#2)}
\newcommand{\rz}[2]{Z_{#1,#2}}
\newcommand{\Zrep}{\mathcal Z}
\newcommand{\rg}[3]{H^{#2}_{#1}(#3)}
\newcommand{\nml}{\mathrm h}
\newcommand{\csq}[1]{\mathcal S_{#1}}

\newcommand{\om}{\omega}
\newcommand{\cpl}{\zeta_{+}}
\newcommand{\cmi}{\zeta_{-}}
\newcommand{\swr}{q}
\newcommand{\Zom}{Z_{\omega}}
\newcommand{\Mk}{M}
\newcommand{\pj}{\varpi}
\newcommand{\wex}[1]{w_{#1}}
\newcommand{\lbf}[1]{v_{#1}}
\newcommand{\rbf}[1]{v'_{#1}}
\newcommand{\Fpr}[1]{F_{#1}}
\newcommand{\bco}[1]{c_{#1}}
\newcommand{\btot}[1]{Q_{#1}}
\newcommand{\rco}[1]{r_{#1}}
\DeclareMathOperator{\bsum}{bs}
\newcommand{\nds}{n}
\newcommand{\eb}[1]{\varepsilon_{#1}}

\DeclareMathOperator{\pair}{pair}
\DeclareMathOperator{\brep}{rep}
\DeclareMathOperator{\blk}{blk}
\DeclareMathOperator{\cs}{cs}
\DeclareMathOperator{\ci}{ci}
\DeclareMathOperator{\cq}{cq}
\DeclareMathOperator{\lfac}{fac}
\DeclareMathOperator{\lat}{Lat}
\DeclareMathOperator{\lowb}{low}
\DeclareMathOperator{\upb}{up}
\DeclareMathOperator{\lpat}{lab}
\DeclareMathOperator{\wt}{wt}
\newcommand{\bell}[2]{b_{#1,#2}}
\newcommand{\crv}[2]{\chi_{#1,#2}}
\newcommand{\mv}[2]{m_{#1}(#2)}
\newcommand{\Bv}{\mathcal B}
\DeclareMathOperator{\gidx}{Idx}
\DeclareMathOperator{\grid}{Grid}
\DeclareMathOperator{\gsc}{sc}
\newcommand{\rotK}[2]{K_{#1,#2}}
\newcommand{\rotU}[2]{U_{#1,#2}}
\newcommand{\rang}{\vartheta}
\newcommand{\gen}{\mathsf A}
\DeclareMathOperator{\bfam}{Fam}
\DeclareMathOperator{\bmat}{Mat}
\DeclareMathOperator{\bint}{Int}

\title{Arbitrary finite-replica phases for uniformly A1-admissible lattice states}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Arbitrary finite-replica phases for A1-admissible lattice states}

\hypersetup{
  pdftitle={Arbitrary finite-replica phases for uniformly A1-admissible lattice states},
  pdfauthor={Yifeng Li},
  pdfsubject={For a vector psi on the qubits of a finite volume Lambda in Z\textasciicircum 2, finite regions A, B, C and real a, b > 0, let Z\_\{a,b\}(psi; A, B, C) be the inner product of psi with (rho\_\{A u B\}\textasciicircum a x 1)(rho\_\{B u C\}\textasciicircum b x 1) psi; for a unit vector this is the expectation value of rho\_\{AB\}\textasciicircum a rho\_\{BC\}\textasciicircum b, whose phase Gass and Levin proposed as a probe of the chiral central charge. We construct families of unit vectors on the boxes \{0, ..., 100L - 1\}\textasciicircum 2 that are uniformly A1-admissible, in a form of Yang's condition for finite volumes: 0 <= S\_\{BC\} + S\_\{CD\} - S\_B - S\_D <= p(|C|) e\textasciicircum\{-c l\} for all pairwise disjoint regions B, C, D and every l at most the distance from C to the sites of the volume outside B u C u D. For each eta > 0, one reference family R and a fixed number k(eta) of qubits per site suffice: for every continuous map f from [eta, infinity)\textasciicircum 2 to the unit circle there is a family Psi, connected to R by an A1-preserving quasi-local unitary path, such that the phases of Z\_\{a,b\} of Psi converge to f uniformly on compact sets. The overlaps of R are positive, and adjoining one prescribed site to A makes those of Psi positive exactly. On each box the generator of the path is a single term acting on the whole box, the generator of a rotation by an exponentially small angle; one choice of the families is exponentially close in norm and has exponentially small overlaps. At integer replica numbers the construction realises arbitrary tables of limiting phases with 26 qubits per site. The results are formalised in Lean 4.},
  pdfkeywords={finite-replica phases, Renyi-like entanglement probe, A1 condition, entanglement bootstrap, uniformly A1-admissible states, quasi-local unitary paths, quantum spin systems, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For a vector $\psi$ on the qubits of a finite volume $\Lambda\subset\Z^2$, finite regions $A,B,C$
and real $a,b>0$, let
$\rz ab(\psi;A,B,C)=\ip{\psi}{(\rho_{A\cup B}^a\otimes\one)(\rho_{B\cup C}^b\otimes\one)\psi}$;
for a unit vector this is the expectation value of $\rho_{AB}^a\rho_{BC}^b$, whose phase Gass and
Levin proposed as a probe of the chiral central charge. We construct families of unit vectors on
the boxes $\Lambda_L=\{0,\dots,100L-1\}^2$ that are uniformly A1-admissible, in a form of Yang's
condition for finite volumes: $0\le S_{BC}+S_{CD}-S_B-S_D\le p(\card C)e^{-c\ell}$ for all
pairwise disjoint regions $B,C,D$ and every $\ell$ at most the distance from $C$ to the sites of
the volume outside $B\cup C\cup D$. For each $\eta>0$, one reference family $R$ and a fixed number $k(\eta)$ of
qubits per site suffice: for every continuous map $f$ from $[\eta,\infty)^2$ to the unit circle
there is a family $\Psi$, connected to $R$ by an A1-preserving quasi-local unitary path, such that
the phases of $\rz ab$ of $\Psi$ converge to $f$ uniformly on compact sets. The overlaps of $R$
are positive, and adjoining one prescribed site to $A$ makes those of $\Psi$ positive exactly. On
each box the generator of the path is a single term acting on the whole box, the generator of a
rotation by an exponentially small angle; one choice of the families is exponentially close in
norm and has exponentially small overlaps. At integer replica numbers the construction realises
arbitrary tables of limiting phases with $26$ qubits per site. The results
are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

For a pure state of a two-dimensional system, three regions $A$, $B$, $C$ and real numbers $a,b>0$,
Gass and Levin consider the phase
$\omega_{a,b}=\langle\rho_{AB}^a\rho_{BC}^b\rangle/\abs{\langle\rho_{AB}^a\rho_{BC}^b\rangle}$ of the
expectation value of a product of real powers of two reduced density matrices
\cite[eq.~(3), p.~1]{GassLevin2026RenyiLike}. They propose the value
$\exp\bigl(-\frac{\pi i}{12}\,\nu(a,b)\,c_-\bigr)$, with
$\nu(a,b)=\frac a{a+1}+\frac b{b+1}-\frac{a+b}{a+b+1}$ and $c_-$ the chiral central charge, which
they derive for free fermions and string nets \cite[eq.~(5), p.~1]{GassLevin2026RenyiLike}, and
they show that $\omega_{a,b}=1$ for every pure state supported on only three of the four regions
$A$, $B$, $C$ and the complement of $A\cup B\cup C$ \cite[eq.~(8), p.~2]{GassLevin2026RenyiLike}.
They state that there are fine-tuned gapped Hamiltonians whose ground states violate the proposed
value, the model of \cite{GassLevin2024Spurious} being such an example
\cite[p.~2 and note~{[17]}, p.~14]{GassLevin2026RenyiLike}, and that the most optimistic scenario is
that the value holds for generic gapped ground states \cite[p.~2]{GassLevin2026RenyiLike}.

Yang calls a family of pure states on closed lattices uniformly A1-admissible if there are $c_0>0$
and a polynomial $p_1$ such that $0\le S(BC)+S(CD)-S(B)-S(D)\le p_1(\card C)e^{-c_0\ell}$ for every
region $C$ with an annular neighbourhood split into regions $B$ and $D$, where $\ell$ is the
characteristic length of the configuration, uniformly in the system size, position, shape and scale
\cite[Definition~2.6, p.~9, eq.~(2.20)]{Yang2026ModularCommutator}. He defines quasi-local unitary
paths by a decay norm of their generators \cite[Definition~3.4, p.~17,
eq.~(3.41)]{Yang2026ModularCommutator}, calls such a path A1-preserving if it and all its spatial
truncations, applied forwards and backwards, map uniformly A1-admissible families to uniformly
A1-admissible families \cite[Definition~3.7, p.~19]{Yang2026ModularCommutator}, and calls two
families equivalent if one A1-preserving path maps one to the other
\cite[Definition~3.9, p.~20]{Yang2026ModularCommutator}. In Section~5.2.1 he asks two questions
about the finite-replica phases $\omega_{a,b}$ \cite[pp.~41--42]{Yang2026ModularCommutator}. The
first is whether small local A1 violations imply a quantitative deformation invariance of
$\log\omega_{a,b}$ at fixed replica number, and whether this can be combined with trace-norm
continuity into a conditional phase-invariance theorem; he observes that a small absolute error in
the overlap need not give a small error in $\log\omega_{a,b}$ when the overlap is small, so that such
a theorem would require relative-error control or lower bounds on the magnitude of the overlap,
uniformly over the deformations considered \cite[p.~41]{Yang2026ModularCommutator}. The second is
whether a nontrivial finite-replica phase forces a quantitative lower bound on the local A1
violation \cite[pp.~41--42]{Yang2026ModularCommutator}.

In the finite-volume setting of \cref{sec:intro-results}, adding one site to $A$ moves the phase of
one uniformly A1-admissible family at every pair $(a,b)$ of a compact subset of $[\eta,\infty)^2$,
for any fixed $\eta>0$, by almost $2$ for all
large volumes (\cref{cor:not-invariant}(b) and~(c)), so no bound on this change that tends to zero
with the size follows from uniform A1-admissibility alone. The limiting phases are not invariant under the
A1-preserving quasi-local paths of this setting either (\cref{cor:not-invariant}(a)): within one
phase they can approximate any prescribed continuous function of $(a,b)$ (\cref{thm:main}). For a
target with $f(a,b)\ne1$ at a pair $(a,b)\in[\eta,\infty)^2$, the families of \cref{cor:joint} have phases at $(a,b)$
that tend to $f(a,b)$, while their A1 defects are at most $(4e^2\card C+C_\eta)e^{-c_\eta\ell}$ with
constants $c_\eta>0$ and $C_\eta$ that depend on $\eta$ only.

\subsection{Setting and main results}\label{sec:intro-results}

The definitions are those of \cref{sec:defs}; the geometry is stated explicitly, on finite volumes
of $\Z^2$ rather than on closed lattices. A volume is a finite set $\Lambda\subset\Z^2$ with the
distance $\dist(x,y)=\abs{x_1-y_1}+\abs{x_2-y_2}$, and with $k$ qubits per site its vectors are the
functions on the configurations $\Lambda\times\nset k\to\{0,1\}$ (\cref{def:sites}). For a vector
$\psi$ and a finite $X\subset\Z^2$, $\rd\psi X$ is the partial trace of
$\ket\psi\langle\psi\rvert$ onto the qubits on the sites of $X\cap\Lambda$, $\SX\psi X$ is its von
Neumann entropy in bits, and $\dfct\psi{B,C,D}=\SX\psi{B\cup C}+\SX\psi{C\cup D}-\SX\psi B-\SX\psi D$
is the A1 defect (\cref{def:reduced}). A family assigns a vector to every volume, and it is
uniformly A1-admissible on a set $I$ of volumes if its vectors on $I$ are unit vectors and there
are $c_0>0$ and a real polynomial $p$ with $0\le\dfct{\psi_\Lambda}{B,C,D}\le p(\card C)e^{-c_0\ell}$
for every $\Lambda\in I$, all pairwise disjoint $B,C,D\subseteq\Lambda$ and every real $\ell\ge0$
that is at most the distance from every site of $C$ to every site of $\Lambda\setminus(B\cup C\cup
D)$ (\cref{def:admissible}). The replica overlap is
\[
\rz ab(\psi;A,B,C)=\bigl\langle\psi,\ (\rd\psi{A\cup B}^a\otimes\one)(\rd\psi{B\cup C}^b\otimes\one)\,\psi\bigr\rangle
\]
(\cref{def:overlap}); for a unit vector $\psi$ it is the expectation value in $\psi$ of
$\rho_{A\cup B}^a\rho_{B\cup C}^b$, the quantity whose phase is $\omega_{a,b}$ in
\cite[eq.~(3)]{GassLevin2026RenyiLike}, and $\phase(z)=z/\abs z$ with $\phase(0)=0$. An interaction
assigns to every volume $\Lambda$, every $s\in\R$ and every finite $Z\subset\Z^2$ a matrix
$\Phi_\Lambda(s,Z)$, and its propagators are the solutions of $U'(s)=-i\rg\Lambda Ds\,U(s)$ on
$[0,1]$ with $U(0)=\one$, where $\rg\Lambda Ds=\sum_{Z\subseteq D}\Phi_\Lambda(s,Z)$
(\cref{def:interaction}). Quasi-locality asks for Hermitian terms supported on $Z$, continuous in
$s$, with
\[
(1+\dist(x,y))^p\sum_{\substack{Z\subseteq\Lambda\\x,y\in Z}}\nrm{\Phi_\Lambda(\sigma(Z),Z)}
\]
bounded uniformly in $\Lambda$, $x,y\in\Lambda$ and the times $\sigma(Z)\in[0,1]$, for every $p>2$
(\cref{def:quasilocal}); this follows the decay norm of \cite[Definition~3.4,
eq.~(3.41)]{Yang2026ModularCommutator} with $d_g=2$. A1-preservation asks that all propagators of
all truncations $\rg\Lambda{D(\Lambda)}{\cdot}$, $D(\Lambda)\subseteq\Lambda$, and their adjoints
map every uniformly A1-admissible family, indexed by any set of volumes, to uniformly A1-admissible
families at every time $s\in[0,1]$ (\cref{def:preserving}), and two families are in the same phase
on $I$ if both are uniformly A1-admissible on $I$ and one quasi-local A1-preserving interaction has
propagators on every volume, and every family $U$ of such propagators satisfies
$\ket{U_\Lambda(1)\psi_\Lambda}\langle U_\Lambda(1)\psi_\Lambda\rvert=\ket{\varphi_\Lambda}\langle\varphi_\Lambda\rvert$
for every $\Lambda\in I$ (\cref{def:samephase}).

The volumes of the main results are the boxes $\Lambda_L=\{0,\dots,100L-1\}^2$, $L\ge1$; the
regions $A_L$, $B_L$, $C_L$ are the left half, the lower right quarter and the upper right quarter
of the central square $\csq L=\{45L,\dots,55L-1\}^2$, and $P_L=(45L-1,50L)$ is the left edge
neighbour of $A_L$. These objects and the number $k(\eta)$ of qubits per site are defined in the
opening of \cref{thm:main}. Throughout, $I=\{\Lambda_{L+1}:L\in\N\}$. We state first the corollary
on integer replica numbers, then the theorem it follows from and its general form.

\needspace{12\baselineskip}
\begin{corollary}\label{cor:integer}
Let $g\colon\N\times\N\to\C$ satisfy $\abs{g(x)}=1$ for every $x\in\N\times\N$. Then there are
families $R$ and $\Psi$ with $28$ qubits per site that are in the same phase on $I$ and satisfy:
\begin{enumerate}[label=(\arabic*)]
\item for all integers $\alpha,\beta\ge1$,
$\phase\bigl(\rz\alpha\beta(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)\to g(\alpha,\beta)$ as $L\to\infty$;
\item for every $L\ge1$ and all integers $\alpha,\beta\ge1$, the numbers
$\rz\alpha\beta(R_{\Lambda_L};A_L,B_L,C_L)$ and
$\rz\alpha\beta(\Psi_{\Lambda_L};A_L\cup\{P_L\},B_L,C_L)$ have imaginary part $0$ and positive
real part.
\end{enumerate}
\end{corollary}
% Lean: integerReplicaPhases, exists_continuous_circle_extension, pi_lt_fourteen_mul_arg (B0122/Lattice/MainTheorem.lean), cor_integer_replica_phases (P0040/Theorems.lean)

The map $g$ is arbitrary: no regularity in $(\alpha,\beta)$ is assumed, and the number of qubits
per site does not depend on $g$; by \cref{cor:minimal}, $26$ qubits per site suffice. The proof is in \cref{sec:assembly}. In concurrent work, Gladden
proves that for every finite set of distinct ordered pairs of positive integers, all prescribed
real lifts of the phases on it and a prescribed modular commutator, there is one pure ground state
of a two-dimensional local Hamiltonian with finite local dimension, bounded interaction range and
gap $2$, in the finite-depth-local-unitary phase of a product state, that takes exactly these
values at every radius of a fixed sequence of expanding centred squares partitioned by three fixed
wedges, the local dimension depending on the target but not on the radius
\cite[Theorem~1, p.~2]{Gladden2026FiniteTranscripts}; he also realises finitely many prescribed
real derivatives of the lifted phases in positive real replica indices \cite[Theorem~8, p.~6, and
App.~B]{Gladden2026FiniteTranscripts}, and he states that his construction does not establish
Yang's uniform approximate-Markov conditions \cite[Sec.~6.3, p.~6]{Gladden2026FiniteTranscripts}.

\begin{theorem}\label{thm:main}
For $L\in\N$ let $\Lambda_L=\{x\in\Z^2 : 0\le x_1<100L,\ 0\le x_2<100L\}$ be the box, let
$\csq L=\{x\in\Lambda_L : 45L\le x_1<55L,\ 45L\le x_2<55L\}$ be its central square, let
\[
A_L=\{x\in\csq L : x_1<50L\},\quad
B_L=\{x\in\csq L : x_1\ge50L,\ x_2<50L\},\quad
C_L=\{x\in\csq L : x_1\ge50L,\ x_2\ge50L\},
\]
and let $P_L=(45L-1,50L)\in\Z^2$. For $\eta\in\R$ put
\[
r_\eta=\Bigl(\frac{1-3^{-\eta}}{1+3^{-\eta}}\Bigr)^2,\qquad
\theta_\eta=\sqrt{\frac{\frac34\,r_\eta^2}{1-r_\eta+r_\eta^2}},\qquad
k(\eta)=2\Bigl(\Bigl\lfloor\frac\pi{\theta_\eta}\Bigr\rfloor+1\Bigr)\in\N,
\]
with the floor of \cref{sec:conventions}. The number $k(1)$ equals $28$. Let $\eta>0$, and let
$f\colon\R\times\R\to\C$ be continuous on $[\eta,\infty)^2$ with $\abs{f(x)}=1$ for every
$x\in[\eta,\infty)^2$. Then there are families $R$ and $\Psi$ with $k(\eta)$ qubits per site such
that:
\begin{enumerate}[label=(\arabic*)]
\item $R$ and $\Psi$ are in the same phase on $I$;
\item for every $L\ge1$ and all real $a,b>0$, $\rz ab(R_{\Lambda_L};A_L,B_L,C_L)$ has imaginary
part $0$ and positive real part;
\item for every compact $K\subseteq[\eta,\infty)^2$ and every $\varepsilon>0$ there is $L_0\in\N$
such that for every $L\ge L_0$ and every $(a,b)\in K$,
\[
\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\ne0\qquad\text{and}\qquad
\bigl\lvert\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)-f(a,b)\bigr\rvert\le\varepsilon;
\]
\item for every $L\ge1$ and all real $a,b>0$, $\rz ab(\Psi_{\Lambda_L};A_L\cup\{P_L\},B_L,C_L)$
has imaginary part $0$ and positive real part.
\end{enumerate}
\end{theorem}
% Lean: box, centralSquare, leftHalf, lowerRightQuarter, upperRightQuarter, leftEdgeNeighbour, qubitsPerSite, Statements.UniformA1PhaseApproximation (B0122/Statements/Main.lean), uniformA1PhaseApproximation, qubitsPerSite_eq, qubitsPerSite_one (B0122/Lattice/MainTheorem.lean), R0296 (B0122/Verify.lean), thm_main, thm_qubitsPerSite_one, thm_phase_approximation (P0040/Theorems.lean)

Thus the overlaps of the reference family $R$ are positive real numbers, those of $\Psi$ have the
prescribed phases $f(a,b)$ in the limit, uniformly on compact subsets of $[\eta,\infty)^2$, and
those of $\Psi$ for the region $A_L\cup\{P_L\}$ are again positive real numbers. The proof is in
\cref{sec:assembly}. Constant targets in \cref{thm:main}, and in \cref{cor:close} for (d) and (e),
give the following corollary: the phase at a pair $(a,b)$
is not an invariant of the relation of \cref{def:samephase}, adding the site $P_L$ to $A_L$ moves
it by almost $2$ while the families stay in one phase, and the vectors of two families in the same
phase can be arbitrarily close while their phases at $(a,b)$ differ by almost $2$.

\begin{corollary}\label{cor:not-invariant}
\begin{enumerate}[label=(\alph*)]
\item Let $\eta>0$, let $a,b\in\R$ with $a\ge\eta$ and $b\ge\eta$, and let $u\in\C$ with
$\abs u=1$. Then there are families $R$ and $\Psi$ with $k(\eta)$ qubits per site that are in the
same phase on $I$ and satisfy $\phase\bigl(\rz ab(R_{\Lambda_L};A_L,B_L,C_L)\bigr)=1$ for every
$L\ge1$ and $\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)\to u$ as $L\to\infty$.
\end{enumerate}
Let $\eta>0$. There are families $R$ and $\Psi$ with $k(\eta)$ qubits per site that are in the same
phase on $I$ and satisfy:
\begin{enumerate}[label=(\alph*),resume]
\item $\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L\cup\{P_L\},B_L,C_L)\bigr)=1$ for every $L\ge1$ and
all real $a,b>0$;
\item for every compact $K\subseteq[\eta,\infty)^2$ and every $\varepsilon>0$ there is $L_0\in\N$
such that for every $L\ge L_0$ and every $(a,b)\in K$, writing
$p=\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)$ and
$p'=\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L\cup\{P_L\},B_L,C_L)\bigr)$,
\[
\abs{p-(-1)}\le\varepsilon\qquad\text{and}\qquad\bigl\lvert\abs{p'-p}-2\bigr\rvert\le\varepsilon.
\]
\end{enumerate}
Let $a,b\in\R$ with $a>0$ and $b>0$.
\begin{enumerate}[label=(\alph*),resume]
\item There are $k\in\N$ and families $R$ and $\Psi$ with $k$ qubits per site that are in the same
phase on $I$ and satisfy $\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}^2\to0$ as $L\to\infty$,
$\phase\bigl(\rz ab(R_{\Lambda_L};A_L,B_L,C_L)\bigr)=1$ for every $L\ge1$, and
$\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)\to-1$ as $L\to\infty$.
\item For every $\varepsilon>0$ there are $k\in\N$, families $R$ and $\Psi$ with $k$ qubits per site
that are in the same phase on $I$, and $L\ge1$ such that $\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}\le
\varepsilon$ and
\[
\bigl\lvert\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)
-\phase\bigl(\rz ab(R_{\Lambda_L};A_L,B_L,C_L)\bigr)\bigr\rvert\ge2-\varepsilon.
\]
\end{enumerate}
\end{corollary}
% Lean: cor_phase_not_invariant, tendsto_phase_singleton, phase_eq_one_of_pos (P0040/Corollaries.lean), thm_phase_approximation (P0040/Theorems.lean), cor_added_site_flip, norm_one_sub_neg_one (P0040/Corollaries.lean), norm_phase_of_ne_zero (B0122/Analysis/BranchEstimates.lean), cor_phase_discontinuity, cor_phase_discontinuity_eps, two_rpow_neg_eq_pow, cor_distance_to_reference (P0040/Corollaries.lean)

\begin{proof}
A complex number $z$ with $\Im z=0$ and $\Re z>0$ is the real number $\abs z$, so $\phase(z)=1$.
(a) Apply \cref{thm:main} to $\eta$ and the constant map $f\equiv u$. Since $a,b\ge\eta>0$,
conclusion (2) gives the phase $1$ for $R$, and conclusion (3) for the compact set $\{(a,b)\}$ and
every $\varepsilon>0$ gives the convergence to $u$. (b), (c) Apply \cref{thm:main} to $f\equiv-1$;
(b) is conclusion (4). Given $K$ and $\varepsilon$, let $L_0'$ be the number of conclusion (3) and
$L_0=\max(L_0',1)$. For $L\ge L_0$ and $(a,b)\in K$ the overlap is nonzero, so $\abs p=1$, and
$\abs{p+1}\le\varepsilon$; by (b), $p'=1$, and $2=\abs{1-(-1)}\le\abs{1-p}+\abs{p+1}$ together with
$\abs{1-p}\le1+\abs p=2$ gives $2-\varepsilon\le\abs{p'-p}\le2$. (d) Put $\eta=\min(a,b)>0$,
$\kappa=2\eta/(1+2\eta)$ and $r=2^{-\kappa/10}\in(0,1)$, so that $2^{-\kappa L/10}=r^L$.
\Cref{cor:close} for $\eta$, $N=\fl{\pi/\theta_\eta}+1$ and $f\equiv-1$ gives families with
$k(\eta)$ qubits per site that satisfy conclusions (1) to (4) of \cref{thm:main} and $\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}^2\le2Lr^L\to0$; the two statements on
the phases follow as in (a) with $u=-1$, since $a,b\ge\eta$. (e) Take the families of (d) and fix
$L\ge1$ with $\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}^2\le\varepsilon^2$ and $\abs{p+1}<\varepsilon$,
where $p=\phase\bigl(\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)$. The phase of
$\rz ab(R_{\Lambda_L};A_L,B_L,C_L)$ is $1$, and $2\le\abs{1-p}+\abs{p+1}$ gives
$\abs{p-1}\ge2-\varepsilon$.
\end{proof}

The relation of \cref{def:samephase} is realised in the proofs by an interaction of a special form,
which the following remark records.

\begin{remark}\label{rem:single-term}
In the proof of \cref{thm:general}, which gives \cref{thm:main}, the interaction is the box
interaction $\Phi=\bint(\gen)$ of \cref{def:box-families}. On a box $\Lambda_L$ its only term that
can be nonzero is the one with $Z=\Lambda_L$, which is $\gen_L=\rang_L\,\rotK{R_{L,N}}{v_L}$, and on
a volume that is not a box this term is $0$ (\cref{def:box-families,def:phase-families} and
\cref{lem:box-families}(b)). Hence for every volume $\Lambda$ and every finite $D\subset\Z^2$ the
restricted generator $\rg\Lambda Ds$ is $0$ unless $\Lambda\subseteq D$
(\cref{lem:box-families}(d)); every truncation to a set $D(\Lambda)\subseteq\Lambda$ with
$D(\Lambda)\ne\Lambda$ is the zero generator. The families depend on the volume, and on
$\Lambda_L$ the generator acts on the entire box: every propagator of the untruncated generator
maps $R_{L,N}$ to $\Psi_L$ at time $1$, a rotation by the angle $\rang_L$ in the plane spanned by
$R_{L,N}$ and the tail direction $v_L$ (steps (c) and~(d) of the proof in \cref{sec:assembly}). With
$\kappa=2\eta/(1+2\eta)$ and $r=2^{-\kappa/10}$, the squared norm $Q_L$ of the tail $T_L$ is
bounded by $L\,r^L$, and the tail occurs in the phase vector $\Psi_L$ only for $L\ge L_0$
(\cref{def:phase-families}). The angles satisfy $0\le\rang_L$ and $\rang_L^2\le4L\,r^L$ (steps (a)
and~(b) of the proof in \cref{sec:assembly}), the term satisfies $\nrm{\gen_L}\le\rang_L$ and
$\nrm{\gen_L}^2\le4L\,r^L$ in the operator norm, and for every $n\in\N$ the numbers
$(1+200L)^n\rang_L$ are bounded in $L$ (step (g) there). By \cref{cor:joint}, the families of
\cref{thm:main} can be chosen with $\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}^2\le2L\,2^{-\kappa L/10}$
for every $L\in\N$. Yang's definition of a quasi-local unitary path constrains the terms of the
generator, beyond Hermiticity, support and continuity, only through the decay norm (3.41)
\cite[Definition~3.4, p.~17]{Yang2026ModularCommutator}.
\end{remark}
% Lean: boxInteraction, boxMatrix_box, boxMatrix_of_not_box, restrictedGenerator_boxInteraction (B0122/Lattice/BoxFamily.lean), phaseVector, phaseGenerator, branchTotal_le_pow, rotationAngle_bounds, rotationAngle_decay, isRotationFamily_phaseGenerator, propagator_mulVec_referenceVector (B0122/Lattice/PhaseFamilies.lean), star_tail_dotProduct (B0122/Lattice/Superposition.lean), norm_rotationGenerator_le (B0122/Analysis/RotationBounds.lean), norm_phaseGenerator_le (P0040/Rotation.lean), cor_distance_to_reference (P0040/Corollaries.lean)

\Cref{thm:main} is the case $N=\fl{\pi/\theta_\eta}+1$ of the following theorem, in which the number
of qubits per site is $2N$ for any $N$ that satisfies an argument bound. Here
$\Zom(a,b)=\cpl(a)\cpl(b)+\om\,\cmi(a)\cmi(b)$ with $\om=-\frac12+\frac{\sqrt3}2i$ and
$\zeta_\pm(t)=(2^{-t}\pm6^{-t})/2$ (\cref{def:scalars}).

\begin{theorem}\label{thm:general}
Let $\eta>0$, let $N\in\N$ with $N\ge1$ and $\pi<N\arg\Zom(a,b)$ for all real $a,b\ge\eta$, and
let $f\colon\R\times\R\to\C$ be continuous on $[\eta,\infty)^2$ with $\abs{f(x)}=1$ for every
$x\in[\eta,\infty)^2$. Then there are families $R$ and $\Psi$ with $2N$ qubits per site that
satisfy conclusions (1) to (4) of \cref{thm:main}, with $2N$ in place of $k(\eta)$.
\end{theorem}
% Lean: exists_phase_families, projective_sum_ge (B0122/Lattice/MainTheorem.lean), cubeRootOverlap (B0122/Analysis/CubeRootOverlap.lean), gridFamily, tailDirection, rotationAngle, phaseVector, phaseGenerator, card_gridFamily_le, branchTotal_le_pow, tailVector_eq_zero, rotationAngle_bounds, star_tailDirection_dotProduct, isRotationFamily_phaseGenerator, propagator_mulVec_referenceVector, uniformlyA1Admissible_reference, isHermitian_real_smul_rotationGenerator, isQuasiLocal_of_isRotationFamily, rotationAngle_decay (B0122/Lattice/PhaseFamilies.lean), kappa, blockCount, PhaseFamilies, qubitsPerSite_eq_blockCount, kappa_pos, kappa_lt_one, kappa_le, blockCount_spec, one_le_blockCount, explicit_families, explicit_families_qubitsPerSite (P0040/Families.lean), thm_general (P0040/Theorems.lean)

The proof is in \cref{sec:assembly}; \cref{cor:integer} is the case $\eta=1$, $N=14$, with a
continuous extension of $g$ to $\R\times\R$. For $N\le3$ the hypothesis of \cref{thm:general}
holds for no $\eta>0$, since $\arg\Zom(a,b)<\pi/3$ for all $a,b>0$.
% Lean: arg_one_add_mul_lt_pi_div_three, arg_cubeRootOverlap_lt_pi_div_three, general_hypothesis_fails (P0040/Theorems.lean)

\Cref{sec:consequences} proves further properties of the constructed families, with
$\kappa=2\eta/(1+2\eta)$. For each $\eta>0$ one reference family $R$ serves all targets $f$, and for
every $f$ one family $\Psi$ satisfies conclusions (1) to (4) of \cref{thm:main} together with
$\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}^2\le2L\,2^{-\kappa L/10}$ for every $L$,
$\abs{\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)}\le(1+L)\,2^{-\kappa L(1+a+b)/10}$ for every $L\ge1$ and
all $a,b\ge\eta$, and explicit constants of A1-admissibility: the A1 defect of $R_{\Lambda_L}$ is at
most $4e^2\card C\,e^{-\ell}$, and that of $\Psi_{\Lambda_L}$ is at most
$(4e^2\card C+C_\eta)e^{-c_\eta\ell}$ with $c_\eta=\kappa\log2/16000$ and a constant $C_\eta$ that
depends on $\eta$ only (\cref{cor:joint}); the three bounds hold also for the families of
\cref{thm:general}, with a constant $C_{\eta,N}$ in place of $C_\eta$
(\cref{cor:close,cor:small-overlap,cor:rate}). The number of qubits per site
satisfies $k(\eta)\ge8$, is nonincreasing in $\eta>0$, equals $8$ for $\eta\ge29/10$, and
$\eta^2k(\eta)\to16\pi/(\sqrt3(\log3)^2)$ as $\eta\to0^+$ (\cref{cor:size-k}). The conclusions of
\cref{thm:main} hold also with $2(\fl{\pi/\alpha_\eta}+1)$ qubits per site, where
$\alpha_\eta=\arctan\bigl(\sqrt3r_\eta/(2-r_\eta)\bigr)$ is the least value of $\arg\Zom$ on
$[\eta,\infty)^2$; this number is $26$ for $\eta=1$ (\cref{cor:minimal}). Finally, the entropies of the reference vectors count the bonds that a region
cuts, and their A1 defects vanish for pairwise disjoint $B,C,D$ whenever $2\le\ell\le\dist(x,y)$
for all $x\in C$ and $y\in\Lambda_L\setminus(B\cup C\cup D)$ (\cref{prop:reference-defect}(g)
and~(h)).

\subsection{Earlier and concurrent work}\label{sec:intro-earlier}

\paragraph{Yang's results on the modular commutator.} Yang proves that the modular commutator $J$
is approximately invariant under deformations of the regions, among them the move that enlarges
$A$ at its end \cite[Theorem~2.9, pp.~10--11, and Fig.~3(a)]{Yang2026ModularCommutator}; in
\cref{cor:not-invariant}(b) and~(c) the region $A_L$ is enlarged by the single site $P_L$. He proves that along an A1-preserving quasi-local unitary path the change of $J$ between
topology- and orientation-equivalent response partitions inside and outside a bubble is bounded
\cite[Theorem~3.11, p.~21]{Yang2026ModularCommutator}, and that, for fixed on-site dimension,
two-dimensional response partitions of scale $\ell$, polynomially many deformation moves, bubbles of
radius at least a fixed multiple of $\ell$ and existing thermodynamic response limits, equivalent
families have the same topological value of $J$ \cite[Corollary~3.13, p.~23]{Yang2026ModularCommutator}.
He shows that the cluster-chain examples of spurious modular commutators have A1 defects that do not
decay with the system size \cite[p.~20 and App.~C.5, eq.~(C.18), p.~49]{Yang2026ModularCommutator}.
For $J\ne0$ he proves a lower bound on the A1 violation in terms of
$R_{BC}=\min\{S_{BC},\log d_{BC}-S_{BC}\}$ \cite[Corollary~4.8, eq.~(4.105),
p.~39]{Yang2026ModularCommutator}, which for regular two-dimensional response regions of scale $L$,
fixed on-site dimension, polynomially many deformation moves and $J=\pi c_-/3$ with $c_-\ne0$
becomes $P_J(L,\abs{c_-}^{-1})^{-1}\exp(-6R_{BC}(L)/\abs{c_-})$ for large $L$, with a positive
polynomial $P_J$ \cite[eq.~(4.106), p.~39]{Yang2026ModularCommutator}; he states that under an
entanglement area law these are $e^{-O(L)}$ obstructions for at least one of the A1 partitions used
in the construction \cite[p.~41]{Yang2026ModularCommutator}.

\paragraph{Spurious values of replica probes.} The model of \cite{GassLevin2024Spurious} has
reduced states $\rho_{AB}=2^{-N_{AB}}(\one+\alpha P_{AB})$ and
$\rho_{BC}=2^{-N_{BC}}(\one+\beta P_{BC})$ with anticommuting Pauli strings $P_{AB}$ and $P_{BC}$,
and a modular commutator $J$ given in closed form \cite[eqs.~(3)--(7), p.~2]{GassLevin2024Spurious};
for the state of their eq.~(16) the value of $J$ is nonzero and independent of the system size,
while the state is prepared from a product state by a circuit of depth two \cite[eq.~(16) and the
depth-two circuit, p.~3]{GassLevin2024Spurious}. Sheffer, Fan, Stern, Berg and Ryu probe chirality
with $J_n=\langle\psi|\rho_{AC}^n\rho_{AB}^n|\psi\rangle$
\cite[Eq.~(4), p.~3]{Sheffer2026PermutationDefects}, which in the notation of \cref{def:overlap} is
$\rz nn(\psi;C,A,B)$. They find that the construction of \cite{GassLevin2024Spurious} gives a
nontrivial contribution to the phase of $J_n$, whose dependence on $n$ has a functional form
different from the universal one \cite[App.~I, Eq.~(I4), p.~26]{Sheffer2026PermutationDefects}, and
they suggest that it might be possible to obtain a more robust measure of $c_-$ by incorporating
many values of $n$ and projecting out spurious contributions
\cite[Sec.~IX, p.~16]{Sheffer2026PermutationDefects}. Within the families of \cref{thm:main}, the
limiting phases of $\rz ab(\cdot\,;A_L,B_L,C_L)$ on any compact subset of $[\eta,\infty)^2$, or at
all pairs of positive integers, cannot by themselves tell a family with phase $1$ from one whose
phases follow a prescribed continuous target, or an arbitrary table at the integer pairs: by
\cref{thm:main,cor:integer}, both occur in one phase. In concurrent work, Gass and Levin prove that
a Gaussian $3$-positivity condition, on pure tripartite Gaussian states and the signed replica
permutations, is necessary and sufficient for the universality of replica probes on gapped
free-fermion ground states, and state an interacting $3$-positivity condition, on pure tripartite
fermionic states of definite parity, that is necessary and of which they do not know whether it is
sufficient \cite[Sec.~II.3, eqs.~(8) and~(9), p.~3]{GassLevin2026ReplicaFreeFermion}.

\paragraph{The mechanism.} The phase of $\Psi_{\Lambda_L}$ comes from branches of
exponentially small weight, distinguished by labels, whose complex overlaps dominate the
exponentially small overlap of the reference vector. This mechanism appears in the note
FRONTIER-10a \cite[Sec.~3]{Atlas2026Frontier10a} for a mixed state at one tripartition: a flagged
rare sector with a complex seed overlap, one sequence of states for which, at every fixed pair of
positive integers $(a,b)$, the phase tends to a value different from $1$, while a nearby exact
Markov state has phase $1$. The contribution of this paper is a pure lattice realisation of this
rare-sector dominance with uniform control of the A1 defect and of all truncations of the
connecting evolution (\cref{prop:a1-preserving}). A quadratic concentration mechanism selects
different rare sectors at different replica indices (\cref{prop:uniform}). It yields
compact-uniform approximation of arbitrary continuous phase functions (\cref{thm:main}), a local
dimension and a reference family that do not depend on the target at a fixed lower cutoff $\eta$
(\cref{thm:main,cor:joint}), and exact positivity after a single-site enlargement
(conclusion~(4) of \cref{thm:main}).

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:defs} contains the definitions in which the theorems are stated, the sign and the
vanishing of the A1 defect and the entropy of a flat spectrum (\cref{sec:entropy-sign}), and a bound
on the change of the A1 defect under a change of the vector (\cref{sec:entropy-lattice}). The
objects of the construction are defined where they are first used. The reference vector $R_{L,N}$,
with $2N$ qubits per site, is a product of Bell pairs across the bonds between the sites
$(x_1,45L-1)$ and $(x_1,45L)$ with $50L\le x_1<51L$ and of basis vectors. A branch vector carries
instead Bell pairs across $n_A$ bonds above $A_L$ and $n_C$ bonds above $C_L$, a label at two
sites, and $N$ copies of a six-qubit gadget placed on the four sites $(45L,50L)$, $(50L,50L)$,
$(50L,50L-1)$ and $P_L$. The superposed vector $\Psi_{L,N}$ is $\sqrt{1-Q}\,R_{L,N}$ plus a sum of
branch vectors with total weight $Q$, one for every point $g$ of a grid in $[\eta,\infty)^2$, with
numbers $n_A(g)$, $n_C(g)$ and weights $2^{-L\wex\kappa(g)}$ that depend on the projective
coordinates of $g$ (\cref{sec:lattice-vectors,fig:lattice,def:branch-coeff}).

\Cref{sec:overlaps} shows that the replica overlap is multiplicative over block products
(\cref{prop:block-product}) and, for $a,b>0$, additive over branches that are told apart by labels
determined on and off the two regions, and that multiplying a vector by $z\in\C$ multiplies its
overlap by $(\abs z^2)^{1+a+b}$ (\cref{prop:branch-additivity}); these identities are exact.
\Cref{sec:gadget-cube-root,sec:gadget-marked} compute the overlaps of the gadget: for the four-qubit
cube-root vector the overlap is $\Zom(a,b)=\cpl(a)\cpl(b)+\om\,\cmi(a)\cmi(b)$, which is not real,
and it becomes real and positive when one more qubit joins the first region
(\cref{prop:cube-root}); two marker qubits interpolate between $1$ and this value
(\cref{prop:marked}).

\Cref{sec:concentration} bounds $\arg\Zom(a,b)$ from below by $\theta_\eta$ for $a,b\ge\eta$
(\cref{prop:argument-bound}), which is where $k(\eta)$ comes from, and shows that the phase of the
$N$-th power of the marked overlap runs through the whole unit circle as the marker weight varies
once $N\arg\Zom(a,b)>\pi$ (\cref{prop:marker-sweep}). It then proves that the coefficients of the
branch sum at $(a,b)$ are largest, on the exponential scale, for the grid points whose projective
coordinates are close to those of $(a,b)$, so that these terms dominate the reference term and all
other terms, and the phase of the branch sum converges to the target uniformly on compact sets
(\cref{prop:uniform}). \Cref{sec:lattice} computes the overlaps of the lattice vectors in closed
form: $\rz ab(\Psi_{L,N};A_L,B_L,C_L)$ is a branch sum $\bsum_{\kappa,L}(G,W)(a,b)$ with the branch
terms $W=\Mk^N$, the overlap for $A_L\cup\{P_L\}$ is real and positive, and so are both overlaps of
$R_{L,N}$ (\cref{prop:closed-form}); it also computes the entropies and A1 defects of $R_{L,N}$
(\cref{prop:reference-defect}).

\Cref{sec:dynamics} realises $\Psi_L$ as the image of $R_{L,N}$ under the rotation by the angle
$\rang_L$ in the plane spanned by $R_{L,N}$ and the normalised tail $v_L$, generated by the box
interaction of \cref{rem:single-term}. The rotated vectors are within $\rang_L$ of the unrotated
ones, and \cref{cor:defect-continuity} bounds the change of the A1 defect by a quantity that is
exponentially small in $L$; since distances in $\Lambda_L$ are at most $200L$
(\cref{lem:box-families}), this smallness becomes decay in $\ell$ (\cref{prop:defect-perturbation}),
and the interaction is A1-preserving (\cref{prop:a1-preserving}). \Cref{sec:assembly} assembles the
proofs of \cref{thm:general}, \cref{thm:main} and \cref{cor:integer}, and \cref{sec:consequences}
proves the further properties.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0122}{\texttt{B0122}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:main} is the result
\texttt{R0296}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0040/lean}{\texttt{papers/P0040/lean}} of
\cite{li2026math}, which restates \cref{cor:integer,thm:main,thm:general} and proves
\cref{cor:not-invariant}, parts of \cref{rem:single-term,prop:closed-form,prop:reference-defect} and the corollaries of \cref{sec:consequences}. \Cref{app:lean} lists the
declarations of every numbered statement.

\section{Admissibility and the replica observable}\label{sec:defs}

This section fixes the conventions and gives the definitions in which the main theorems are
stated: sites, qubits and reduced states, the A1 defect and uniform A1-admissibility, real powers
and the replica overlap, interactions, propagators, quasi-locality, A1-preservation and the relation
of being in the same phase. \Cref{sec:entropy-sign,sec:entropy-lattice} then collect the facts on
the A1 defect that the construction uses. The boxes, the regions and the number of qubits per site
are defined in the statement of \cref{thm:main}. The objects of the construction are defined where
they are first used: \cref{def:extension,def:block-product} in \cref{sec:overlaps},
\cref{def:scalars,def:cube-root-vector,def:marked-vector} in \cref{sec:gadget-cube-root},
\cref{def:branch-coeff,def:grid} in \cref{sec:concentration}, the lattice vectors in
\cref{sec:lattice-vectors}, \cref{def:rotation,def:box-families,def:phase-families} in
\cref{sec:dynamics}.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$; subtraction in $\N$ is truncated at zero, while site
coordinates and their differences are evaluated in $\Z$; and $\nset n=\{0,1,\dots,n-1\}$ is the set
of natural numbers below $n$, empty for $n=0$. For real $t$, $\fl t\in\N$ is the largest natural
number $n\le t$ if $t\ge0$ and $\fl t=0$ if $t<0$, and $\ceil t$ is the least integer at least $t$.
Division by $0$ gives $0$ in $\R$ and in $\C$, $\sqrt t=0$ for $t<0$, and $\arcsin x=\pi/2$ for
$x\ge1$ and $\arcsin x=-\pi/2$ for $x\le-1$ (the arcsine of Mathlib). The logarithm is natural, with
$\log0=0$ and $\log t=\log\abs t$ for $t<0$. For real $x,y$ the power $x^y$ is $e^{y\log x}$ if
$x>0$; $0^y=0$ if $y\ne0$ and $0^0=1$; and $x^y=e^{y\log\abs x}\cos(\pi y)$ if $x<0$; for $n\in\N$
the iterated product $x^n$ agrees with it. For $z\in\C$, $\cj z$ is the conjugate, $\abs z$ the
absolute value, $\Re z$ and $\Im z$ the real and imaginary parts and $\arg z\in(-\pi,\pi]$ the
argument, with $\arg0=0$. We put $\nml(x)=-x\log x$ for $x\in\R$, so that $\nml(0)=0$.

For a finite set $n$, a vector is a function $v\colon n\to\C$ and a matrix a function
$M\colon n\times n\to\C$; $M^*$ is the conjugate transpose and $\one$ the identity matrix. We put
$\ip uv=\sum_{x\in n}\cj{u(x)}v(x)$, conjugate linear in $u$, and $\nrm v=\ip vv^{1/2}$; no vector is
normalised by definition. The matrix $\ket u\langle v\rvert$ has the entries $u(x)\cj{v(y)}$,
$\nrm M=\sup\{\nrm{Mv}:\nrm v\le1\}$ is the operator norm and $\Tr M=\sum_xM(x,x)$. For a Hermitian
matrix $M$ we write $\lambda_j(M)$ ($j\in n$) for its eigenvalues, listed with multiplicity as
Mathlib lists them, and $V_M$ for the unitary matrix of corresponding orthonormal eigenvectors, so
that $M=V_M\operatorname{diag}(\lambda(M))V_M^*$; for $f\colon\R\to\R$ the Hermitian functional
calculus is $f(M)=V_M\operatorname{diag}\bigl(f(\lambda_j(M))\bigr)_jV_M^*$. The continuous
functional calculus of Mathlib, used for real powers below, agrees with it on Hermitian matrices and
assigns the matrix $0$ to every matrix that is not Hermitian.

\subsection{Sites, qubits and reduced states}\label{sec:sites}

\begin{definition}\label{def:sites}
A \emph{site} is an element $x=(x_1,x_2)$ of $\Z^2$, and a \emph{volume} is a finite set
$\Lambda\subset\Z^2$. The \emph{distance} of sites $x,y$ is the natural number
$\dist(x,y)=\abs{x_1-y_1}+\abs{x_2-y_2}$, read as a real number where it enters an inequality
between real numbers. For $k\in\N$ and a volume $\Lambda$, the \emph{qubits} of $\Lambda$ form the set
$\Qbt k\Lambda=\Lambda\times\nset k$, the \emph{configurations} the set $\Cfg k\Lambda$ of functions
$\Qbt k\Lambda\to\{0,1\}$, and the \emph{vectors} the space $\Hil k\Lambda$ of functions
$\Cfg k\Lambda\to\C$. For a finite $X\subset\Z^2$, $\qon X=\{(x,i)\in\Qbt k\Lambda:x\in X\}$ is the set
of qubits on the sites of $X\cap\Lambda$.
\end{definition}
% Lean: Site, latticeDist, Qubit, Configuration, qubitsOn (B0122/Statements/Main.lean)

\begin{definition}\label{def:reduced}
Let $\iota$ be a finite set, $d\colon\iota\to\N$, $\psi$ a function from $\prod_{i\in\iota}\nset{d(i)}$
to $\C$ and $T\subseteq\iota$. For configurations $x$ on $T$ and $z$ on $\iota\setminus T$ let
$x\sqcup z$ be the configuration on $\iota$ that equals $x$ on $T$ and $z$ on $\iota\setminus T$. The
\emph{reduced state} of $\psi$ on $T$ is the matrix, indexed by the configurations on $T$, with
$\rd\psi T(x,y)=\sum_z\psi(x\sqcup z)\,\cj{\psi(y\sqcup z)}$, the sum over all configurations $z$ on
$\iota\setminus T$; it is not divided by $\nrm\psi^2$. For a matrix $\rho$ indexed by a finite set,
the \emph{von Neumann entropy} is $S(\rho)=\sum_j\nml(\lambda_j(\rho))/\log2$ if $\rho$ is Hermitian
and $S(\rho)=0$ otherwise. For $k\in\N$, a volume $\Lambda$, $\psi\in\Hil k\Lambda$ and a finite
$X\subset\Z^2$ we write $\rd\psi X$ for the reduced state of $\psi$ on $\qon X$ (with
$\iota=\Qbt k\Lambda$ and $d\equiv2$) and $\SX\psi X=S(\rd\psi X)$, and for finite $B,C,D\subset\Z^2$
the \emph{A1 defect} is
\[
\dfct\psi{B,C,D}=\SX\psi{B\cup C}+\SX\psi{C\cup D}-\SX\psi B-\SX\psi D.
\]
\end{definition}
% Lean: reducedState, vonNeumannEntropy (B0077/Statements/Main.lean), siteReducedState, siteEntropy, a1Defect (B0122/Statements/Main.lean)

\begin{definition}\label{def:admissible}
Let $k\in\N$ and let $I$ be a set of volumes. A \emph{family} is a map $\psi$ that assigns to
every volume $\Lambda$ a vector $\psi_\Lambda\in\Hil k\Lambda$. It is \emph{uniformly A1-admissible on
$I$} if $\ip{\psi_\Lambda}{\psi_\Lambda}=1$ for every $\Lambda\in I$ and there are a real $c_0>0$ and
a real polynomial $p$ such that for every $\Lambda\in I$, all pairwise disjoint
$B,C,D\subseteq\Lambda$ and every real $\ell\ge0$ with $\ell\le\dist(x,y)$ for all $x\in C$ and
$y\in\Lambda\setminus(B\cup C\cup D)$,
\[
0\le\dfct{\psi_\Lambda}{B,C,D}\le p(\card C)\,e^{-c_0\ell}.
\]
\end{definition}
% Lean: UniformlyA1Admissible (B0122/Statements/Main.lean)

\subsection{Real powers and the replica overlap}\label{sec:overlap-def}

\begin{definition}\label{def:rpow}
Let $n$ be a finite set, $\rho$ a matrix indexed by $n$ and $a\in\R$. The \emph{real power}
$\rho^a$ is the image of $\rho$ under the continuous functional calculus of Mathlib for
$x\mapsto x^a$. If $\rho$ is Hermitian, then $\rho^a=V_\rho\operatorname{diag}\bigl(\lambda_j(\rho)^a\bigr)_jV_\rho^*$;
in particular $\rho^0=\one$, and an eigenvalue $0$ of $\rho$ gives the eigenvalue $0$ of $\rho^a$ for
$a\ne0$.
\end{definition}
% Lean: matrixRpow (B0122/Statements/Main.lean), Matrix.IsHermitian.cfc_eq (Mathlib/Analysis/Matrix/HermitianFunctionalCalculus.lean), cfc_eq_conj (B0077/Spectral/Interpolation.lean)

\begin{definition}\label{def:overlap}
Let $k\in\N$, $\Lambda$ a volume and $X\subset\Z^2$ finite. For a matrix $O$ indexed by the
configurations on $\qon X$, the \emph{ampliation} $\amp XO=O\otimes\one$ is the matrix indexed by
$\Cfg k\Lambda$ with $\amp XO(c,c')=O\bigl(c|_{\qon X},c'|_{\qon X}\bigr)$ if $c$ and $c'$ agree on
$\Qbt k\Lambda\setminus\qon X$ and $\amp XO(c,c')=0$ otherwise. For $\psi\in\Hil k\Lambda$, finite
$A,B,C\subset\Z^2$ and $a,b\in\R$ the \emph{replica overlap} is
\[
\rz ab(\psi;A,B,C)=\Bigl\langle\psi,\ \amp{A\cup B}{\rd\psi{A\cup B}^a}\,
\amp{B\cup C}{\rd\psi{B\cup C}^b}\,\psi\Bigr\rangle.
\]
The \emph{phase} of $z\in\C$ is $\phase(z)=z/\abs z$; thus $\phase(0)=0$ and $\abs{\phase(z)}=1$ for
$z\ne0$.
\end{definition}
% Lean: ampliation, renyiOverlap, phase (B0122/Statements/Main.lean), norm_phase_of_ne_zero (B0122/Analysis/BranchEstimates.lean)

\subsection{Interactions, propagators and phases}\label{sec:phase-def}

\begin{definition}\label{def:interaction}
Let $k\in\N$. An \emph{interaction} $\Phi$ assigns to every volume $\Lambda$, every $s\in\R$ and
every finite $Z\subset\Z^2$ a matrix $\Phi_\Lambda(s,Z)$ indexed by $\Cfg k\Lambda$. For a volume
$\Lambda$, a finite $D\subset\Z^2$ and $s\in\R$, the \emph{restricted generator} is
\[
\rg\Lambda Ds=\sum_{Z\subseteq D}\Phi_\Lambda(s,Z).
\]
A matrix $O$ indexed by $\Cfg k\Lambda$ is \emph{supported on} $Z$ if $O=\amp Z{O'}$ for some
matrix $O'$ indexed by the configurations on $\qon Z$. For a map $G$ from $\R$ to the matrices
indexed by $\Cfg k\Lambda$, a \emph{propagator} of $G$ is a map $U$ from $\R$ to the same matrices
such that $U(0)=\one$ and, for every $s\in[0,1]$, $U$ has at $s$ the derivative $-iG(s)U(s)$ within
$[0,1]$.
\end{definition}
% Lean: Interaction, restrictedGenerator, SupportedOn, IsPropagator (B0122/Statements/Main.lean)

\begin{definition}\label{def:quasilocal}
An interaction $\Phi$ is \emph{quasi-local} if
\begin{enumerate}[label=(\roman*)]
\item for every volume $\Lambda$, every $s\in\R$ and every finite $Z\subset\Z^2$, the matrix
$\Phi_\Lambda(s,Z)$ is Hermitian and supported on $Z$;
\item for every volume $\Lambda$ and every finite $Z\subset\Z^2$, the map $s\mapsto\Phi_\Lambda(s,Z)$ is
continuous on $\R$;
\item for every real $p>2$ there is a real number $M$ such that for every volume $\Lambda$, every
map $\sigma$ from the finite subsets of $\Z^2$ to $[0,1]$ and all $x,y\in\Lambda$,
\[
\bigl(1+\dist(x,y)\bigr)^p\sum_{Z\subseteq\Lambda,\ x\in Z,\ y\in Z}\nrm{\Phi_\Lambda(\sigma(Z),Z)}\le M.
\]
\end{enumerate}
\end{definition}
% Lean: IsQuasiLocal (B0122/Statements/Main.lean)

\begin{definition}\label{def:preserving}
Let $k\in\N$. An interaction $\Phi$ is \emph{A1-preserving} if for every set $I$ of volumes, every
family $\psi$ that is uniformly A1-admissible on $I$, every map $D$ that assigns to every volume
$\Lambda$ a set $D(\Lambda)\subseteq\Lambda$, every map $V$ that assigns to every volume $\Lambda$
a propagator $V_\Lambda$ of $s\mapsto\rg\Lambda{D(\Lambda)}s$, and every $s\in[0,1]$, the
families $\Lambda\mapsto V_\Lambda(s)\psi_\Lambda$ and $\Lambda\mapsto V_\Lambda(s)^*\psi_\Lambda$
are uniformly A1-admissible on $I$.
\end{definition}
% Lean: IsA1Preserving (B0122/Statements/Main.lean)

\begin{definition}\label{def:samephase}
Let $k\in\N$, let $I$ be a set of volumes and let $\psi,\varphi$ be families. The families $\psi$
and $\varphi$ are \emph{in the same phase on $I$} if both are uniformly A1-admissible on $I$ and
there is a quasi-local A1-preserving interaction $\Phi$ such that $s\mapsto\rg\Lambda\Lambda s$
has a propagator for every volume $\Lambda$, and such that for every map $U$ that assigns to every
volume $\Lambda$ a propagator $U_\Lambda$ of $s\mapsto\rg\Lambda\Lambda s$ and every
$\Lambda\in I$,
\[
\ket{U_\Lambda(1)\psi_\Lambda}\langle U_\Lambda(1)\psi_\Lambda\rvert
=\ket{\varphi_\Lambda}\langle\varphi_\Lambda\rvert.
\]
\end{definition}
% Lean: SamePhase (B0122/Statements/Main.lean)

\subsection{The sign of the A1 defect}\label{sec:entropy-sign}

Two facts on reduced states of batch \texttt{B0077} of \cite{clarelab2026math} are used. Let
$\iota$ be a finite set, $d\colon\iota\to\N$, and $\psi$ a function from
$\prod_{i\in\iota}\nset{d(i)}$ to $\C$. Strong subadditivity states, when $d(i)>0$ for all $i$, that
$S(\rd\psi{T_1\cup T_2})+S(\rd\psi{T_1\cap T_2})\le S(\rd\psi{T_1})+S(\rd\psi{T_2})$ for all
$T_1,T_2\subseteq\iota$, and the complement identity states that
$S(\rd\psi{\iota\setminus T})=S(\rd\psi T)$ for every $T\subseteq\iota$ and every $\psi$, normalised
or not.

Let $k\in\N$, let $\Lambda$ be a volume, let $\psi\in\Hil k\Lambda$ and let $B,C,D\subset\Z^2$ be
finite; apply the two facts to $\iota=\Qbt k\Lambda$ with dimension $2$ at every qubit, take
complements in $\iota$, and recall that a
qubit lies in $\qon X$ if and only if its site lies in $X$ (\cref{def:sites}). Since
$B\cup\emptyset=B$ and $\emptyset\cup D=D$, the four terms of $\dfct\psi{B,\emptyset,D}$ cancel, so
$\dfct\psi{B,\emptyset,D}=0$. Let now $B$, $C$ and $D$ be pairwise disjoint. Then
$\dfct\psi{B,C,D}\ge0$: put $T_1=\qon{B\cup C}$ and $T_2=\iota\setminus\qon{C\cup D}$; a qubit lies
in $T_1\cup T_2$ if and only if its site lies in $B\cup C$ or outside $C\cup D$, which by $B\cap
D=C\cap D=\emptyset$ means outside $D$, and it lies in $T_1\cap T_2$ if and only if its site lies in
$B\cup C$ and outside $C\cup D$, which by $B\cap C=B\cap D=\emptyset$ means in $B$; so
$T_1\cup T_2=\iota\setminus\qon D$ and $T_1\cap T_2=\qon B$, and strong subadditivity for $T_1,T_2$
together with the complement identity for $\qon D$ and $\qon{C\cup D}$ gives
$\SX\psi D+\SX\psi B\le\SX\psi{B\cup C}+\SX\psi{C\cup D}$. If moreover
$\Lambda\setminus(B\cup C\cup D)=\emptyset$, then $\dfct\psi{B,C,D}=0$: every qubit has its site in
exactly one of $B$, $C$, $D$, so $\qon{C\cup D}=\iota\setminus\qon B$ and
$\qon{B\cup C}=\iota\setminus\qon D$, and by the complement identity the four terms cancel.
% Lean: mem_qubitsOn, a1Defect_nonneg, a1Defect_eq_zero_of_cover, a1Defect_eq_zero_of_empty (B0122/Entropy/A1Defect.lean), vonNeumannEntropy_union_add_inter_le (B0077/Entropy/PureState.lean), vonNeumannEntropy_reducedState_compl (B0077/States/Complement.lean)

Let $n$ be a finite set, let $\rho$ be a Hermitian matrix indexed by $n$ and let $c\in\R$ with
$\rho\rho=c\rho$. Then $\lambda_j(\rho)^2=c\,\lambda_j(\rho)$ for every $j\in n$: the $j$-th column
$v$ of $V_\rho$ satisfies $\rho v=\lambda_j(\rho)v$ and $v\ne0$, and
$\lambda_j(\rho)^2v=(\rho\rho)v=c\rho v=c\lambda_j(\rho)v$. If moreover $c>0$ and $\Tr\rho=1$, then
$S(\rho)=-\log c/\log2$: every eigenvalue lies in $\{0,c\}$, so
$\nml(\lambda_j(\rho))=\lambda_j(\rho)(-\log c)$ in both cases, the eigenvalues sum to
$\Re\Tr\rho=1$, and $S(\rho)=\sum_j\nml(\lambda_j(\rho))/\log2$ by \cref{def:reduced}.
% Lean: eigenvalue_sq_eq, vonNeumannEntropy_of_mul_self_eq (B0122/Entropy/A1Defect.lean), vonNeumannEntropy_eq (B0077/States/Complement.lean)

\subsection{Continuity of the A1 defect on the lattice}\label{sec:entropy-lattice}

\begin{corollary}\label{cor:defect-continuity}
Let $k\in\N$, let $\Lambda$ be a volume and let $\psi,\varphi\in\Hil k\Lambda$ with
$\ip\psi\psi=\ip\varphi\varphi=1$. For $n\in\N$ and $s\in\R$ put
\[
\eb k(n,s)=\frac{s\,(k\,n\log2)+\nml(s)+s}{\log2}.
\]
\begin{enumerate}[label=(\alph*)]
\item Let $X\subset\Z^2$ be finite and let $s\in\R$ with $2\nrm{\psi-\varphi}\le s\le e^{-1}$. Then
$\abs{\SX\psi X-\SX\varphi X}\le\eb k(\card\Lambda,s)$.
\item Let $B,C,D\subset\Z^2$ be finite and let $s\in\R$ with $2\nrm{\psi-\varphi}\le s\le e^{-1}$.
Then $\abs{\dfct\psi{B,C,D}-\dfct\varphi{B,C,D}}\le4\,\eb k(\card\Lambda,s)$.
\end{enumerate}
\end{corollary}
% Lean: entropyBound, sum_norm_sq_eq_one, log_card_qubitsOn_le, abs_siteEntropy_sub_le, abs_a1Defect_sub_le (B0122/Lattice/Perturbation.lean), negMulLog_add_le, negMulLog_sub_negMulLog_add_le, abs_negMulLog_sub_le, negMulLog_le_negMulLog, negMulLog_mul_of_pos, sum_negMulLog_le, sum_negMulLog_eigenvalues_le, re_mul_conjTranspose_apply_self, frobeniusNorm_mul_of_conjTranspose_mul_eq_one, sum_abs_sub_le_frobeniusNorm, sum_negMulLog_mul_conjTranspose_sub_le, vonNeumannEntropy_mul_conjTranspose_sub_le, matricization_sub, frobeniusNorm_matricization_sq, abs_vonNeumannEntropy_reducedState_sub_le (B0122/Entropy/Continuity.lean), sum_negMulLog_le_log_card (B0077/Spectral/Entropy.lean), eigenOverlap, eigenOverlap_nonneg, sum_eigenOverlap_left, sum_eigenOverlap_right, conj_apply_eq_sum, frobeniusNorm_sq, frobeniusNorm_nonneg, frobeniusNorm_sq_eq_re_trace, frobeniusNorm_sub_comm, conj_self_apply, star_mul_self_eq (B0077/Spectral/Hellinger.lean), frobeniusNorm (B0077/Statements/Main.lean), eigenvectorUnitary_mul_conjTranspose (B0077/Spectral/Interpolation.lean), vonNeumannEntropy_eq (B0077/States/Complement.lean), matricization, reducedState_eq_mul_conjTranspose (B0077/States/Reduced.lean)

\begin{proof}
We use four inequalities for $\nml(x)=-x\log x$ (\cref{sec:conventions}). (i) For $x,t\ge0$,
$\nml(x+t)\le\nml(x)+\nml(t)$, by adding $x\log x\le x\log(x+t)$ and $t\log t\le t\log(x+t)$.
(ii) For $x,t\ge0$ with $x+t\le1$, $\nml(x)-\nml(x+t)\le t$: this is $t\log t\le0$ if $x=0$, and for
$x>0$ the difference is $x\log(1+t/x)+t\log(x+t)\le t+0$. (iii) For $x,y\in[0,1]$,
$\abs{\nml(x)-\nml(y)}\le\nml(\abs{x-y})+\abs{x-y}$: for $x\le y$ and $t=y-x$, (i) bounds
$\nml(y)-\nml(x)$ by $\nml(t)$ and (ii) bounds $\nml(x)-\nml(y)$ by $t$, and $\nml(t),t\ge0$. (iv) Let $t_1,\dots,t_m\ge0$ and $s\in\R$ with
$\sum_lt_l\le s\le e^{-1}$. Then $\sum_l\nml(t_l)\le s\log m+\nml(s)$: if $T=\sum_lt_l>0$, put
$p_l=t_l/T$; then $\sum_l\nml(t_l)=\nml(T)+T\sum_l\nml(p_l)$, the Shannon bound
$\sum_l\nml(p_l)\le\log m$ of batch \texttt{B0077} applies, and $\nml(T)\le\nml(s)$ because $\nml$
is increasing on $[0,e^{-1}]$; if $T=0$ the left side is $0$.

(a) Let $\iota=\Qbt k\Lambda$ and $T=\qon X$, let $m$ be the number of configurations on $T$, and
for $\chi\in\Hil k\Lambda$ let $M_\chi$ be the matrix with rows indexed by the configurations $x$ on
$T$, columns indexed by the configurations $z$ on $\iota\setminus T$ and entries
$M_\chi(x,z)=\chi(x\sqcup z)$. Then $\rd\chi T=M_\chi M_\chi^*$, $M_\psi-M_\varphi=M_{\psi-\varphi}$
and $\nrm{M_\chi}_F^2=\sum_c\abs{\chi(c)}^2$, where $\nrm Y_F^2=\sum_{x,z}\abs{Y(x,z)}^2$ is the
Frobenius norm. Write $M=M_\psi$ and $M'=M_\varphi$; then $\nrm M_F=\nrm{M'}_F=1$ and
$2\nrm{M-M'}_F=2\nrm{\psi-\varphi}\le s$.

Let $V=V_{M'M'^*}$, which is unitary, and put $P=V^*M$, $P'=V^*M'$, $p_l=\sum_z\abs{P(l,z)}^2$ and
$q_l=\sum_z\abs{P'(l,z)}^2$. The diagonal of $V^*(M'M'^*)V=P'P'^*$ is the list of eigenvalues of
$M'M'^*$, so $q_l=\lambda_l(M'M'^*)$. For $\rho=MM^*$ put $w_{jl}=\abs{(V_\rho^*V)(j,l)}^2$; these
are nonnegative, every row and every column of $(w_{jl})$ sums to $1$, and
$p_l=\Re(V^*\rho V)(l,l)=\sum_jw_{jl}\lambda_j(\rho)$ with $\lambda_j(\rho)\ge0$. Since $\nml$ is
concave on $[0,\infty)$, Jensen's inequality in each column gives
\[
\sum_j\nml(\lambda_j(\rho))=\sum_l\sum_jw_{jl}\nml(\lambda_j(\rho))\le\sum_l\nml(p_l).
\]
For each $l$, $\abs{\abs u^2-\abs v^2}\le\abs{u-v}(\abs u+\abs v)$ and the Cauchy--Schwarz inequality
over the pairs $(l,z)$ give
$\sum_l\abs{p_l-q_l}\le\nrm{P-P'}_F(2\nrm P_F^2+2\nrm{P'}_F^2)^{1/2}$. Multiplication by the unitary
$V^*$ preserves the Frobenius norm, so $\nrm P_F=\nrm{P'}_F=1$ and $\nrm{P-P'}_F=\nrm{M-M'}_F$; hence
$\sum_l\abs{p_l-q_l}\le2\nrm{M-M'}_F\le s$, and $p_l,q_l\in[0,1]$. By (iii) and then (iv) for
$t_l=\abs{p_l-q_l}$,
\[
\sum_j\nml(\lambda_j(MM^*))-\sum_l\nml(\lambda_l(M'M'^*))\le\sum_l\nml(p_l)-\sum_l\nml(q_l)
\le s\log m+\nml(s)+s.
\]
The same holds with $M$ and $M'$ exchanged. Dividing by $\log2$ and using
$S(\rd\chi T)=\sum_j\nml(\lambda_j(\rd\chi T))/\log2$ (\cref{def:reduced}) gives
$\abs{\SX\psi X-\SX\varphi X}\le(s\log m+\nml(s)+s)/\log2$. Finally $m=2^{\card{\qon X}}$ and
$\card{\qon X}\le k\card\Lambda$, so $\log m\le k\card\Lambda\log2$, and $s\ge0$.

(b) Apply (a) to the four sets $B\cup C$, $C\cup D$, $B$ and $D$ and use the triangle inequality in
$\dfct\psi{B,C,D}-\dfct\varphi{B,C,D}=\bigl(\SX\psi{B\cup C}-\SX\varphi{B\cup C}\bigr)
+\bigl(\SX\psi{C\cup D}-\SX\varphi{C\cup D}\bigr)-\bigl(\SX\psi B-\SX\varphi B\bigr)
-\bigl(\SX\psi D-\SX\varphi D\bigr)$.
\end{proof}

\section{Labelled sums and the six-qubit gadget}\label{sec:overlaps}

This section develops the algebra of the replica overlap on a finite set of qubits and computes it
for the six-qubit gadget. \Cref{sec:overlaps-calculus} records the facts on extensions and real
powers of reduced states that all later computations use. \Cref{sec:overlaps-products} shows that
the overlap is multiplicative over the blocks of a block product and invariant under relabelling of
the qubits (\cref{prop:block-product}). \Cref{sec:overlaps-branches} shows that, for $a,b>0$, it is
additive over branches that are told apart by labels determined on and off the two regions, and that
$\Zrep(z\beta;S,T;a,b)=(\abs z^2)^{1+a+b}\,\Zrep(\beta;S,T;a,b)$ (\cref{prop:branch-additivity}).
\Cref{sec:gadget-cube-root,sec:gadget-marked} compute with these tools the overlaps of the
cube-root vector and of the marked vectors. The lattice vectors of \cref{sec:lattice} are block
products of basis vectors, Bell vectors and marked vectors (\cref{lem:blocks}(f) to~(k)) whose
branches are separated by labels (\cref{lem:blocks}(l) to~(r) and \cref{prop:closed-form}(j),~(k)).

Let $\iota$ be a finite set, whose elements we call qubits. A configuration on a set $S$ is a
function $S\to\{0,1\}$, and $\Hil{}\iota$ is the space of functions from the configurations on
$\iota$ to $\C$. For $S\subseteq\iota$ and a configuration $c$ on $\iota$, $c|_S$ is its restriction
to $S$; for configurations $x$ on $S$ and $z$ on $\iota\setminus S$, $x\sqcup z$ is as in
\cref{def:reduced}, and for configurations $d,e$ on $\iota$ we write $d\sqcup_Se$ for
$d|_S\sqcup e|_{\iota\setminus S}$.

\begin{definition}\label{def:extension}
Let $S,T\subseteq\iota$, let $\psi,v\in\Hil{}\iota$ and let $a,b\in\R$.
\begin{enumerate}[label=(\alph*)]
\item The reduced state $\rd\psi S$ is that of \cref{def:reduced} with dimension $2$ at every qubit.
\item For a matrix $O$ indexed by the configurations on $S$, the \emph{extension} $\ext SO$ is the
matrix indexed by the configurations on $\iota$ with $\ext SO(c,c')=O(c|_S,c'|_S)$ if $c$ and $c'$
agree on $\iota\setminus S$, and $\ext SO(c,c')=0$ otherwise.
\item The \emph{replica overlap} on $\iota$ is
$\Zrep(\psi;S,T;a,b)=\ip{\psi}{\ext S{\rd\psi S^a}\,\ext T{\rd\psi T^b}\,\psi}$.
\item For a configuration $p$ on $\iota$, the \emph{basis vector} $e_p\in\Hil{}\iota$ is $1$ at $p$
and $0$ elsewhere. For $q_1,q_2\in\iota$ the \emph{Bell vector} $\bell{q_1}{q_2}\in\Hil{}\iota$ is
$\bell{q_1}{q_2}(c)=1/\sqrt2$ if $c(q_1)=c(q_2)$ and $\bell{q_1}{q_2}(c)=0$ otherwise.
\end{enumerate}
For $k\in\N$, a volume $\Lambda$ and $\iota=\Qbt k\Lambda$, the definitions give
$\rz ab(\psi;A,B,C)=\Zrep(\psi;\qon{A\cup B},\qon{B\cup C};a,b)$ for all $\psi\in\Hil k\Lambda$,
finite $A,B,C\subset\Z^2$ and $a,b\in\R$.
\end{definition}
% Lean: qubitState, operatorExtension, replicaOverlap, renyiOverlap_eq_replicaOverlap (B0122/States/Extension.lean), basisVector, bellVector (B0122/States/BasisState.lean)

A \emph{label} is a function $r$ on the configurations on $\iota$ with values in a set $J$. It is
\emph{determined on} $S\subseteq\iota$ if $r(c)=r(c')$ whenever $c$ and $c'$ agree on $S$, and
\emph{determined off} $S$ if $r(c)=r(c')$ whenever $c$ and $c'$ agree on $\iota\setminus S$. A
vector $\beta$ is \emph{supported in} $\{r=j\}$ if $\beta(c)\ne0$ implies $r(c)=j$.

\begin{definition}\label{def:block-product}
Let $u\colon\iota\to U$ be a map to a finite set $U$; its fibres $u^{-1}(x)$, $x\in U$, are the
\emph{blocks}. For a family $\varphi=(\varphi_x)_{x\in U}$ of functions $\varphi_x$ from the
configurations on $u^{-1}(x)$ to $\C$, the \emph{block product} is the vector
$\bigotimes_u\varphi\in\Hil{}\iota$ with
$(\bigotimes_u\varphi)(c)=\prod_{x\in U}\varphi_x\bigl(c|_{u^{-1}(x)}\bigr)$. For
$S\subseteq\iota$ and $x\in U$, $S\cap u^{-1}(x)$ is read as a subset of the block $u^{-1}(x)$.
\end{definition}
% Lean: blockRestriction, blockEquiv, blockProduct, blockSet (B0122/States/BlockProduct.lean)

\subsection{Extensions and real powers}\label{sec:overlaps-calculus}

The following facts, which rest on the spectral theorem for Hermitian matrices and on tensor
products with an identity matrix, are used in every later computation. Let $S\subseteq\iota$, let
$O$ be a matrix indexed by the configurations on $S$, and let $\psi,v\in\Hil{}\iota$.
\begin{enumerate}[label=(E\arabic*)]
\item $\ext SO$ is the Kronecker product $O\otimes\one$ reindexed by the bijection
$c\mapsto(c|_S,c|_{\iota\setminus S})$. Hence $O\mapsto\ext SO$ is an injective homomorphism of real
algebras with $\ext S{zO}=z\,\ext SO$ for $z\in\C$, $\ext SO$ is Hermitian if $O$ is, and
$\ext S{f(O)}=f(\ext SO)$ for Hermitian $O$ and every $f\colon\R\to\R$: a real polynomial $p$ that
agrees with $f$ on the eigenvalues of $O$ and of $\ext SO$ (Lagrange interpolation) gives
$f(O)=p(O)$ and $f(\ext SO)=p(\ext SO)$, and a homomorphism of real algebras commutes with $p$.
\item For configurations $x$ on $S$ and $w$ on $\iota\setminus S$,
$(\ext SOv)(x\sqcup w)=\sum_yO(x,y)\,v(y\sqcup w)$. With $O=\rd\psi S$ this gives, for every
configuration $c$ on $\iota$,
\[
\bigl(\ext S{\rd\psi S}v\bigr)(c)=\sum_d\sum_e[\,d=c\text{ off }S\,]\,[\,e=c\text{ on }S\,]\,
\psi(e)\,\cj{\psi(d\sqcup_Se)}\,v(d),
\]
the sums over all configurations $d,e$ on $\iota$, where $[d=c\text{ off }S]$ is $1$ if
$d(i)=c(i)$ for all $i\notin S$ and $0$ otherwise, and similarly for $[e=c\text{ on }S]$.
\item $\rd\psi S=MM^*$ for the matrix $M(x,z)=\psi(x\sqcup z)$; so $\rd\psi S$ is positive
semidefinite, in particular Hermitian.
\item If $A$ is a Hermitian matrix, $\mu\in\R$ and $Av=\mu v$, then $f(A)v=f(\mu)v$ for every
$f\colon\R\to\R$ (take $p$ as in (E1) with $p(\mu)=f(\mu)$, and use $A^kv=\mu^kv$). With (E1): if
$O$ is Hermitian and $\ext SOv=\mu v$, then $\ext S{O^a}v=\mu^av$ for every $a\in\R$. If $O$ is
positive semidefinite, then $v=\sum_kw_k$ with $\ext SO\,w_k=\mu_kw_k$ and $\mu_k\ge0$, the sum over
the configurations $k$ on $S$: take $\mu_k=\lambda_k(O)$ and $w_k=\ext S{V_O\delta_kV_O^*}v$, with
$\delta_k$ the diagonal matrix with the single entry $1$ at $(k,k)$.
\item $\ext S{\rd\psi S^a}$ is Hermitian for every $a\in\R$, by (E3) and (E1), so that
$\Zrep(\psi;S,T;a,b)=\bigl\langle\ext S{\rd\psi S^a}\psi,\ \ext T{\rd\psi T^b}\psi\bigr\rangle$ for
all $T\subseteq\iota$ and $a,b\in\R$.
\end{enumerate}
% Lean: pow_mulVec_of_mulVec_eq, aeval_mulVec_of_mulVec_eq, cfc_mulVec_of_mulVec_eq (B0122/Spectral/Eigenvector.lean), operatorExtension_eq_ampliation, isHermitian_operatorExtension, IsHermitian.cfc_congr, operatorExtension_cfc, operatorExtension_matrixRpow_mulVec, isHermitian_qubitState, operatorExtension_qubitState_apply (B0122/States/Extension.lean), operatorExtension_injective, operatorExtension_mul, operatorExtension_smul, operatorExtension_mulVec_apply (B0122/States/MarginalSquare.lean), operatorExtension_apply_ne_zero (B0122/States/Branches.lean), regionSplit, qubitState_regionSplit_apply, operatorExtension_regionSplit_apply, operatorExtension_mulVec_regionSplit_symm (B0122/States/SchmidtForm.lean), sum_mulVec_eq, diagonal_mul_diagonal_single, sum_diagonal_single, exists_eigen_decomposition, dotProduct_mulVec_of_isHermitian, isHermitian_operatorExtension_matrixRpow, replicaOverlap_eq_dotProduct (B0122/States/BlockProduct.lean), ampliation, ampliation_apply (B0077/Entropy/StrongSubadditivity.lean), exists_polynomial_eval_eq, cfc_eq_aeval, IsHermitian.cfc_map_algHom, cfc_eq_conj, cfc_id_eq, eigenvectorUnitary_conjTranspose_mul, eigenvectorUnitary_mul_conjTranspose, IsHermitian.isHermitian_cfc (B0077/Spectral/Interpolation.lean), matricization, posSemidef_reducedState, reducedState_eq_mul_conjTranspose (B0077/States/Reduced.lean)

\subsection{Products over blocks and relabelling}\label{sec:overlaps-products}

In this subsection $u\colon\iota\to U$ is a map to a finite set $U$ with blocks
$B_x=u^{-1}(x)$, as in \cref{def:block-product}. For a configuration $c$ on $\iota$ we write
$c|_x$ for its restriction to $B_x$; the map $c\mapsto(c|_x)_{x\in U}$ is a bijection from the
configurations on $\iota$ to the families of configurations on the blocks. For $x\in U$ and a
configuration $d$ on $B_x$, the \emph{block filling} $\operatorname{fill}_x(d)$ is the configuration
on $\iota$ that equals $d$ on $B_x$ and $0$ elsewhere. For a family $G=(G_x)_{x\in U}$ of vectors
$G_x\in\Hil{}\iota$, the \emph{block factor} $\tilde G_x$ is the function
$d\mapsto G_x(\operatorname{fill}_x(d))$ on the configurations on $B_x$, $G$ \emph{depends on blocks}
if $G_x(c)=G_x(c')$ for every $x\in U$ and all configurations $c,c'$ on $\iota$ that agree on $B_x$,
and $\Pi_G\in\Hil{}\iota$ is the pointwise product $\Pi_G(c)=\prod_xG_x(c)$.

\begin{proposition}\label{prop:block-product}
Let $\varphi=(\varphi_x)_{x\in U}$ and $\psi=(\psi_x)_{x\in U}$ be families of functions from the
configurations on $B_x$ to $\C$, and let $S,T\subseteq\iota$.
\begin{enumerate}[label=(\alph*)]
\item For every family $(G_x)_{x\in U}$ of functions from the configurations on $B_x$ to $\C$,
$\sum_c\prod_xG_x(c|_x)=\prod_x\sum_dG_x(d)$, the inner sums running over the configurations $d$
on $B_x$.
\item $\ip{\bigotimes_u\varphi}{\bigotimes_u\psi}=\prod_x\ip{\varphi_x}{\psi_x}$.
\item For finite sets $n_x$ and functions $w_x(k)$ from the configurations on $B_x$ to $\C$
($x\in U$, $k\in n_x$), $\bigotimes_u\bigl(\sum_{k\in n_x}w_x(k)\bigr)_x
=\sum_{\tau}\bigotimes_u\bigl(w_x(\tau_x)\bigr)_x$, the sum running over all
$\tau\in\prod_xn_x$; and $\bigotimes_u(\mu_x\varphi_x)_x=\bigl(\prod_x\mu_x\bigr)\bigotimes_u\varphi$
for $\mu\colon U\to\C$.
\item For every family $y=(y_x)_{x\in U}$ of functions from the configurations on $B_x$ to $\C$,
\[
\ext S{\rd{\textstyle\bigotimes_u\varphi}S}\Bigl(\bigotimes_uy\Bigr)
=\bigotimes_u\Bigl(\ext{S\cap B_x}{\rd{\varphi_x}{S\cap B_x}}\,y_x\Bigr)_x.
\]
\item For every $a\in\R$,
\[
\ext S{\rd{\textstyle\bigotimes_u\varphi}S^a}\Bigl(\bigotimes_u\varphi\Bigr)
=\bigotimes_u\Bigl(\ext{S\cap B_x}{\rd{\varphi_x}{S\cap B_x}^a}\,\varphi_x\Bigr)_x.
\]
\item For all $a,b\in\R$,
$\Zrep\bigl(\bigotimes_u\varphi;S,T;a,b\bigr)=\prod_x\Zrep(\varphi_x;S\cap B_x,T\cap B_x;a,b)$.
\end{enumerate}
Let $\iota'$ be a finite set and $e\colon\iota'\to\iota$ a bijection. Let $E$ be the bijection
$c\mapsto c\circ e^{-1}$ from the configurations on $\iota'$ to those on $\iota$, whose inverse is
$c\mapsto c\circ e$, and put $e^{-1}X=\{k\in\iota':e(k)\in X\}$ for $X\subseteq\iota$. For all
$\xi,v\in\Hil{}\iota$:
\begin{enumerate}[label=(\alph*),resume]
\item $\ext{e^{-1}S}{\rd{\xi\circ E}{e^{-1}S}}(v\circ E)=\bigl(\ext S{\rd\xi S}v\bigr)\circ E$;
\item $\ext{e^{-1}S}{\rd{\xi\circ E}{e^{-1}S}^a}(v\circ E)=\bigl(\ext S{\rd\xi S^a}v\bigr)\circ E$
for every $a\in\R$;
\item $\Zrep(\xi\circ E;e^{-1}S,e^{-1}T;a,b)=\Zrep(\xi;S,T;a,b)$ for all $a,b\in\R$.
\end{enumerate}
Let $G=(G_x)_{x\in U}$ be a family of vectors in $\Hil{}\iota$.
\begin{enumerate}[label=(\alph*),resume]
\item If $G$ depends on blocks, then $\bigotimes_u(\tilde G_x)_x=\Pi_G$; for all $a,b\in\R$,
$\Zrep(\Pi_G;S,T;a,b)=\prod_x\Zrep(\tilde G_x;S\cap B_x,T\cap B_x;a,b)$; and
$\ip{\Pi_G}{\Pi_G}=\prod_x\ip{\tilde G_x}{\tilde G_x}$.
\item Let $x\in U$, let $\iota'$ be a finite set, $e\colon\iota'\to B_x$ a bijection and
$F\in\Hil{}{\iota'}$ with $G_x(c)=F\bigl(m\mapsto c(e(m))\bigr)$ for every configuration $c$ on
$\iota$. Then $\tilde G_x\circ E=F$, with $E$ defined as before~(g) for the bijection $e$ onto $B_x$;
for all $a,b\in\R$,
\[
\Zrep(\tilde G_x;S\cap B_x,T\cap B_x;a,b)=\Zrep\bigl(F;\{m:e(m)\in S\},\{m:e(m)\in T\};a,b\bigr);
\]
and $\ip{\tilde G_x}{\tilde G_x}=\ip FF$.
\end{enumerate}
\end{proposition}
% Lean: blockRestriction_symm, sum_prod_blockRestriction, dotProduct_blockProduct, blockRestriction_piecewise, blockProduct_sum, blockProduct_smul, operatorExtension_qubitState_blockProduct, operatorExtension_matrixRpow_blockProduct, replicaOverlap_blockProduct (B0122/States/BlockProduct.lean), configurationEquiv, configurationEquiv_apply, configurationEquiv_symm_apply, regionPreimage, mem_regionPreimage, operatorExtension_qubitState_comp, operatorExtension_matrixRpow_comp, replicaOverlap_comp (B0122/States/Relabel.lean), blockFill, blockFactor, DependsOnBlocks, blockProduct_blockFactor, replicaOverlap_prod_of_dependsOnBlocks, star_dotProduct_prod_of_dependsOnBlocks, blockFactor_eq_comp, replicaOverlap_blockFactor_eq, star_dotProduct_blockFactor_eq (B0122/States/RegionFactor.lean)

\begin{proof}
(a) Reindex the sum over $c$ by the bijection $c\mapsto(c|_x)_x$; a sum over families of a product
of functions of the single members is the product of the sums. (b) The summand
$\cj{(\bigotimes_u\varphi)(c)}(\bigotimes_u\psi)(c)$ is $\prod_x\cj{\varphi_x(c|_x)}\psi_x(c|_x)$;
apply (a). (c) Expand $\prod_x\sum_kw_x(k)(c|_x)$ into a sum over $\tau$; the second identity is
$\prod_x\mu_x\varphi_x(c|_x)=\prod_x\mu_x\cdot\prod_x\varphi_x(c|_x)$.

(d) Fix $c$ and write $\Phi=\bigotimes_u\varphi$. By (E2) the left-hand side at $c$ is the sum over
$d,e$ of $[d=c\text{ off }S][e=c\text{ on }S]\,\Phi(e)\cj{\Phi(d\sqcup_Se)}(\bigotimes_uy)(d)$. The
two conditions hold if and only if $d|_x=c|_x$ off $S\cap B_x$ and $e|_x=c|_x$ on $S\cap B_x$ for
every block, and $(d\sqcup_Se)|_x=d|_x\sqcup_{S\cap B_x}e|_x$. Hence the summand is
$\prod_xH_x(d|_x,e|_x)$, where $H_x(d',e')$ is $\varphi_x(e')\cj{\varphi_x(d'\sqcup_{S\cap B_x}e')}y_x(d')$
if $d'=c|_x$ off $S\cap B_x$ and $e'=c|_x$ on $S\cap B_x$, and $0$ otherwise. Applying (a) to the sum
over $e$ and then to the sum over $d$ gives $\prod_x\sum_{d'}\sum_{e'}H_x(d',e')$, and by (E2) on
the block $B_x$ the factor for $x$ is the value at $c|_x$ of $\ext{S\cap B_x}{\rd{\varphi_x}{S\cap B_x}}y_x$.

(e) For each $x$, (E4) on the block $B_x$, for the positive semidefinite matrix
$\rd{\varphi_x}{S\cap B_x}$ (E3) and the vector $\varphi_x$, gives $\varphi_x=\sum_kw_x(k)$ with
$\ext{S\cap B_x}{\rd{\varphi_x}{S\cap B_x}}w_x(k)=\mu_x(k)w_x(k)$ and $\mu_x(k)\ge0$. For a family
$\tau=(\tau_x)_x$ of indices put $W_\tau=\bigotimes_u(w_x(\tau_x))_x$. By (d) and (c),
$\ext S{\rd{\bigotimes_u\varphi}S}W_\tau=\bigl(\prod_x\mu_x(\tau_x)\bigr)W_\tau$. Applying
$\ext S{\rd{\bigotimes_u\varphi}S^a}$ to $W_\tau$ therefore gives
$\bigl(\prod_x\mu_x(\tau_x)\bigr)^aW_\tau$, by (E3) and (E4); since all factors are nonnegative
this is $\prod_x\mu_x(\tau_x)^a\,W_\tau$, which by (c) and (E4) on each block equals
$\bigotimes_u\bigl(\ext{S\cap B_x}{\rd{\varphi_x}{S\cap B_x}^a}w_x(\tau_x)\bigr)_x$. Since
$\bigotimes_u\varphi=\sum_\tau W_\tau$ by (c), summing over $\tau$ and using (c) once more gives (e).

(f) By (E5), (e) for $(S,a)$ and for $(T,b)$, and (b), the overlap is the product over $x$ of
$\ip{\ext{S\cap B_x}{\rd{\varphi_x}{S\cap B_x}^a}\varphi_x}{\ext{T\cap B_x}{\rd{\varphi_x}{T\cap B_x}^b}\varphi_x}$,
which is $\Zrep(\varphi_x;S\cap B_x,T\cap B_x;a,b)$ by (E5).

(g) Evaluate both sides at a configuration $c$ on $\iota'$ by (E2) and reindex the two sums on the
left by $E^{-1}$. Since $(E^{-1}d)(k)=d(e(k))$, $(Ec)(e(k))=c(k)$ and $k\in e^{-1}S$ if and only if
$e(k)\in S$, we have $E^{-1}d=c$ off $e^{-1}S$ if and only if $d=Ec$ off $S$, $E^{-1}f=c$ on
$e^{-1}S$ if and only if $f=Ec$ on $S$, and $E(E^{-1}d\sqcup_{e^{-1}S}E^{-1}f)=d\sqcup_Sf$; so the
summands agree term by term with those of the right-hand side at $Ec$.

(h) By (E4) write $v=\sum_kw_k$ with $\ext S{\rd\xi S}w_k=\mu_kw_k$, $\mu_k\ge0$. By (g),
$w_k\circ E$ is an eigenvector of $\ext{e^{-1}S}{\rd{\xi\circ E}{e^{-1}S}}$ for $\mu_k$, so by (E3)
and (E4) both sides of (h), evaluated at $w_k$ in place of $v$, equal $\mu_k^a\,(w_k\circ E)$. Sum
over $k$.

(i) By (E5) and (h), the left-hand side is $\sum_c\cj{x(Ec)}\,y(Ec)$ with $x=\ext S{\rd\xi S^a}\xi$
and $y=\ext T{\rd\xi T^b}\xi$; since $E$ is a bijection this is $\ip xy$, the right-hand side by (E5).

(j) For every $c$ and $x$, the configurations $c$ and $\operatorname{fill}_x(c|_x)$ agree on $B_x$,
so $\tilde G_x(c|_x)=G_x(c)$; this is the first identity, and the other two follow from it by (f)
and (b).

(k) For a configuration $d$ on $\iota'$, $(\tilde G_x\circ E)(d)=G_x(\operatorname{fill}_x(Ed))
=F\bigl(m\mapsto(Ed)(e(m))\bigr)=F(d)$, because $e(m)\in B_x$. Then (i) for $e\colon\iota'\to B_x$
and the regions $S\cap B_x$, $T\cap B_x$, whose preimages are $\{m:e(m)\in S\}$ and
$\{m:e(m)\in T\}$, gives the overlap identity, and reindexing the sum by $E$ gives the norm identity.
\end{proof}

\subsection{Branches separated by labels}\label{sec:overlaps-branches}

The labels and the words \emph{determined on}, \emph{determined off} and \emph{supported in} are
those of the paragraph after \cref{def:extension}. For $M\in\N$ and $j\in\nset M$ let
$\epsilon_j\colon\nset M\to\{0,1\}$ be the word that is $1$ at $j$ and $0$ elsewhere, and let $0$
denote the word that is $0$ everywhere.

\begin{proposition}\label{prop:branch-additivity}
Let $S,T\subseteq\iota$.
\begin{enumerate}[label=(\alph*)]
\item Let $J$ be a finite set and let $r_A,r_C$ be labels on the configurations on $\iota$ with
values in $J$ such that $r_A$ is determined on $S$ and determined off $T$, and $r_C$ is determined
on $T$ and determined off $S$. Let $\beta_j\in\Hil{}\iota$ ($j\in J$) be such that $\beta_j(c)\ne0$
implies $r_A(c)=j$ and $r_C(c)=j$. Then for all real $a>0$ and $b>0$,
\[
\Zrep\Bigl(\sum_j\beta_j;S,T;a,b\Bigr)=\sum_j\Zrep(\beta_j;S,T;a,b).
\]
\item $\rd{z\beta}S=\abs z^2\,\rd\beta S$ for every $\beta\in\Hil{}\iota$ and $z\in\C$.
\item If $\rho$ is a positive semidefinite matrix indexed by the configurations on $S$ and $t\ge0$,
then $\ext S{(t\rho)^a}v=t^a\,\ext S{\rho^a}v$ for every $v\in\Hil{}\iota$ and $a\in\R$.
\item For every $\beta\in\Hil{}\iota$, every $z\in\C$ and all real $a>0$ and $b>0$,
$\Zrep(z\beta;S,T;a,b)=(\abs z^2)^{1+a+b}\,\Zrep(\beta;S,T;a,b)$.
\end{enumerate}
Let $M\in\N$, $R\in\Hil{}\iota$ and $B_0,\dots,B_{M-1}\in\Hil{}\iota$, and let $r_A,r_C$ be labels on
the configurations on $\iota$ with values in the words $\nset M\to\{0,1\}$.
\begin{enumerate}[label=(\alph*),resume]
\item Assume that $r_A$ is determined on $S$ and determined off $T$, that $r_C$ is determined on
$T$ and determined off $S$, that $R(c)\ne0$ implies $r_A(c)=0$ and $r_C(c)=0$, and that $B_j(c)\ne0$
implies $r_A(c)=\epsilon_j$ and $r_C(c)=\epsilon_j$ for every $j$. Then for all real $a>0$ and $b>0$,
\[
\Zrep\Bigl(R+\sum_jB_j;S,T;a,b\Bigr)=\Zrep(R;S,T;a,b)+\sum_j\Zrep(B_j;S,T;a,b).
\]
\item Assume that $R(c)\ne0$ implies $r_A(c)=0$ and that $B_j(c)\ne0$ implies $r_A(c)=\epsilon_j$
for every $j$. Then
$\ip{R+\sum_jB_j}{R+\sum_jB_j}=\ip RR+\sum_j\ip{B_j}{B_j}$ and $\ip R{\sum_jB_j}=0$.
\end{enumerate}
\end{proposition}
% Lean: pow_sum_of_mul_eq_zero, cfc_sum_of_mul_eq_zero, matrixRpow_sum_of_mul_eq_zero, matrixRpow_eq_mul, operatorExtension_mulVec_support, qubitState_mulVec_support, qubitState_mulVec_eq_zero, piEquivPiSubtypeProd_symm_eq_of_notMem, piEquivPiSubtypeProd_symm_eq_of_mem, qubitState_sum, qubitState_mul_eq_zero, operatorExtension_matrixRpow_sum, sum_mulVec_sum_eq, star_sum_dotProduct_sum_of_support, replicaOverlap_sum, qubitState_smul, operatorExtension_matrixRpow_smul_mulVec, replicaOverlap_smul (B0122/States/Branches.lean), pi_single_one_ne_zero, pi_single_one_eq_iff, labelTerm, labelTerm_zero, labelTerm_single, labelTerm_other, sum_labelTerm, sum_apply_labelTerm, labelTerm_support, replicaOverlap_zero, replicaOverlap_add_sum, star_add_sum_dotProduct, star_dotProduct_sum_eq_zero (B0122/States/LabelSum.lean), cfc_mul_cfc, cfc_congr_eigenvalues, cfc_id_eq (B0077/Spectral/Interpolation.lean)

\begin{proof}
(a) For two branches the mechanism is visible in block form. Let $J=\{0,1\}$ and order the
configurations $x$ on $S$ by the value of $r_A$, which depends only on $x$ because $r_A$ is
determined on $S$. Then $\rd{\beta_0+\beta_1}S=\rd{\beta_0}S+\rd{\beta_1}S+X+X^*$ with
$X(x,y)=\sum_z\beta_0(x\sqcup z)\cj{\beta_1(y\sqcup z)}$. The matrix $\rd{\beta_j}S$ lives in the
diagonal block $\{r_A=j\}\times\{r_A=j\}$, and $X$ in the off-diagonal block. The coherence $X$
vanishes because $r_C$ is determined off $S$: a nonzero term would give
$0=r_C(x\sqcup z)=r_C(y\sqcup z)=1$, since $x\sqcup z$ and $y\sqcup z$ agree off $S$. So
$\rd{\beta_0+\beta_1}S=\operatorname{diag}\bigl(\rd{\beta_0}S,\rd{\beta_1}S\bigr)$, its power $a>0$ is
$\operatorname{diag}\bigl(\rd{\beta_0}S^a,\rd{\beta_1}S^a\bigr)$, and $\ext S{\rd{\beta_0}S^a}$
annihilates $\beta_1$ and preserves the support of $\beta_0$; for $T$ the roles of $r_A$ and $r_C$
are exchanged.
The general case follows the same route through seven facts. In (1) to (3), $n$ is a finite set
and $(M_j)_{j\in J}$ are matrices indexed by $n$ with $M_jM_k=0$ for $j\ne k$.

(1) $(\sum_jM_j)^m=\sum_jM_j^m$ for every integer $m\ge1$, by induction on $m$: for $k\ne j$,
$M_j^mM_k=M_j^{m-1}(M_jM_k)=0$.

(2) If all $M_j$ and $\sum_jM_j$ are Hermitian and $f\colon\R\to\R$ has $f(0)=0$, then
$f(\sum_jM_j)=\sum_jf(M_j)$: a real polynomial $p=\sum_ip_iX^i$ with $p=f$ on $0$ and on the
eigenvalues of $\sum_jM_j$ and of all $M_j$ has $p_0=0$, represents $f$ at all these matrices as
in (E1), and $p(\sum_jM_j)=\sum_jp(M_j)$ by (1).

(3) Under the hypotheses of (2), $(\sum_jM_j)^a=\sum_jM_j^a$ for every $a>0$, by (2) with
$f(x)=x^a$, since $0^a=0$ for $a\ne0$.

(4) If $\rho$ is positive semidefinite and $a>0$, then $\rho^a=\rho\,\rho^{a-1}=\rho^{a-1}\rho$,
because $\lambda^a=\lambda\cdot\lambda^{a-1}$ for every eigenvalue $\lambda\ge0$ (both sides vanish
at $\lambda=0$ since $a\ne0$) and the Hermitian functional calculus is multiplicative.

(5) Let $r$ be a label with values in $J$ and $j\in J$. (5a) If $r$ is determined off $S$ and $v$ is
supported in $\{r=j\}$, then so is $\ext SMv$ for every matrix $M$: a nonzero term of
$\sum_{c'}\ext SM(c,c')v(c')$ has $c'=c$ off $S$ and $r(c')=j$. (5b) If $r$ is determined on $S$ and
$\beta$ is supported in $\{r=j\}$, then $\ext S{\rd\beta S}v$ is supported in $\{r=j\}$ for every
$v$: a nonzero term of (E2) has $e=c$ on $S$ and $\beta(e)\ne0$. (5c) If moreover $v(c)=0$ whenever
$r(c)=j$, then $\ext S{\rd\beta S}v=0$: in (E2), $\beta(d\sqcup_Se)\ne0$ gives $r(d)=j$, as
$d\sqcup_Se$ agrees with $d$ on $S$, and then $v(d)=0$.

(6) Let $r$ be a label with values in $J$. (6a) If $r$ is determined off $S$ and each $\beta_j$ is
supported in $\{r=j\}$, then $\rd{\sum_j\beta_j}S=\sum_j\rd{\beta_j}S$, the coherences vanishing as
in the case of two branches. (6b) If $r$ is determined on $S$, $\beta$ is supported in $\{r=j\}$,
$\gamma$ in $\{r=k\}$ and $j\ne k$, then $\rd\beta S\rd\gamma S=0$: in a term
$\rd\beta S(x,w)\rd\gamma S(w,y)$, a nonzero first factor gives $r(w\sqcup z)=j$ for some $z$, and
then $\gamma(w\sqcup z')=0$ for every $z'$, since $w\sqcup z'$ agrees with $w\sqcup z$ on $S$.
(6c) If $r_{\mathrm{in}}$ is determined on $S$, $r_{\mathrm{out}}$ determined off $S$,
$\beta_j(c)\ne0$ implies $r_{\mathrm{in}}(c)=j=r_{\mathrm{out}}(c)$, and $a>0$, then
$\ext S{\rd{\sum_j\beta_j}S^a}=\sum_j\ext S{\rd{\beta_j}S^a}$, by (6a) for $r_{\mathrm{out}}$, (6b)
for $r_{\mathrm{in}}$, (E3), (3) and the additivity of $\ext S\cdot$ (E1).

(7) If $P_j\beta_k=0$ for $j\ne k$, then $(\sum_jP_j)(\sum_k\beta_k)=\sum_jP_j\beta_j$; and if
$x_j,y_j$ are supported in $\{r=j\}$ for a label $r$, then $\ip{\sum_jx_j}{\sum_jy_j}=\sum_j\ip{x_j}{y_j}$,
since at every configuration $c$ only the terms with $j=r(c)$ can be nonzero.

Put $P_j=\ext S{\rd{\beta_j}S^a}$ and $Q_j=\ext T{\rd{\beta_j}T^b}$. By (6c), with
$(r_{\mathrm{in}},r_{\mathrm{out}})=(r_A,r_C)$ and the set $S$, and with $(r_C,r_A)$ and the set $T$,
the two powers of the marginals of $\sum_j\beta_j$ are $\sum_jP_j$ and $\sum_jQ_j$. Let $j\ne k$. By
(4) and (E1), $P_j\beta_k=\ext S{\rd{\beta_j}S^{a-1}}\bigl(\ext S{\rd{\beta_j}S}\beta_k\bigr)=0$ by (5c)
for $r_A$, and likewise $Q_j\beta_k=0$ by (5c) for $r_C$. Moreover $P_j\beta_j$ is supported in
$\{r_C=j\}$ by (5a), and so is $Q_j\beta_j=\ext T{\rd{\beta_j}T}\bigl(\ext T{\rd{\beta_j}T^{b-1}}\beta_j\bigr)$
by (4) and (5b). By (E5) and (7),
\[
\Zrep\Bigl(\sum_j\beta_j;S,T;a,b\Bigr)
=\Bigl\langle\sum_jP_j\beta_j,\ \sum_jQ_j\beta_j\Bigr\rangle
=\sum_j\ip{P_j\beta_j}{Q_j\beta_j}=\sum_j\Zrep(\beta_j;S,T;a,b).
\]

(b) Each term of the defining sum is multiplied by $z\cj z=\abs z^2$.

(c) By (E4) write $v=\sum_kw_k$ with $\ext S\rho\,w_k=\mu_kw_k$, $\mu_k\ge0$. Then
$\ext S{t\rho}w_k=t\mu_kw_k$ by (E1), and (E4) for $t\rho$ and for $\rho$ gives
$\ext S{(t\rho)^a}w_k=(t\mu_k)^aw_k=t^a\mu_k^aw_k=t^a\,\ext S{\rho^a}w_k$, as $t,\mu_k\ge0$. Sum over $k$.

(d) If $z=0$, both sides vanish, by (E5) and $0^{1+a+b}=0$. Let $z\ne0$ and $t=\abs z^2>0$. By (b),
(c) for $\rho=\rd\beta S$ (E3) and linearity, $\ext S{\rd{z\beta}S^a}(z\beta)=t^az\,\ext S{\rd\beta S^a}\beta$,
and likewise for $(T,b)$. By (E5), $\Zrep(z\beta;S,T;a,b)=\cj{t^az}\,t^bz\,\Zrep(\beta;S,T;a,b)=t^{1+a+b}\,\Zrep(\beta;S,T;a,b)$,
since $t^a$ is real, $\cj zz=t$ and $t>0$.

(e), (f) The words satisfy $\epsilon_j\ne0$, and $\epsilon_j=\epsilon_k$ only for $j=k$. For a word
$r$ put $\beta_r=[r=0]\,R+\sum_j[r=\epsilon_j]\,B_j$, with $[\cdot]$ the indicator. Then $\beta_0=R$,
$\beta_{\epsilon_j}=B_j$ and $\beta_r=0$ for every other word, so $\sum_r\beta_r=R+\sum_jB_j$ and
$\sum_r\Phi(\beta_r)=\Phi(R)+\sum_j\Phi(B_j)$ for every map $\Phi$ into a commutative additive monoid
with $\Phi(0)=0$. Under the hypotheses of (e), $\beta_r(c)\ne0$ implies $r_A(c)=r=r_C(c)$; so (a),
with $J$ the set of all words, and $\Phi(v)=\Zrep(v;S,T;a,b)$ give (e). Under those of (f),
$\beta_r(c)\ne0$ implies $r_A(c)=r$; so (7) for the label $r_A$ and $\Phi(v)=\ip vv$ give the first
identity of (f). For the second, $R(c)\ne0$ gives $r_A(c)=0$, and then $B_j(c)=0$ for every $j$,
since otherwise $\epsilon_j=0$.
\end{proof}

\subsection{The cube-root vector}\label{sec:gadget-cube-root}

This subsection and the next compute the replica overlaps of the cube-root vector and of the marked
vectors defined below. Higuchi and Sudbery~\cite[\S3]{HiguchiSudbery2000} study the four-qubit state
$6^{-1/2}\bigl(\ket{0011}+\ket{1100}+e^{2\pi i/3}(\ket{0101}+\ket{1010})+e^{4\pi i/3}(\ket{0110}+\ket{1001})\bigr)$
and give its two-qubit reduced states (their eq.~(3.1)). The proof of \cref{prop:cube-root} writes the cube-root vector $\crv{\om}{s_\chi}$ as $s_\chi\bigl(\ket{0011}+\ket{1100}+\om(\ket{0101}+\ket{1010})
+\om^2(\ket{0110}+\ket{1001})\bigr)$ and computes its overlaps from three Schmidt decompositions. Since $\om=e^{2\pi i/3}$ and
$\om^2=e^{4\pi i/3}$, the vector $\crv{\om}{1/\sqrt6}$ is the state of Higuchi and Sudbery. For $\om'=\om$ and $s=s_\chi=1/\sqrt6$,
\cref{prop:cube-root} gives the overlap $\Zom(a,b)$; the conjugate root gives its complex conjugate
(\cref{prop:marked}(c)). \Cref{prop:marked} transfers both values to the six-qubit marked vectors,
with the factor $s^{1+a+b}$ of the marker and the reference contribution $(1-s)^{1+a+b}$. In the
lattice vectors of \cref{sec:lattice}, qubit $5$ of a marked vector sits at the left edge neighbour
$P_L$, and the two overlaps of \cref{prop:marked}(d) enter the overlaps of the branch vectors for
the regions $A_L,B_L,C_L$ and $A_L\cup\{P_L\},B_L,C_L$ (\cref{prop:closed-form}(g)).
% Lean: exp_two_pi_div_three, exp_four_pi_div_three, cubeRootVector_apply_of_root, cor_cubeRoot_closed_form (P0040/Gadget.lean), cubeRootNormalization (B0122/States/MarkedState.lean), primitiveCubeRoot (B0122/Analysis/CubeRootOverlap.lean)

\begin{definition}\label{def:scalars}
Put $\om=-\frac12+\frac{\sqrt3}2i$ and, for $t\in\R$,
\[
\cpl(t)=\frac{2^{-t}+6^{-t}}2,\qquad\cmi(t)=\frac{2^{-t}-6^{-t}}2,\qquad
\swr(t)=\frac{1-3^{-t}}{1+3^{-t}}.
\]
For $a,b\in\R$ put $\Zom(a,b)=\cpl(a)\cpl(b)+\om\,\cmi(a)\cmi(b)$, and let $Z_+=\Zom$ and
$Z_-=\cj{\Zom}$. For $a,b,s\in\R$ and $\sigma\in\{+,-\}$ the \emph{marked overlap} is
\[
\Mk(a,b,s,\sigma)=(1-s)^{1+a+b}+s^{1+a+b}\,Z_\sigma(a,b),
\]
with the real powers of \cref{sec:conventions}.
\end{definition}
% Lean: primitiveCubeRoot, identityCoeff, swapCoeff, swapRatio, cubeRootOverlap, markedOverlap (B0122/Analysis/CubeRootOverlap.lean)

On four qubits $\nset4$ we write $\ket{c_0c_1c_2c_3}$ for the basis vector of the configuration
$(c_0,c_1,c_2,c_3)$, and similarly on two qubits.

\begin{definition}\label{def:cube-root-vector}
For $\om',s\in\C$ let $t=(\om'-\om'^2)s/2$ and let
\begin{align*}
L_0&=\ket{00},& L_1&=\ket{11},& L_2&=\ket{01}+\ket{10},& L_3&=\ket{01}-\ket{10},\\
R_0&=s\ket{11},& R_1&=s\ket{00},& R_2&=-\tfrac s2\bigl(\ket{01}+\ket{10}\bigr),&
R_3&=t\bigl(\ket{01}-\ket{10}\bigr).
\end{align*}
The \emph{cube-root vector} is the vector $\crv{\om'}s$ on $\nset4$ with
$\crv{\om'}s(c)=\sum_{i=0}^3L_i(c_0,c_1)\,R_i(c_2,c_3)$. For $\sigma\in\{+,-\}$ put $\om_+=\om$ and
$\om_-=\cj\om$, and put $s_\chi=1/\sqrt6$.
\end{definition}
% Lean: schmidtLeftZeroOne, schmidtRightZeroOne, schmidtTermZeroOne, schmidtTermZeroOne_apply, cubeRootVector (B0122/States/CubeRootState.lean), signedCubeRoot, cubeRootNormalization (B0122/States/MarkedState.lean)

\begin{definition}\label{def:marked-vector}
For $s\in\R$ and a vector $\psi$ on $\nset4$ let $\beta_\psi$ be the vector on $\nset6$ that is the
block product, over the blocks $\{0,1\}$ and $\{2,3,4,5\}$, of the basis vector of the
configuration $(1,1)$ on $\{0,1\}$ and of $\psi$ read on $\{2,3,4,5\}$ through $k\mapsto k+2$, so
that $\beta_\psi(c)=\psi(c_2,c_3,c_4,c_5)$ if $c_0=c_1=1$ and $\beta_\psi(c)=0$ otherwise. The
\emph{marked vector} is
\[
\mv s\psi=\sqrt{1-s}\;e_{000000}+\sqrt s\;\beta_\psi,
\]
and for $\sigma\in\{+,-\}$ the \emph{marked cube-root vector} is
$m_{s,\sigma}=\mv s{\crv{\om_\sigma}{s_\chi}}$.
\end{definition}
% Lean: markerBlock, siteQubit, siteEquiv, markerFactor, markerBranch, markedVector, blockProduct_markerFactor_apply, markedCubeRootVector (B0122/States/MarkedState.lean), configurationEquiv (B0122/States/Relabel.lean)

For a set $\iota$ of qubits, $S\subseteq\iota$ and functions $u$ on the configurations on $S$ and $w$
on the configurations on $\iota\setminus S$, the \emph{split product} $u\otimes_Sw\in\Hil{}\iota$ is
$(u\otimes_Sw)(c)=u(c|_S)\,w(c|_{\iota\setminus S})$. For a vector on two qubits $q,q'$ (or three
qubits $q,q',q''$) of $\nset4$ we write $\ket{c_qc_{q'}}$ (or $\ket{c_qc_{q'}c_{q''}}$) for its basis
vectors. For $i\in\nset4$ let $\phi_i=L_i\otimes_{\{0,1\}}R_i$ be the $i$-th term of
$\crv{\om'}s=\sum_i\phi_i$ in \cref{def:cube-root-vector}. For $\om',s\in\C$ put $t'=(1-\om')s/2$
and define, on the qubits $1,2$ and $0,3$,
\begin{align*}
L'_0&=\ket{01}+\ket{10},& L'_1&=\ket{01}-\ket{10},& L'_2&=\ket{00},& L'_3&=\ket{11},\\
R'_0&=-\tfrac{\om'^2s}2\bigl(\ket{01}+\ket{10}\bigr),& R'_1&=t'\bigl(\ket{01}-\ket{10}\bigr),&
R'_2&=\om'^2s\ket{11},& R'_3&=\om'^2s\ket{00},
\end{align*}
where $L'_i$ is read in $(c_1,c_2)$ and $R'_i$ in $(c_0,c_3)$, and $\phi'_i(c)=L'_i(c_1,c_2)R'_i(c_0,c_3)$.
On the qubits $0,1,3$ and $2$ define
\[
L''_0=\om's\ket{011}+\om'^2s\ket{101}+s\ket{110},\qquad
L''_1=s\ket{001}+\om'^2s\ket{010}+\om's\ket{100},\qquad R''_0=\ket0,\quad R''_1=\ket1,
\]
where $L''_i$ is read in $(c_0,c_1,c_3)$ and $R''_i$ in $c_2$, and $\phi''_i(c)=L''_i(c_0,c_1,c_3)R''_i(c_2)$.

\begin{proposition}\label{prop:cube-root}
Let $\om',s\in\C$ with $\om'^2+\om'+1=0$, $\cj{\om'}=\om'^2$, $s^2=1/6$ and $\cj s=s$, and let
$\chi=\crv{\om'}s$.
\begin{enumerate}[label=(\alph*)]
\item For every $a\in\R$,
\begin{align*}
\ext{\{0,1\}}{\rd\chi{\{0,1\}}^a}\chi&=(\tfrac16)^a\chi+\bigl((\tfrac12)^a-(\tfrac16)^a\bigr)\phi_3,\\
\ext{\{1,2\}}{\rd\chi{\{1,2\}}^a}\chi&=(\tfrac16)^a\chi+\bigl((\tfrac12)^a-(\tfrac16)^a\bigr)\phi'_1,\\
\ext{\{0,1,3\}}{\rd\chi{\{0,1,3\}}^a}\chi&=(\tfrac12)^a\chi .
\end{align*}
\item $\ip\chi\chi=1$, $\ip{\phi_3}\chi=\frac12$, $\ip\chi{\phi'_1}=\frac12$ and
$\ip{\phi_3}{\phi'_1}=\frac{1+\om'}4$.
\item For all $a,b\in\R$,
\begin{align*}
\Zrep(\chi;\{0,1\},\{1,2\};a,b)&=\cpl(a)\cpl(b)+\om'\,\cmi(a)\cmi(b),\\
\Zrep(\chi;\{0,1,3\},\{1,2\};a,b)&=(\tfrac12)^a\,\frac{(\frac12)^b+(\frac16)^b}2 .
\end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
The proof runs through three steps. First, the three expansions. From $\om'^2+\om'+1=0$ we get
$\om'^2=-1-\om'$ and, by $\om'^3-1=(\om'-1)(\om'^2+\om'+1)$, $\om'^3=1$. Evaluate the three sums at
each of the sixteen configurations of $\nset4$. The terms $\phi_0,\phi_1$ contribute $s$ at $0011$ and
$1100$; the terms $\phi_2,\phi_3$ contribute $-\frac s2+t=\om's$ at $0101$ and $1010$ and
$-\frac s2-t=\om'^2s$ at $0110$ and $1001$; so
\[
\chi=s\bigl(\ket{0011}+\ket{1100}\bigr)+\om's\bigl(\ket{0101}+\ket{1010}\bigr)
+\om'^2s\bigl(\ket{0110}+\ket{1001}\bigr).
\]
In $\sum_i\phi'_i$, the terms $\phi'_2,\phi'_3$ contribute $\om'^2s$ at $1001$ and $0110$, and
$\phi'_0,\phi'_1$ contribute $-\frac{\om'^2s}2+t'=s$ at $0011$ and $1100$ and $-\frac{\om'^2s}2-t'=\om's$
at $1010$ and $0101$; in $\sum_i\phi''_i$ the six possibly nonzero values are read off directly. All
three sums vanish at the other configurations, so $\chi=\sum_i\phi_i=\sum_i\phi'_i=\sum_i\phi''_i$, three
split products across $\{0,1\}$, $\{1,2\}$ and $\{0,1,3\}$.

Second, the eigenvalues. In each expansion the left factors are pairwise orthogonal and so are the
right factors: two factors either have disjoint supports or are $\ket{01}\pm\ket{10}$ up to scalars.
For $\psi=\sum_iu_i\otimes_Sw_i$ with pairwise orthogonal $u_i$ and pairwise orthogonal $w_i$,
$\rd\psi S(x,y)=\sum_i\nrm{w_i}^2u_i(x)\cj{u_i(y)}$ by the orthogonality of the $w_i$, and then (E2)
and the orthogonality of the $u_i$ give
$\ext S{\rd\psi S}(u_j\otimes_Sw_j)=\nrm{w_j}^2\nrm{u_j}^2\,u_j\otimes_Sw_j$. Here
$\abs{\om'}^2=\om'^3=1$, $\abs s^2=\frac16$ and
$\abs{\om'-\om'^2}^2=\abs{1-\om'}^2=2-\om'-\om'^2=3$, so $4\abs t^2=4\abs{t'}^2=\frac12$, and the
products $\nrm{R_j}^2\nrm{L_j}^2$, $\nrm{R'_j}^2\nrm{L'_j}^2$ and $\nrm{R''_j}^2\nrm{L''_j}^2$ are
$(\frac16,\frac16,\frac16,\frac12)$, $(\frac16,\frac12,\frac16,\frac16)$ and $(\frac12,\frac12)$.

(a) Since $\rd\chi X$ is positive semidefinite (E3) and $\ext X{\rd\chi X^a}$ multiplies an
eigenvector of $\ext X{\rd\chi X}$ by the $a$-th power of its eigenvalue (E4), the first operator
gives $(\frac16)^a(\phi_0+\phi_1+\phi_2)+(\frac12)^a\phi_3$, which is the stated expression since
$\chi=\sum_i\phi_i$; the second likewise with the large eigenvalue at $\phi'_1$; the third gives
$(\frac12)^a(\phi''_0+\phi''_1)=(\frac12)^a\chi$.

(b) Expand over the sixteen configurations with the values of $\chi$ above, $\phi_3=t$ at
$0101,1010$ and $-t$ at $0110,1001$, and $\phi'_1=t'$ at $0011,1100$ and $-t'$ at $0101,1010$, using
$\cj{\om'}=\om'^2$, $\cj s=s$, $\om'^3=1$ and $s^2=\frac16$: $\ip\chi\chi=6\abs s^2=1$;
$\ip{\phi_3}\chi=2\cj t\,(\om'-\om'^2)s=\abs{\om'-\om'^2}^2\abs s^2=\frac12$;
$\ip\chi{\phi'_1}=2\cj s\,t'(1-\cj{\om'})=s^2(1-\om')(1-\om'^2)=\frac12$; and
$\ip{\phi_3}{\phi'_1}=-2\cj tt'=-\frac{s^2}2(\om'^2-\om')(1-\om')=-\frac1{12}(2\om'^2-\om'-1)=\frac{1+\om'}4$.

(c) Put $p=2^{-a}$, $q=6^{-a}$, $P=2^{-b}$, $Q=6^{-b}$, all real, using $(1/x)^a=x^{-a}$ for
$x\ge0$. By (E5) and (a), $\Zrep(\chi;\{0,1\},\{1,2\};a,b)=\ip{q\chi+(p-q)\phi_3}{Q\chi+(P-Q)\phi'_1}$,
which by (b) is $qQ+\frac{q(P-Q)}2+\frac{(p-q)Q}2+\frac{(1+\om')(p-q)(P-Q)}4
=\frac{(p+q)(P+Q)}4+\om'\frac{(p-q)(P-Q)}4=\cpl(a)\cpl(b)+\om'\cmi(a)\cmi(b)$. Likewise
$\Zrep(\chi;\{0,1,3\},\{1,2\};a,b)=\ip{p\chi}{Q\chi+(P-Q)\phi'_1}=p\bigl(Q+\frac{P-Q}2\bigr)=p\,\frac{P+Q}2$.
\end{proof}

\subsection{The marked vectors}\label{sec:gadget-marked}

The six qubits $\nset6$ of a marked vector form the blocks $\{0,1\}$ and $\{2,3,4,5\}$ of
\cref{def:marked-vector}, and $k\mapsto k+2$ is a bijection from $\nset4$ to the second block.
For $S\subseteq\nset6$ put $S'=\{k\in\nset4:k+2\in S\}$.

\begin{proposition}\label{prop:marked}
Let $s\in\R$ with $0\le s\le1$.
\begin{enumerate}[label=(\alph*)]
\item For every vector $\psi$ on $\nset4$ and all $S,T\subseteq\nset6$ with $0\in S$, $1\notin S$,
$0\notin T$ and $1\in T$, and for all real $a>0$ and $b>0$,
\[
\Zrep\bigl(\mv s\psi;S,T;a,b\bigr)=(1-s)^{1+a+b}+s^{1+a+b}\,\Zrep(\psi;S',T';a,b).
\]
\item For every vector $\psi$ on $\nset4$,
$\ip{\mv s\psi}{\mv s\psi}=(1-s)+s\,\ip\psi\psi$.
\item For $\sigma\in\{+,-\}$: $\om_\sigma^2+\om_\sigma+1=0$ and $\cj{\om_\sigma}=\om_\sigma^2$;
$s_\chi^2=\frac16$ and $\cj{s_\chi}=s_\chi$; for all $a,b\in\R$,
$\Zrep(\crv{\om_\sigma}{s_\chi};\{0,1\},\{1,2\};a,b)=Z_\sigma(a,b)$ and
$\Zrep(\crv{\om_\sigma}{s_\chi};\{0,1,3\},\{1,2\};a,b)=(\frac12)^a\bigl((\frac12)^b+(\frac16)^b\bigr)/2$;
and $\{0,2,3\}'=\{0,1\}$, $\{1,3,4\}'=\{1,2\}$, $\{0,2,3,5\}'=\{0,1,3\}$.
\item For $\sigma\in\{+,-\}$: $\ip{m_{s,\sigma}}{m_{s,\sigma}}=1$, and for all real $a>0$ and $b>0$,
\begin{align*}
\Zrep\bigl(m_{s,\sigma};\{0,2,3\},\{1,3,4\};a,b\bigr)&=\Mk(a,b,s,\sigma),\\
\Zrep\bigl(m_{s,\sigma};\{0,2,3,5\},\{1,3,4\};a,b\bigr)&=(1-s)^{1+a+b}+s^{1+a+b}\,(\tfrac12)^a\,
\frac{(\frac12)^b+(\frac16)^b}2,
\end{align*}
the last number being real.
\end{enumerate}
\end{proposition}
% Lean: markerBlock, siteQubit, siteEquiv, markerFactor, markerBranch, markedVector, blockProduct_markerFactor_apply, markerBranch_support, norm_sq_sqrt_ofReal, replicaOverlap_markedVector, regionPreimage_marker_zeroTwoThree, regionPreimage_marker_oneThreeFour, regionPreimage_marker_zeroTwoThreeFive, primitiveCubeRoot_sq_add_add_one, star_primitiveCubeRoot, cubeRootNormalization, cubeRootNormalization_sq, star_cubeRootNormalization, signedCubeRoot, signedCubeRoot_sq_add_add_one, star_signedCubeRoot, replicaOverlap_signedCubeRoot, replicaOverlap_signedCubeRoot_zeroOneThree, markedCubeRootVector, replicaOverlap_markedCubeRootVector, replicaOverlap_markedCubeRootVector_zeroTwoThreeFive (B0122/States/MarkedState.lean), star_ofReal_sqrt_mul_self, star_markedVector_dotProduct, star_markedCubeRootVector_dotProduct (B0122/States/MarkedNorm.lean), markedOverlap (B0122/Analysis/CubeRootOverlap.lean), operatorExtension_qubitState_basisVector, star_basisVector_dotProduct, replicaOverlap_of_eigen, replicaOverlap_basisVector (B0122/States/BasisState.lean)

\begin{proof}
Write $\mv s\psi=\beta_0+\beta_1$ with $\beta_0=\sqrt{1-s}\,e_{000000}$ and
$\beta_1=\sqrt s\,\beta_\psi$. By \cref{def:marked-vector}, $\beta_\psi(c)\ne0$ implies
$c_0=c_1=1$, so $\beta_j(c)\ne0$ implies $c_0=c_1=j$ for $j\in\{0,1\}$. For $x\ge0$,
$\abs{\sqrt x}^2=x$. A basis vector $e_p$ satisfies $\ext S{\rd{e_p}S}e_p=e_p$, since in (E2) only
$d=e=p$ contributes; hence $\ip{e_p}{e_p}=1$ and $\Zrep(e_p;S,T;a,b)=1$ by (E4) and (E5).

(a) Take $J=\{0,1\}$ and the labels $r_A(c)=c_0$ and $r_C(c)=c_1$. Since $0\in S$ and $0\notin T$,
$r_A$ is determined on $S$ and off $T$; since $1\in T$ and $1\notin S$, $r_C$ is determined on $T$
and off $S$. By \cref{prop:branch-additivity}(a) and~(d),
\[
\Zrep(\mv s\psi;S,T;a,b)=(1-s)^{1+a+b}\,\Zrep(e_{000000};S,T;a,b)+s^{1+a+b}\,\Zrep(\beta_\psi;S,T;a,b).
\]
The first overlap is $1$. The vector $\beta_\psi$ is the block product of the basis vector of
$(1,1)$ on $\{0,1\}$ and of $\psi$ read through $k\mapsto k+2$, so by \cref{prop:block-product}(f)
its overlap is the product of the overlap of that basis vector, which is $1$, and of the overlap of
$\psi$ read through $k\mapsto k+2$ for the regions $S\cap\{2,3,4,5\}$ and $T\cap\{2,3,4,5\}$, which
is $\Zrep(\psi;S',T';a,b)$ by \cref{prop:block-product}(i) for the bijection $k\mapsto k+2$.

(b) The vectors $\beta_0$ and $\beta_1$ have disjoint supports, so
$\ip{\mv s\psi}{\mv s\psi}=\ip{\beta_0}{\beta_0}+\ip{\beta_1}{\beta_1}
=(1-s)\ip{e_{000000}}{e_{000000}}+s\,\ip{\beta_\psi}{\beta_\psi}$. Here
$\ip{e_{000000}}{e_{000000}}=1$, and by \cref{prop:block-product}(b) $\ip{\beta_\psi}{\beta_\psi}$
is the product of $1$ and of the squared norm of $\psi$ read through $k\mapsto k+2$, which equals
$\ip\psi\psi$ after reindexing by that bijection.

(c) For $\om=-\frac12+\frac{\sqrt3}2i$, the real and imaginary parts of $\om^2+\om+1$ are
$\frac14-\frac34-\frac12+1=0$ and $-\frac{\sqrt3}2+\frac{\sqrt3}2=0$, using $\sqrt3^2=3$, and
$\cj\om=-\frac12-\frac{\sqrt3}2i=\om^2$. For $\om_-=\cj\om$, conjugating gives
$\cj\om^2+\cj\om+1=0$, and $\cj{\cj\om}=\om=\om^4=(\cj\om)^2$ since $\om^3=1$ by
$\om^3-1=(\om-1)(\om^2+\om+1)$. Next $s_\chi^2=(\sqrt6^{-1})^2=\frac16$ and $s_\chi$ is real. Hence
\cref{prop:cube-root}(c) applies to $\om'=\om_\sigma$ and $s=s_\chi$: the first overlap is
$\cpl(a)\cpl(b)+\om_\sigma\cmi(a)\cmi(b)$, which is $\Zom(a,b)$ for $\sigma=+$ and, since $\cpl,\cmi$
are real, $\cj{\Zom(a,b)}$ for $\sigma=-$; the second is as stated. The three preimages are checked
qubit by qubit: $k+2\in\{0,2,3\}$ if and only if $k\in\{0,1\}$, and similarly for the other two.

(d) By (b) and \cref{prop:cube-root}(b), $\ip{m_{s,\sigma}}{m_{s,\sigma}}=(1-s)+s=1$. By (a) for
$S=\{0,2,3\}$ or $S=\{0,2,3,5\}$ and $T=\{1,3,4\}$, which satisfy its hypotheses, by the preimages
of (c) and by the two overlaps of (c), the first overlap is
$(1-s)^{1+a+b}+s^{1+a+b}Z_\sigma(a,b)=\Mk(a,b,s,\sigma)$ (\cref{def:scalars}) and the second is
the stated real number.
\end{proof}

\section{Replica-index concentration}\label{sec:concentration}

We first study the scalars of \cref{def:scalars}, which describe one six-qubit block of the
lattice vectors. \Cref{prop:argument-bound} collects elementary facts on $\cpl$, $\cmi$, $\swr$ and
$\Zom$ and bounds the argument of $\Zom(a,b)$ from below by the number $\theta_\eta$ of
\cref{thm:main} for $a,b\ge\eta$; with it the proof of \cref{thm:main} shows that $k(\eta)/2$
marked blocks suffice. \Cref{lem:marked-overlap} gives the bounds on the marked overlap $\Mk$ that
the concentration argument of \cref{sec:concentration-main} needs, and \cref{prop:marker-sweep}
shows that, once $N\arg\Zom(a,b)>\pi$, the phase of $\Mk(a,b,s,\sigma)^N$ takes every value on the
unit circle as the marker weight $s$ runs through $[0,1]$ and $\sigma$ through $\{+,-\}$; it also
chooses the marker weights for all points at once and proves that the phases of $\Mk^N$ are
equicontinuous in $(a,b)$, uniformly in $s$ and $\sigma$. The equicontinuity enters
\cref{prop:uniform}(c) and the choice enters the proof of \cref{thm:general}.

\subsection{The scalars and the argument bound}\label{sec:block-argument}

\begin{proposition}\label{prop:argument-bound}
\begin{enumerate}[label=(\alph*)]
\item Let $\eta>0$ and let $a,b\in\R$ with $\eta\le a$ and $\eta\le b$. Then
\[
\sqrt{\frac{\frac34\,\bigl(\swr(\eta)^2\bigr)^2}{1-\swr(\eta)^2+\bigl(\swr(\eta)^2\bigr)^2}}
\le\arg\Zom(a,b);
\]
that is, $\theta_\eta\le\arg\Zom(a,b)$ with $\theta_\eta$ and $r_\eta=\swr(\eta)^2$ as in
\cref{thm:main}.
\item For every $t\in\R$: $6^{-t}=2^{-t}3^{-t}$, $\cpl(t)>0$, $\cmi(t)=\swr(t)\cpl(t)$ and
$\swr(t)<1$. For $s\le t$: $\swr(s)\le\swr(t)$ and $\cpl(t)\le\cpl(s)$. Moreover $\swr(1)=1/2$.
\item For every $t>0$: $3^{-t}<1$ and $\swr(t)>0$.
\item For every $t\ge0$: $2^{-t}\le1$, $3^{-t}\le1$, $6^{-t}\le2^{-t}$, $\cmi(t)\ge0$ and
$\cpl(t)\le1$. Moreover $\abs\om\le1$.
\item For all $a,b\in\R$, $\Zom(a,b)=\cpl(a)\cpl(b)\bigl(1+\om\,\swr(a)\swr(b)\bigr)$, and for every
$r\in\R$,
\[
\Re(1+\om r)=1-\frac r2,\qquad\Im(1+\om r)=\frac{\sqrt3}2\,r,\qquad\abs{1+\om r}^2=1-r+r^2.
\]
\item If $z\in\C$ satisfies $\Re z>0$ and $\Im z>0$, then $\Im z/\abs z\le\arg z$.
\item If $0\le r_0\le r\le1$, then
\[
\frac{\frac34\,r_0^2}{1-r_0+r_0^2}\le\Bigl(\frac{\Im(1+\om r)}{\abs{1+\om r}}\Bigr)^2.
\]
\item If $a>0$ and $b>0$, then $\Re\Zom(a,b)>0$.
\end{enumerate}
\end{proposition}
% Lean: arg_cubeRootOverlap_ge, six_rpow_neg, identityCoeff_pos, three_rpow_neg_lt_one, swapCoeff_eq, swapRatio_pos, swapRatio_lt_one, swapRatio_mono, swapRatio_one, cubeRootOverlap_eq, re_one_add_mul, im_one_add_mul, norm_sq_one_add_mul, arg_ge_im_div_norm, im_div_norm_sq_ge, cubeRootOverlap_re_pos (B0122/Analysis/CubeRootOverlap.lean), two_rpow_neg_le_one, three_rpow_neg_le_one, six_rpow_neg_le_two_rpow_neg, swapCoeff_nonneg, identityCoeff_le_one, identityCoeff_anti, norm_primitiveCubeRoot_le (B0122/Analysis/CubeRootOverlapBounds.lean)

\begin{proof}
(b) Since $6=2\cdot3$, $6^{-t}=2^{-t}3^{-t}$. Put $u=2^{-t}>0$ and $v=3^{-t}>0$; then
$\cpl(t)=u(1+v)/2>0$, $\cmi(t)=u(1-v)/2$ and $\swr(t)=(1-v)/(1+v)$, which gives
$\cmi(t)=\swr(t)\cpl(t)$ and $\swr(t)<1$. For $s\le t$ the powers $3^{-t}\le3^{-s}$, $2^{-t}\le2^{-s}$
and $6^{-t}\le6^{-s}$ decrease, because the bases exceed $1$; multiplying out the positive
denominators, $\swr(s)\le\swr(t)$ is equivalent to $2\cdot3^{-t}\le2\cdot3^{-s}$, and
$\cpl(t)\le\cpl(s)$ follows. Finally $\swr(1)=(1-\frac13)/(1+\frac13)=\frac12$.

(c) For $t>0$ the exponent $-t$ is negative, so $3^{-t}<1$, and numerator and denominator of
$\swr(t)$ are positive.

(d) For $t\ge0$ the exponent is at most $0$, so $2^{-t}\le1$ and $3^{-t}\le1$; by (b),
$6^{-t}=2^{-t}3^{-t}\le2^{-t}$, so $\cmi(t)\ge0$ and $\cpl(t)\le(1+1)/2=1$. Finally
$\abs\om^2=\frac14+\frac34=1$.

(e) Substitute $\cmi=\swr\cpl$ from (b) into the definition of $\Zom(a,b)$; and
$1+\om r=(1-\frac r2)+i\frac{\sqrt3}2r$, so $\abs{1+\om r}^2=(1-\frac r2)^2+\frac34r^2=1-r+r^2$.

(f) Since $\Re z>0$ and $\Im z>0$, $z\ne0$ and $\arg z\ge0$; and
$\Im z/\abs z=\sin(\arg z)\le\arg z$.

(g) By (e) the right-hand side equals $\frac34r^2/(1-r+r^2)$. Both denominators are positive, since
$1-t+t^2=(t-\frac12)^2+\frac34$, so the claim is equivalent to
$r_0^2(1-r+r^2)\le r^2(1-r_0+r_0^2)$, and the difference of the two sides is
$(r-r_0)(r+r_0-r_0r)=(r-r_0)\bigl(r(1-r_0)+r_0\bigr)\ge0$.

(h) By (e), $\Re\Zom(a,b)=\cpl(a)\cpl(b)\bigl(1-\swr(a)\swr(b)/2\bigr)$, where $\cpl(a),\cpl(b)>0$
and $0<\swr(a),\swr(b)<1$ by (b) and (c).

(a) Put $c=\cpl(a)\cpl(b)>0$, $r=\swr(a)\swr(b)$ and $r_0=\swr(\eta)^2$. By (b) and (c),
$0<\swr(\eta)\le\swr(a),\swr(b)<1$, so $0\le r_0\le r\le1$. By (e), $\Zom(a,b)=c\,(1+\om r)$, so
$\arg\Zom(a,b)=\arg(1+\om r)$, and $\Re(1+\om r)=1-r/2>0$, $\Im(1+\om r)=\frac{\sqrt3}2r>0$. By (f),
$\Im(1+\om r)/\abs{1+\om r}\le\arg(1+\om r)$; by (g) and the monotonicity of the square root, the
left side of (a) is at most $\Im(1+\om r)/\abs{1+\om r}$, which is nonnegative.
\end{proof}

\subsection{The marked overlap}\label{sec:block-marked}

\begin{lemma}\label{lem:marked-overlap}
\begin{enumerate}[label=(\alph*)]
\item For every $z\in\C$ and $\sigma\in\{+,-\}$, $\Re z_\sigma=\Re z$, where $z_+=z$ and $z_-=\cj z$. If $a,b>0$,
$0\le s\le1$ and $\sigma\in\{+,-\}$, then $\Re\Mk(a,b,s,\sigma)>0$; in particular
$\Mk(a,b,s,\sigma)\ne0$.
\item For all $a,b,s\in\R$, $\Mk(a,b,s,-)=\cj{\Mk(a,b,s,+)}$.
\item If $a,b>0$ and $\sigma\in\{+,-\}$, the map $s\mapsto\Mk(a,b,s,\sigma)$ from $\R$ to $\C$
is continuous.
\item If $a,b\ge0$, then $\abs{\Zom(a,b)}\le1$. If $0\le x\le1$ and $d\ge1$, then $x^d\le x$. If
$a,b\ge0$, $0\le s\le1$, $\sigma\in\{+,-\}$ and $N\in\N$, then $\abs{\Mk(a,b,s,\sigma)}\le1$ and
$\abs{\Mk(a,b,s,\sigma)^N}\le1$.
\item Let $a,b,s,B\in\R$ with $0<a\le B$, $0<b\le B$ and $0\le s\le1$, let $\sigma\in\{+,-\}$ and
$N\in\N$, and put $\mu_B=\frac{\cpl(B)^2}2\bigl(\frac12\bigr)^{1+2B}$. Then
$\mu_B\le\Re\Mk(a,b,s,\sigma)$ and $\mu_B^N\le\abs{\Mk(a,b,s,\sigma)^N}$.
\end{enumerate}
\end{lemma}
% Lean: ite_re_eq, markedOverlap_re_pos, markedOverlap_false, continuous_markedOverlap (B0122/Analysis/CubeRootOverlap.lean), norm_cubeRootOverlap_le, rpow_le_self_of_le_one, norm_markedOverlap_le, re_markedOverlap_ge (B0122/Analysis/CubeRootOverlapBounds.lean), markedOverlap_ne_zero, norm_markedOverlap_pow_le, norm_markedOverlap_pow_ge (B0122/Analysis/CubeRootOverlapUniform.lean)

\begin{proof}
Throughout put $d=1+a+b$; the numbers $(1-s)^d$ and $s^d$ are real.

(a) Conjugation does not change the real part, so
$\Re\Mk(a,b,s,\sigma)=(1-s)^d+s^d\,\Re\Zom(a,b)$ with $d>0$ and $\Re\Zom(a,b)>0$ by
\cref{prop:argument-bound}(h). If $s=1$, this is $0+\Re\Zom(a,b)>0$; if $s<1$, then $(1-s)^d>0$ and
$s^d\ge0$. A number with positive real part is nonzero.

(b) Complex conjugation fixes the real numbers $(1-s)^d$ and $s^d$.

(c) Since $d>0$, $x\mapsto x^d$ is continuous on $\R$; compose with $s\mapsto1-s$ and $s\mapsto s$,
embed into $\C$ and multiply by the constant $Z_\sigma(a,b)$.

(d) By \cref{prop:argument-bound}(b),(d), $\cpl(a)\cpl(b)\ge0$, $\cmi(a)\cmi(b)\ge0$ and
$\abs\om\le1$, so with $u_t=2^{-t}$ and $w_t=6^{-t}$,
\[
\abs{\Zom(a,b)}\le\cpl(a)\cpl(b)+\cmi(a)\cmi(b)=\tfrac12\bigl(u_au_b+w_aw_b\bigr)\le1,
\]
because $0<w_t\le u_t\le1$ for $t\ge0$. For $0\le x\le1$ and $d\ge1$, $x^d\le x^1=x$. For the marked
overlap $d\ge1$ and $\abs{Z_\sigma(a,b)}=\abs{\Zom(a,b)}\le1$, so
$\abs{\Mk(a,b,s,\sigma)}\le(1-s)^d+s^d\le(1-s)+s=1$, and $\abs{\Mk^N}=\abs\Mk^N\le1$.

(e) By \cref{prop:argument-bound}(b),(d), $0<\cpl(B)\le\cpl(a),\cpl(b)$, so, as in the proof of
\cref{prop:argument-bound}(h), $\Re\Zom(a,b)\ge\cpl(a)\cpl(b)/2\ge m:=\cpl(B)^2/2$, and $0\le m\le1$.
Since $d\le1+2B$ and $\frac12\le\max\{1-s,s\}$, $(\frac12)^{1+2B}\le(\frac12)^d\le(1-s)^d+s^d$.
Hence, by (a),
\[
\Re\Mk(a,b,s,\sigma)=(1-s)^d+s^d\Re\Zom(a,b)\ge m\bigl((1-s)^d+s^d\bigr)\ge m\bigl(\tfrac12\bigr)^{1+2B}=\mu_B,
\]
and $0\le\mu_B\le\Re\Mk\le\abs\Mk$ gives $\mu_B^N\le\abs\Mk^N=\abs{\Mk^N}$.
\end{proof}

\subsection{The marker sweep}\label{sec:block-sweep}

\begin{proposition}\label{prop:marker-sweep}
\begin{enumerate}[label=(\alph*)]
\item If $W\in\C$, $W\ne0$, $t\in\R$ with $\arg W=t$ and $N\in\N$, then
$W^N/\abs W^N=e^{iNt}$.
\item Let $a,b>0$ and $N\in\N$ with $\pi<N\arg\Zom(a,b)$, and let $u\in\C$ with $\abs u=1$. Then
there are $s\in[0,1]$ and $\sigma\in\{+,-\}$ with
\[
\frac{\Mk(a,b,s,\sigma)^N}{\abs{\Mk(a,b,s,\sigma)}^N}=u.
\]
\item The maps $t\mapsto2^{-t}$, $t\mapsto6^{-t}$, $\cpl$ and $\cmi$ from $\R$ to $\R$ and the map
$(a,b)\mapsto\Zom(a,b)$ from $\R^2$ to $\C$ are continuous. For $\eta>0$ and $B\in\R$, the maps
$(s,a,b)\mapsto\Mk(a,b,s,+)$ and $(s,a,b)\mapsto\phase\bigl(\Mk(a,b,s,+)\bigr)$ are continuous on
$[0,1]\times[\eta,B]^2$.
\item For $z\in\C$, $\phase(\cj z)=\cj{\phase(z)}$. For $u\in\C$ and $N\in\N$,
$\phase(u^N)=\phase(u)^N$. For $p,q\in\C$ with $\abs p\le1$, $\abs q\le1$ and $N\in\N$,
$\abs{p^N-q^N}\le N\abs{p-q}$. For all $a,b,a',b',s\in\R$, $N\in\N$ and $\sigma\in\{+,-\}$,
\[
\bigl\lvert\phase\bigl(\Mk(a,b,s,\sigma)^N\bigr)-\phase\bigl(\Mk(a',b',s,\sigma)^N\bigr)\bigr\rvert
=\bigl\lvert\phase\bigl(\Mk(a,b,s,+)\bigr)^N-\phase\bigl(\Mk(a',b',s,+)\bigr)^N\bigr\rvert.
\]
\item Let $\eta>0$, $B\in\R$, $N\in\N$ and $\varepsilon>0$. There is $\rho>0$ such that for every
$s\in[0,1]$, every $\sigma\in\{+,-\}$ and all $x,x'\in[\eta,B]^2$ with $\abs{x_1-x'_1}\le\rho$ and
$\abs{x_2-x'_2}\le\rho$,
\[
\bigl\lvert\phase\bigl(\Mk(x_1,x_2,s,\sigma)^N\bigr)-\phase\bigl(\Mk(x'_1,x'_2,s,\sigma)^N\bigr)\bigr\rvert
\le\varepsilon.
\]
\item Let $\eta>0$ and $N\in\N$ be such that $\pi<N\arg\Zom(a,b)$ for all $a,b\in\R$ with
$\eta\le a$ and $\eta\le b$, and let $f\colon\R^2\to\C$ satisfy $\abs{f(x)}=1$ for every
$x\in[\eta,\infty)^2$. Then there are maps $s\colon\R^2\to\R$ and $\sigma\colon\R^2\to\{+,-\}$ such
that for every $g\in[\eta,\infty)^2$, $s(g)\in[0,1]$ and
$\phase\bigl(\Mk(g_1,g_2,s(g),\sigma(g))^N\bigr)=f(g)$.
\end{enumerate}
\end{proposition}
% Lean: pow_div_norm_pow_of_arg, exists_marker_phase (B0122/Analysis/CubeRootOverlap.lean), continuous_two_six_rpow_neg, continuous_identityCoeff, continuous_swapCoeff, continuous_cubeRootOverlap, continuousOn_markedOverlap, continuousOn_phase_markedOverlap, phase_conj, norm_phase_markedOverlap_pow_sub, exists_phase_markedOverlap_pow_close, exists_marker_choice (B0122/Analysis/CubeRootOverlapUniform.lean), phase_pow, norm_pow_sub_pow_le (B0122/Analysis/CubeRootOverlapBounds.lean)

\begin{proof}
(a) The polar form gives $W=\abs We^{it}$, hence $W^N=\abs W^Ne^{iNt}$, and $\abs W^N\ne0$.

(b) First $N>0$, since otherwise $N\arg\Zom(a,b)=0<\pi$. Put $d=1+a+b>0$ and
$g(s)=\arg\Mk(a,b,s,+)$. For $s\in[0,1]$, $\Mk(a,b,s,+)$ has positive real part by
\cref{lem:marked-overlap}(a), so it lies in $\C\setminus(-\infty,0]$, where $\arg$ is continuous;
by \cref{lem:marked-overlap}(c), $g$ is continuous on $[0,1]$. Since $0^d=0$ and $1^d=1$,
$\Mk(a,b,0,+)=1$ and $\Mk(a,b,1,+)=\Zom(a,b)$, so $g(0)=0$ and $g(1)=\arg\Zom(a,b)$. Let
$\varphi=\arg u\in(-\pi,\pi]$ and $t=\abs\varphi/N$. Then $0\le Nt=\abs\varphi\le\pi<Ng(1)$, so
$0\le t\le g(1)$, and the intermediate value theorem gives $s\in[0,1]$ with $g(s)=t$. For the
nonzero $W=\Mk(a,b,s,+)$, (a) gives $W^N/\abs W^N=e^{i\abs\varphi}$, and $u=e^{i\varphi}$. If
$\varphi\ge0$, take $\sigma=+$. If $\varphi<0$, take $\sigma=-$: by \cref{lem:marked-overlap}(b),
$\Mk(a,b,s,-)=\cj W$, so
\[
\frac{\Mk(a,b,s,-)^N}{\abs{\Mk(a,b,s,-)}^N}=\cj{\Bigl(\frac{W^N}{\abs W^N}\Bigr)}
=e^{-i\abs\varphi}=e^{i\varphi}=u.
\]

(c) The maps $t\mapsto2^{-t}$ and $t\mapsto6^{-t}$ are real powers with a positive constant base,
hence continuous; $\cpl$ and $\cmi$ are their half sum and half difference, and
$\Zom(a,b)=\cpl(a)\cpl(b)+\om\,\cmi(a)\cmi(b)$. On $K=[0,1]\times[\eta,B]^2$ the exponent $1+a+b$ is
continuous and positive, and $(x,y)\mapsto x^y$ is continuous at every point with $y>0$, also at
$x=0$; so $(s,a,b)\mapsto\Mk(a,b,s,+)=(1-s)^{1+a+b}+s^{1+a+b}\Zom(a,b)$ is continuous on $K$. It
does not vanish on $K$ by \cref{lem:marked-overlap}(a), so
$\phase(\Mk(a,b,s,+))=\Mk(a,b,s,+)/\abs{\Mk(a,b,s,+)}$ is continuous on $K$.

(d) Since $\abs{\cj z}=\abs z$ is real, $\phase(\cj z)=\cj z/\abs z=\cj{\phase(z)}$, and since
$\abs{u^N}=\abs u^N$, $\phase(u^N)=(u/\abs u)^N$. The inequality $\abs{p^N-q^N}\le N\abs{p-q}$ holds
for $N=0$, and $p^{n+1}-q^{n+1}=p(p^n-q^n)+(p-q)q^n$ with $\abs p\le1$, $\abs{q^n}\le1$ gives the
step from $n$ to $n+1$. For the identity with $\sigma=+$ apply $\phase(u^N)=\phase(u)^N$ twice. For
$\sigma=-$, $\Mk(a,b,s,-)^N=\cj{\Mk(a,b,s,+)^N}$ by \cref{lem:marked-overlap}(b), and likewise at
$(a',b')$; by the first rule the difference of the two phases is the conjugate of the difference
for $\sigma=+$, which has the same absolute value.

(e) By (c), $P(s,a,b)=\phase(\Mk(a,b,s,+))$ is continuous on the compact set $K$ of (c), hence
uniformly continuous. Take $\delta>0$ with $\abs{P(p)-P(p')}<\varepsilon/(N+1)$ for $p,p'\in K$ at
distance less than $\delta$ in the maximum metric, and put $\rho=\delta/2$. For $s$, $\sigma$, $x$,
$x'$ as in the claim, $(s,x)$ and $(s,x')$ are at distance at most $\rho<\delta$. By (d) the left
side of the claim equals $\abs{P(s,x)^N-P(s,x')^N}$, and since $\abs{P(s,x)}=\abs{P(s,x')}=1$
(the marked overlaps are nonzero), (d) bounds it by $N\abs{P(s,x)-P(s,x')}\le N\varepsilon/(N+1)
\le\varepsilon$.

(f) For $g\in[\eta,\infty)^2$, $g_1,g_2>0$, $\pi<N\arg\Zom(g_1,g_2)$ and $\abs{f(g)}=1$, so (b)
with $u=f(g)$ gives $s(g)\in[0,1]$ and $\sigma(g)$ with $\Mk^N/\abs\Mk^N=f(g)$ for
$\Mk=\Mk(g_1,g_2,s(g),\sigma(g))$, that is $\phase(\Mk^N)=f(g)$ because $\abs{\Mk^N}=\abs\Mk^N$. For
$g\notin[\eta,\infty)^2$ put $(s(g),\sigma(g))=(0,+)$.
\end{proof}

The following three subsections prove that the phase of the branch sum $\bsum_{\kappa,L}(G,W)(x)$ of
\cref{def:branch-coeff} approaches a prescribed continuous function of $x$ as $L\to\infty$,
uniformly on compact sets, when the grid $G$ becomes dense and the phase of each branch term
$W(g,x)$ is close to the target near $x=g$. Under the hypotheses of \cref{prop:closed-form}(b),
$\rz ab(\Psi_{L,N};A_L,B_L,C_L)$ is such a branch sum at $x=(a,b)$, with
$W(g,x)=\Mk(x_1,x_2,s(g),\sigma(g))^N$. The mechanism is that, for fixed $x$, the coefficient
$\bco{\kappa,L}(g,x)$ is largest, on the exponential scale, for the grid points $g$ whose projective
coordinates are close to those of $x$ (\cref{lem:exponent}), so that these terms dominate both the
reference term and all other terms. \Cref{lem:projective} compares projective coordinates and
\cref{lem:exponent} estimates the coefficients; \cref{sec:concentration-tools} collects the phase of
a dominated sum, exponential tails and the grid; \cref{prop:uniform} proves the concentration at one
point, uniformly on compact sets, and for the marked overlaps of \cref{sec:block-marked}, the form
used in the proof of \cref{thm:general}.

\subsection{Projective coordinates and the coefficients}\label{sec:concentration-coefficients}

For $g=(g_1,g_2)\in\R^2$ the \emph{projective coordinates} are
$\pj(g)=\bigl(g_1/(1+g_1+g_2),\,g_2/(1+g_1+g_2)\bigr)$.

\begin{definition}\label{def:branch-coeff}
Let $\kappa\in\R$, $L\in\N$ and $g,x\in\R^2$, and write $\pj(g)=(y_1,y_2)$. Put
\begin{align*}
\wex\kappa(g)&=\kappa\Bigl(\frac1{10}+\frac{y_1^2+y_2^2}{20}\Bigr),&
\lbf\kappa(g)&=\kappa\Bigl(\frac15-\frac{y_1}{10}\Bigr),&
\rbf\kappa(g)&=\kappa\Bigl(\frac15-\frac{y_2}{10}\Bigr),
\end{align*}
and, for $p_1,p_2\in\R$, $\Fpr\kappa(p_1,p_2)=\kappa\bigl(\frac1{10}+\frac{p_1+p_2}5-\frac{p_1^2+p_2^2}{20}\bigr)$.
The \emph{branch coefficient} is
\[
\bco{\kappa,L}(g,x)=\bigl(2^{-L\wex\kappa(g)}\bigr)^{1+x_1+x_2}\,
2^{-(x_1\fl{L\lbf\kappa(g)}+x_2\fl{L\rbf\kappa(g)})}.
\]
For a finite set $G\subset\R^2$ put $\btot{\kappa,L}(G)=\sum_{g\in G}2^{-L\wex\kappa(g)}$ and
$\rco{\kappa,L}(G,x)=\bigl(1-\btot{\kappa,L}(G)\bigr)^{1+x_1+x_2}\,2^{-(x_1+x_2)L}$, and for a map
$W\colon\R^2\times\R^2\to\C$ the \emph{branch sum} is
\[
\bsum_{\kappa,L}(G,W)(x)=\rco{\kappa,L}(G,x)+\sum_{g\in G}\bco{\kappa,L}(g,x)\,W(g,x).
\]
\end{definition}
% Lean: weightExponent, leftBondFraction, rightBondFraction, exponentProfile, branchCoefficient, branchTotal, referenceCoefficient, branchSum (B0122/Analysis/BranchEstimates.lean)

The three numbers $\wex\kappa(g)$, $\lbf\kappa(g)$, $\rbf\kappa(g)$ are the coefficients of the
tangent plane of $\Fpr\kappa$ at $y=\pj(g)$. The function $\Fpr\kappa$ is a quadratic polynomial whose
partial derivatives at $y$ are $\kappa(\frac15-\frac{y_1}{10})=\lbf\kappa(g)$ and
$\kappa(\frac15-\frac{y_2}{10})=\rbf\kappa(g)$, and
$\Fpr\kappa(y)-y_1\lbf\kappa(g)-y_2\rbf\kappa(g)=\kappa(\frac1{10}+\frac{y_1^2+y_2^2}{20})=\wex\kappa(g)$.
Since its second derivative is $-\kappa/10$ times the identity, the tangent plane exceeds
$\Fpr\kappa$ by $\kappa\abs{p-y}^2/20$; this is \cref{lem:exponent}(a). By \cref{lem:exponent}(c)
and~(d), the exponent of $\bco{\kappa,L}(g,x)$ is, up to the two floors, $L(1+x_1+x_2)$ times the
value of this tangent plane at $p=\pj(x)$. For fixed $x$ it is therefore smallest, close to
$L(1+x_1+x_2)\Fpr\kappa(\pj(x))$, for the points $g$ with $\pj(g)$ near $\pj(x)$, and every other
point pays the additional exponent $L(1+x_1+x_2)\kappa\abs{\pj(x)-\pj(g)}^2/20$.

\begin{lemma}\label{lem:projective}
\begin{enumerate}[label=(\alph*)]
\item If $a,b,a',b'\ge0$, then
\[
\Bigl\lvert\frac a{1+a+b}-\frac{a'}{1+a'+b'}\Bigr\rvert\le\abs{a-a'}+\abs{b-b'}
\quad\text{and}\quad
\Bigl\lvert\frac b{1+a+b}-\frac{b'}{1+a'+b'}\Bigr\rvert\le\abs{a-a'}+\abs{b-b'}.
\]
\item If $a,b,a',b'\in\R$ with $1+a+b>0$ and $1+a'+b'>0$, then, with $P=a/(1+a+b)$,
$P'=a'/(1+a'+b')$, $Q=b/(1+a+b)$ and $Q'=b'/(1+a'+b')$,
\[
a-a'=(1+a+b)(1+a'+b')\bigl((P-P')(1-Q)+P(Q-Q')\bigr).
\]
\item If $a,b,a',b'\ge0$, $\delta\in\R$ and, with the notation of (b), $\abs{P-P'}\le\delta$ and
$\abs{Q-Q'}\le\delta$, then $\abs{a-a'}\le2\delta(1+a+b)(1+a'+b')$.
\item If $a,b\ge0$, then $0\le a/(1+a+b)\le1$. If $1+a+b>0$, then
$1-a/(1+a+b)-b/(1+a+b)=1/(1+a+b)$.
\end{enumerate}
\end{lemma}
% Lean: abs_div_sub_div_le, abs_div_sub_div_le', sub_eq_of_projective, abs_sub_le_of_projective (B0122/Analysis/ProjectiveCoordinates.lean), projective_nonneg, projective_le_one (B0122/Analysis/BranchEstimates.lean), one_sub_projective (B0122/Analysis/BranchConvergence.lean)

\begin{proof}
Write $d=1+a+b$ and $d'=1+a'+b'$.

(a) Here $d,d'\ge1$. The numerator of $a/d-a'/d'$ is
$ad'-da'=(a-a')(1+b)+a(b'-b)$, so
$\abs{ad'-da'}\le\abs{a-a'}(1+b)+a\abs{b-b'}\le(\abs{a-a'}+\abs{b-b'})\,dd'$,
using $1+b\le d$, $a\le d$ and $d'\ge1$; dividing by $dd'>0$ gives the first inequality. The second
is the first with the roles of $a,b$ and of $a',b'$ exchanged.

(b) With $P-P'=(ad'-a'd)/(dd')$, $Q-Q'=(bd'-b'd)/(dd')$ and $1-Q=(1+a)/d$, the right-hand side
multiplies out to $ad'-a'(1+a)-ab'=a-a'$.

(c) By (d), $0\le P\le1$ and $0\le1-Q\le1$. By (b),
$\abs{a-a'}\le dd'\bigl(\abs{P-P'}(1-Q)+P\abs{Q-Q'}\bigr)\le2\delta dd'$.

(d) The first claim holds because $d\ge1$ and $a\le d$; the second follows by putting the
left-hand side over the common denominator $d$.
\end{proof}

\begin{lemma}\label{lem:exponent}
For $x,g\in\R^2$ put
\[
\nds(x,g)=\Bigl(\frac{x_1}{1+x_1+x_2}-\frac{g_1}{1+g_1+g_2}\Bigr)^2
+\Bigl(\frac{x_2}{1+x_1+x_2}-\frac{g_2}{1+g_1+g_2}\Bigr)^2=\abs{\pj(x)-\pj(g)}^2,
\]
the \emph{normalised squared distance}, with the Euclidean norm of $\R^2$.
\begin{enumerate}[label=(\alph*)]
\item For all $\kappa,p_1,p_2,y_1,y_2\in\R$,
\[
\kappa\Bigl(\frac1{10}+\frac{y_1^2+y_2^2}{20}\Bigr)+p_1\kappa\Bigl(\frac15-\frac{y_1}{10}\Bigr)
+p_2\kappa\Bigl(\frac15-\frac{y_2}{10}\Bigr)
=\Fpr\kappa(p_1,p_2)+\frac{\kappa\bigl((p_1-y_1)^2+(p_2-y_2)^2\bigr)}{20}.
\]
\item If $\kappa\ge0$ and $g\in\R^2$ with $g_1,g_2\ge0$, then $\lbf\kappa(g)\ge0$ and
$\rbf\kappa(g)\ge0$. If $\kappa\ge0$, then $\wex\kappa(g)\ge\kappa/10$ for every $g\in\R^2$.
\item For all $\kappa\in\R$, $L\in\N$ and $g,x\in\R^2$,
$\bco{\kappa,L}(g,x)=2^{-E}$ with
\[
E=L(1+x_1+x_2)\,\wex\kappa(g)+x_1\fl{L\lbf\kappa(g)}+x_2\fl{L\rbf\kappa(g)}.
\]
\item Let $\kappa\ge0$, $L\in\N$ and $g,x\in\R^2$ with $g_1,g_2,x_1,x_2\ge0$, let $E$ be as in
(c) and put
\[
P=L(1+x_1+x_2)\Bigl(\Fpr\kappa\bigl(\pj(x)\bigr)+\frac{\kappa\,\nds(x,g)}{20}\Bigr).
\]
Then $E\le P$ and $P-(x_1+x_2)\le E$.
\end{enumerate}
In (e) to (l), let $\kappa,\delta,D,\rho\in\R$, $L\in\N$ and $g,x\in\R^2$, and write
$d=1+x_1+x_2$ and $F=\Fpr\kappa\bigl(\pj(x)\bigr)$.
\begin{enumerate}[label=(\alph*),resume]
\item If $\delta\ge0$ and $s,t\in\R$ with $s^2+t^2\le\delta^2$, then $\abs s\le\delta$. If
$y\le y'$, then $2^y\le2^{y'}$.
\item If $\kappa\ge0$, $g_1,g_2,x_1,x_2\ge0$ and $\nds(x,g)\le\delta^2/2$, then
$2^{-Ld(F+\kappa\delta^2/40)}\le\bco{\kappa,L}(g,x)$.
\item If $\kappa\ge0$, $g_1,g_2,x_1,x_2\ge0$, $x_1+x_2\le D$ and $\delta^2<\nds(x,g)$, then
$\bco{\kappa,L}(g,x)\le2^D\,2^{-Ld(F+\kappa\delta^2/20)}$.
\item If $0\le\kappa\le1$, $x_1,x_2\ge0$, $\kappa\le(x_1+x_2)/(1+x_1+x_2)$ and $G\subset\R^2$ is
finite with $0\le\btot{\kappa,L}(G)\le1$, then
$\abs{\rco{\kappa,L}(G,x)}\le2^{-Ld(F+7\kappa/10)}$.
\item If $\kappa\ge0$ and $G\subset\R^2$ is finite with $\card G\le L$ and
$(1+L)\,2^{-(\kappa/10)L}\le\frac12$, then $\btot{\kappa,L}(G)\le\frac12$.
\item If $g_1,g_2,x_1,x_2\ge0$, $\abs{x_1-g_1}\le\delta/4$ and $\abs{x_2-g_2}\le\delta/4$, then
$\nds(x,g)\le\delta^2/2$.
\item If $g_1,g_2,x_1,x_2\ge0$, $x_1+x_2\le D$, $\delta\ge0$, $4\delta(1+D)\le1$,
$4\delta(1+D)^2\le\rho$ and $\nds(x,g)\le\delta^2$, then $\abs{x_1-g_1}\le\rho$ and
$\abs{x_2-g_2}\le\rho$.
\item If $L',d',F',\alpha,\beta,\gamma\in\R$ with $L'\ge0$, $d'\ge1$, $\gamma\ge0$ and
$\alpha+\gamma\le\beta$, then $2^{-L'd'(F'+\beta)}\le2^{-L'd'(F'+\alpha)}\,2^{-\gamma L'}$.
\end{enumerate}
\end{lemma}
% Lean: exponent_identity (B0122/Analysis/ProjectiveCoordinates.lean), leftBondFraction_nonneg, rightBondFraction_nonneg, weightExponent_ge, branchCoefficient_eq, exponent_le (B0122/Analysis/BranchEstimates.lean), normalizedDistSq, abs_le_of_sq_add_sq_le, two_rpow_le_two_rpow, branchCoefficient_ge, branchCoefficient_le, referenceCoefficient_le, branchTotal_le_half, normalizedDistSq_le, abs_sub_le_of_normalizedDistSq_le, two_rpow_le_mul_two_rpow (B0122/Analysis/BranchConvergence.lean)

\begin{proof}
(a) Both sides equal
$\kappa\bigl(\frac1{10}+\frac{p_1+p_2}5\bigr)+\frac\kappa{20}\bigl(y_1^2+y_2^2-2p_1y_1-2p_2y_2\bigr)$,
since $(p_i-y_i)^2-p_i^2=y_i^2-2p_iy_i$.

(b) By \cref{lem:projective}(d), $g_1/(1+g_1+g_2)\le1$, so $\frac15-\frac{g_1}{10(1+g_1+g_2)}\ge0$,
and similarly for $g_2$. The bound on $\wex\kappa(g)$ holds because $\kappa(y_1^2+y_2^2)/20\ge0$.

(c) Since $2^{-L\wex\kappa(g)}>0$, $\bigl(2^{-L\wex\kappa(g)}\bigr)^{1+x_1+x_2}
=2^{-L\wex\kappa(g)(1+x_1+x_2)}$, and the product of two powers of $2$ is the power with the sum of
the exponents.

(d) Put $d=1+x_1+x_2>0$, $p=\pj(x)$ and $y=\pj(g)$, so that $x_i=dp_i$. By (a),
\[
P=Ld\bigl(\wex\kappa(g)+p_1\lbf\kappa(g)+p_2\rbf\kappa(g)\bigr)
=Ld\,\wex\kappa(g)+x_1\,L\lbf\kappa(g)+x_2\,L\rbf\kappa(g).
\]
By (b), $t_1=L\lbf\kappa(g)\ge0$ and $t_2=L\rbf\kappa(g)\ge0$, so $\fl{t_i}\le t_i<\fl{t_i}+1$.
Multiplying by $x_i\ge0$ and adding gives $E\le P\le E+x_1+x_2$.

(e) From $s^2\le\delta^2$ and $\delta\ge0$ we get $-\delta\le s\le\delta$. The base $2$ exceeds $1$.

(f) By (c), $\bco{\kappa,L}(g,x)=2^{-E}$, and by (d), $E\le P=Ld\bigl(F+\kappa\nds(x,g)/20\bigr)$.
Since $\kappa\ge0$ and $Ld\ge0$, $\kappa\nds(x,g)/20\le\kappa\delta^2/40$ gives
$P\le Ld(F+\kappa\delta^2/40)$, and (e) gives the claim.

(g) By (d), $P-(x_1+x_2)\le E$, so $-E\le D-P$, and $P\ge Ld(F+\kappa\delta^2/20)$ because
$\kappa\delta^2\le\kappa\nds(x,g)$. Hence
$2^{-E}\le2^{D-Ld(F+\kappa\delta^2/20)}=2^D2^{-Ld(F+\kappa\delta^2/20)}$.

(h) Put $Q=\btot{\kappa,L}(G)$ and $p=\pj(x)$. Since $0\le1-Q\le1$ and $d\ge1$,
$0\le(1-Q)^d\le1$, so
$\abs{\rco{\kappa,L}(G,x)}=(1-Q)^d2^{-(x_1+x_2)L}\le2^{-(x_1+x_2)L}$, and
$x_1+x_2=d(p_1+p_2)$. By (e) it remains to show $F+7\kappa/10\le p_1+p_2$. With $\sigma=p_1+p_2$,
$\Fpr\kappa(p)+\frac{7\kappa}{10}\le\kappa\bigl(\frac8{10}+\frac\sigma5\bigr)$ because
$p_1^2+p_2^2\ge0$. By \cref{lem:projective}(d), $p_1,p_2\ge0$ and $\sigma=1-1/d\le1$, so
$\kappa\sigma/5\le\kappa/5$, and the hypothesis $\kappa\le\sigma$ gives
$\kappa(\frac8{10}+\frac\sigma5)\le\kappa\le\sigma$.

(i) By (b), $L\wex\kappa(g)\ge\kappa L/10$ for every $g$, so each summand of $\btot{\kappa,L}(G)$
is at most $2^{-(\kappa/10)L}$ by (e). Hence
$\btot{\kappa,L}(G)\le\card G\,2^{-(\kappa/10)L}\le(1+L)2^{-(\kappa/10)L}\le\frac12$.

(j) By \cref{lem:projective}(a), each of the two differences of projective coordinates has
absolute value at most $\abs{x_1-g_1}+\abs{x_2-g_2}\le\delta/2$, so each square is at most
$\delta^2/4$.

(k) Write $P_i=x_i/d$, $P'_i=g_i/d_g$ with $d_g=1+g_1+g_2$. By (e), applied to the two terms of
$\nds(x,g)\le\delta^2$ in either order, $\abs{P_1-P'_1}\le\delta$ and $\abs{P_2-P'_2}\le\delta$. By
\cref{lem:projective}(d), $1/d=1-P_1-P_2$ and $1/d_g=1-P'_1-P'_2$, hence $1/d_g\ge1/d-2\delta$.
Since $d\le1+D$,
\[
2(1+D)\frac1{d_g}\ge2(1+D)\Bigl(\frac1d-2\delta\Bigr)\ge2-4\delta(1+D)\ge1,
\]
so $d_g\le2(1+D)$ and $dd_g\le2(1+D)^2$. \Cref{lem:projective}(c) gives
$\abs{x_1-g_1}\le2\delta dd_g\le4\delta(1+D)^2\le\rho$, and the same argument with the two
coordinates exchanged gives $\abs{x_2-g_2}\le\rho$.

(l) We have $\gamma L'\le\gamma L'd'$ because $\gamma L'\ge0$ and $d'\ge1$, and
$L'd'(\alpha+\gamma)\le L'd'\beta$ because $L'd'\ge0$. Hence
$-L'd'(F'+\beta)\le-L'd'(F'+\alpha)-\gamma L'$, and (e) applies.
\end{proof}

\subsection{The phase of a dominated sum, tails and the grid}\label{sec:concentration-tools}

\begin{definition}\label{def:grid}
For $\eta\in\R$ and $m\in\N$ let $\gidx_\eta(m)=\{k\in\N : 1\le k\le m^2,\ \eta m\le k\}$ and let
$\grid_\eta(m)=\{(k_1/m,k_2/m) : k_1,k_2\in\gidx_\eta(m)\}\subset\R^2$. For $L\in\N$ the
\emph{grid scale} is $\gsc(L)=\fl{\sqrt{\fl{\sqrt L}}}$, with the integer square root of a natural
number, and the \emph{grid} is $G_{\eta,L}=\grid_\eta(\gsc(L))$.
\end{definition}
% Lean: gridIndices, gridPoints, gridScale (B0122/Analysis/Grid.lean), gridFamily (B0122/Lattice/PhaseFamilies.lean)

The grid has the following properties; let $\eta\in\R$ and $m,L\in\N$. First,
$\card{\gidx_\eta(m)}\le m^2$, because $\gidx_\eta(m)\subseteq\{1,\dots,m^2\}$, and
$\card{\grid_\eta(m)}\le m^2\cdot m^2$, because $\grid_\eta(m)$ is the image of
$\gidx_\eta(m)\times\gidx_\eta(m)$. Second, $\gsc(L)^2\gsc(L)^2\le L$, and $M\le\gsc(L)$ for every
$M\in\N$ with $M^2M^2\le L$; both follow from the characterisation $a\le\fl{\sqrt n}\iff a\cdot a\le
n$ of the integer square root, applied twice. Hence $\card{G_{\eta,L}}\le L$. Third, if
$k\in\gidx_\eta(m)$, then $m>0$ (the set is empty for $m=0$) and $\eta\le k/m$; so every
$g\in\grid_\eta(m)$ has $\eta\le g_1$ and $\eta\le g_2$, and $G_{\eta,L}\subset[\eta,\infty)^2$.
Fourth, let $\eta>0$, $B,\varepsilon_0,t\in\R$ with $\varepsilon_0>0$, $B+1\le m$,
$1/\varepsilon_0\le m$ and $\eta\le t\le B$. Then $k=\ceil{tm}$ lies in $\gidx_\eta(m)$, because
$tm>0$ gives $k\ge1$, $tm\le m\cdot m$ gives $k\le m^2$, and $\eta m\le tm\le k$; and
$t\le k/m<t+1/m\le t+\varepsilon_0$. Applied to both coordinates, every $x\in[\eta,B]^2$ has a point
$g\in\grid_\eta(m)$ with $\abs{x_1-g_1}\le\varepsilon_0$ and $\abs{x_2-g_2}\le\varepsilon_0$. Fifth,
for $\eta>0$ and $B,\varepsilon_0\in\R$ with $\varepsilon_0>0$, choose $M\in\N$ with
$M\ge\max(B+1,1/\varepsilon_0)$ and put $L_1=M^2M^2$. For $L\ge L_1$ the second property gives
$M\le\gsc(L)$, and the fourth, with $m=\gsc(L)$, shows that every $x\in[\eta,B]^2$ has a point
$g\in G_{\eta,L}$ with $\abs{x_1-g_1}\le\varepsilon_0$ and $\abs{x_2-g_2}\le\varepsilon_0$. These
are the grid bounds used below.
% Lean: card_gridIndices_le, card_gridPoints_le, gridScale_pow_le, le_gridScale, card_gridPoints_scale_le, mem_gridIndices_ge, mem_gridPoints_ge, exists_gridIndex, exists_gridPoint, gridPoints_dense (B0122/Analysis/Grid.lean), gridFamily (B0122/Lattice/PhaseFamilies.lean)

The tail bounds are the following. Let $n\in\N$ and $r\in\R$ with $0\le r<1$. Then $L^nr^L\to0$ as
$L\to\infty$ in $\N$. If $r=0$, every term with $L\ge1$ vanishes. For $0<r<1$, apply the ratio test
from $L=1$ onward: the ratio of consecutive terms tends to $r<1$. A convergent sequence is bounded,
so there is $C\ge0$ with $L^nr^L\le C$ for all $L\in\N$; applied to $\sqrt r\in[0,1)$ this gives
$C'\ge0$ with $L^nr^L=L^n(\sqrt r)^L(\sqrt r)^L\le C'(\sqrt r)^L$ for all $L\in\N$; and for every
$\varepsilon>0$ there is $L_1\in\N$ with $L^nr^L\le\varepsilon$ for all $L\ge L_1$. Finally, for
$c>0$, $C\in\R$ and $\varepsilon>0$ there is $L_2\in\N$ with $(1+LC)\,2^{-cL}\le\varepsilon$ for all
$L\ge L_2$, since with $r=2^{-c}\in(0,1)$ the left-hand side is $r^L+C\,Lr^L$, which tends to $0$.
% Lean: eventually_mul_two_rpow_le (B0122/Analysis/BranchEstimates.lean), tendsto_pow_mul_pow_zero, exists_pow_mul_pow_le, exists_pow_mul_pow_le_sqrt, eventually_pow_mul_pow_le (B0122/Analysis/ExponentialBounds.lean)

The phase of a sum whose terms have nearly equal phases is controlled as follows. For $u,v\in\C$,
$\abs{v-u}^2=\abs v^2+\abs u^2-2\Re(v\cj u)$. For $z\in\C$ with $z\ne0$, $\abs{z/\abs z}=1$ and
$\Re(z\cj u)=\abs z\,\Re\bigl((z/\abs z)\cj u\bigr)$ for every $u\in\C$; for $r>0$ and $w\in\C$,
$\phase(rw)=\phase(w)$. Consequently, if $\abs u=1$, $z\ne0$ and $\abs{z/\abs z-u}\le\tau$, then
$2-2\Re\bigl((z/\abs z)\cj u\bigr)=\abs{z/\abs z-u}^2\le\tau^2$, so
$\abs z(1-\tau^2/2)\le\Re(z\cj u)$. The dominated-sum estimate is this: let $Y$ be a finite
nonempty set, $z\colon Y\to\C$, $u,R\in\C$ and $\tau,\lambda\in\R$ with $\abs u=1$, $z_i\ne0$ and
$\abs{z_i/\abs{z_i}-u}\le\tau$ for every $i\in Y$, $\abs R\le\lambda\sum_{i\in Y}\abs{z_i}$ and
$c=1-\tau^2/2-\lambda>0$. Then $T=\sum_{i\in Y}z_i+R$ satisfies $T\ne0$ and
$\abs{T/\abs T-u}\le\sqrt{\tau^2+4\lambda}$. Indeed, put $S=\sum_i\abs{z_i}>0$; then $\lambda\ge0$,
$\Re(T\cj u)\ge S(1-\tau^2/2)-\abs R\ge cS>0$, so $T\ne0$, and $\abs T\le(1+\lambda)S$. If
$2-\tau^2-4\lambda\ge0$, then
$(2-\tau^2-4\lambda)\abs T\le(2-\tau^2-4\lambda)(1+\lambda)S=\bigl(2c-\lambda(\tau^2+4\lambda)\bigr)S
\le2cS$, and this inequality holds trivially if $2-\tau^2-4\lambda<0$. Hence
\[
\Bigl\lvert\frac T{\abs T}-u\Bigr\rvert^2=2-\frac{2\Re(T\cj u)}{\abs T}
\le2-\frac{2cS}{\abs T}\le\tau^2+4\lambda.
\]
% Lean: norm_sub_sq_eq, norm_div_norm_of_ne_zero, re_mul_conj_eq_norm_mul, re_mul_conj_ge_of_phase, phase_sum_add_near (B0122/Analysis/PhaseOfSum.lean), phase_ofReal_mul (B0122/Analysis/BranchEstimates.lean)

\subsection{Concentration}\label{sec:concentration-main}

\begin{proposition}\label{prop:uniform}
\begin{enumerate}[label=(\alph*)]
\item Let $\eta,\kappa\in\R$ with $\eta>0$, $0<\kappa<1$ and $\kappa\le(x_1+x_2)/(1+x_1+x_2)$ for
all $x\in\R^2$ with $\eta\le x_1$ and $\eta\le x_2$. For every $L\in\N$ let $G_L\subset\R^2$ be
finite and $W_L\colon\R^2\times\R^2\to\C$, and let $f\colon\R^2\to\C$. Assume:
\begin{enumerate}[label=(P\arabic*)]
\item for every $L$ and $g\in G_L$, $\eta\le g_1$ and $\eta\le g_2$; and $\card{G_L}\le L$ for
every $L$;
\item for all $B,\varepsilon_0\in\R$ with $\varepsilon_0>0$ there is $L_1\in\N$ such that for
every $L\ge L_1$ and every $x\in[\eta,B]^2$ some $g\in G_L$ satisfies
$\abs{x_1-g_1}\le\varepsilon_0$ and $\abs{x_2-g_2}\le\varepsilon_0$;
\item $\abs{W_L(g,x)}\le1$ for every $L$, $g\in G_L$ and $x\in[\eta,\infty)^2$;
\item for every $B\in\R$ there is $\mu>0$ with $\mu\le\abs{W_L(g,x)}$ for every $L$, $g\in G_L$
and $x\in[\eta,B]^2$;
\item for all $B,\varepsilon'\in\R$ with $\varepsilon'>0$ there is $\rho>0$ such that
$\abs{\phase(W_L(g,x))-\phase(W_L(g,x'))}\le\varepsilon'$ for every $L$, $g\in G_L$ and
$x,x'\in[\eta,B]^2$ with $\abs{x_1-x'_1}\le\rho$ and $\abs{x_2-x'_2}\le\rho$;
\item $f$ is continuous on $[\eta,\infty)^2$, $\abs{f(x)}=1$ for every $x\in[\eta,\infty)^2$, and
$\phase(W_L(g,g))=f(g)$ for every $L$ and $g\in G_L$.
\end{enumerate}
Then for every compact set $K\subseteq[\eta,\infty)^2$ and every $\varepsilon\in\R$ with
$0<\varepsilon\le1$ there is $L_0\in\N$ such that for all $L\ge L_0$ and $x\in K$,
$\bsum_{\kappa,L}(G_L,W_L)(x)\ne0$ and
$\bigl\lvert\phase\bigl(\bsum_{\kappa,L}(G_L,W_L)(x)\bigr)-f(x)\bigr\rvert\le\varepsilon$.
\item Let $\kappa,D,\delta,\rho,\mu,\varepsilon\in\R$, $L\in\N$, let $G\subset\R^2$ be finite, let
$W\colon\R^2\times\R^2\to\C$, $u\in\C$ and $x\in\R^2$. Assume:
\begin{enumerate}[label=(\roman*)]
\item $0<\kappa<1$ and $\kappa\le(x_1+x_2)/(1+x_1+x_2)$;
\item $x_1,x_2\ge0$ and $x_1+x_2\le D$;
\item $g_1,g_2\ge0$ for every $g\in G$, and $\card G\le L$;
\item $0<\delta\le1$, $4\delta(1+D)\le1$ and $4\delta(1+D)^2\le\rho$;
\item $0<\varepsilon\le1$, $\mu>0$ and $\btot{\kappa,L}(G)\le\frac12$;
\item $\bigl(1+L\,2^D\bigr)\,2^{-(\kappa\delta^2/40)L}\le\mu\cdot\frac{3\varepsilon^2}{16}$;
\item there is $g\in G$ with $\nds(x,g)\le\delta^2/2$;
\item $\abs{W(g,x)}\le1$ and $\mu\le\abs{W(g,x)}$ for every $g\in G$;
\item $\abs{\phase(W(g,x))-u}\le\varepsilon/2$ for every $g\in G$ with $\abs{x_1-g_1}\le\rho$ and
$\abs{x_2-g_2}\le\rho$;
\item $\abs u=1$.
\end{enumerate}
Then $\bsum_{\kappa,L}(G,W)(x)\ne0$ and
$\bigl\lvert\phase\bigl(\bsum_{\kappa,L}(G,W)(x)\bigr)-u\bigr\rvert\le\varepsilon$.
\item Let $\eta$ and $\kappa$ be as in (a), and for every $L\in\N$ let $G_L\subset\R^2$ be finite
with (P1) and (P2). Let $N\in\N$, $s\colon\R^2\to\R$, $\sigma\colon\R^2\to\{+,-\}$ and
$f\colon\R^2\to\C$, and assume that $s(g)\in[0,1]$ for every $L$ and $g\in G_L$, that $f$ is
continuous on $[\eta,\infty)^2$ with $\abs{f(x)}=1$ for every $x\in[\eta,\infty)^2$, and that
$\phase\bigl(\Mk(g_1,g_2,s(g),\sigma(g))^N\bigr)=f(g)$ for every $L$ and $g\in G_L$. Put
$W(g,x)=\Mk(x_1,x_2,s(g),\sigma(g))^N$. Then for every compact set $K\subseteq[\eta,\infty)^2$
and every $\varepsilon>0$ there is $L_0\in\N$ such that for all $L\ge L_0$ and $x\in K$,
$\bsum_{\kappa,L}(G_L,W)(x)\ne0$ and
$\bigl\lvert\phase\bigl(\bsum_{\kappa,L}(G_L,W)(x)\bigr)-f(x)\bigr\rvert\le\varepsilon$.
\end{enumerate}
\end{proposition}
% Lean: phase_branchSum_near, phase_branchSum_near_at (B0122/Analysis/BranchConvergence.lean), phase_branchSum_marker (B0122/Analysis/CubeRootOverlapUniform.lean)

\begin{proof}
(b) Put $z_g=\bco{\kappa,L}(g,x)W(g,x)$, $d=1+x_1+x_2\ge1$, $F=\Fpr\kappa(\pj(x))$,
$c=\kappa\delta^2/40>0$ and $E=2^{-Ld(F+c)}>0$. Split $G$ into $S=\{g\in G:\nds(x,g)\le\delta^2\}$
and $G\setminus S$, so that
\[
\bsum_{\kappa,L}(G,W)(x)=\sum_{g\in S}z_g+R,\qquad R=\rco{\kappa,L}(G,x)+\sum_{g\in G\setminus S}z_g.
\]
By \cref{lem:exponent}(c), $\bco{\kappa,L}(g,x)>0$ for every $g$.

Let $g\in S$. By \cref{lem:exponent}(k), with (ii), (iii) and (iv), $\abs{x_i-g_i}\le\rho$ for
$i=1,2$. Since $\phase(rw)=\phase(w)$ for $r>0$ (\cref{sec:concentration-tools}),
$z_g/\abs{z_g}=\phase(z_g)=\phase(W(g,x))$, so (ix) gives $\abs{z_g/\abs{z_g}-u}\le\varepsilon/2$.
Moreover $z_g\ne0$, because $\abs{W(g,x)}\ge\mu>0$. The point $g_*$ of (vii) lies in $S$, and by
\cref{lem:exponent}(f) and (viii), $\abs{z_{g_*}}\ge\mu E$; hence $\sum_{g\in S}\abs{z_g}\ge\mu E$.

Let $g\in G\setminus S$, so $\delta^2<\nds(x,g)$. By (viii) and \cref{lem:exponent}(g),
$\abs{z_g}\le2^D2^{-Ld(F+\kappa\delta^2/20)}$, and \cref{lem:exponent}(l) with $\alpha=\gamma=c$
and $\beta=2c$ bounds this by $2^DE\,2^{-cL}$. There are at most $\card G\le L$ such terms. For the
reference term, $0\le\btot{\kappa,L}(G)\le\frac12$ by (v), since it is a sum of positive numbers, so
(i), (ii) and \cref{lem:exponent}(h) give $\abs{\rco{\kappa,L}(G,x)}\le2^{-Ld(F+7\kappa/10)}$. Since
$\delta\le1$, $2c\le\kappa/20\le7\kappa/10$, and \cref{lem:exponent}(l) with $\alpha=\gamma=c$ and
$\beta=7\kappa/10$ gives $\abs{\rco{\kappa,L}(G,x)}\le E\,2^{-cL}$. With (vi),
\[
\abs R\le E\,(1+L2^D)\,2^{-cL}\le E\mu\frac{3\varepsilon^2}{16}
\le\frac{3\varepsilon^2}{16}\sum_{g\in S}\abs{z_g}.
\]
The dominated-sum estimate of \cref{sec:concentration-tools}, for the nonempty set $S$, the numbers
$z_g$, $u$, $R$, $\tau=\varepsilon/2$ and $\lambda=3\varepsilon^2/16$, applies because
$1-\varepsilon^2/8-3\varepsilon^2/16=1-5\varepsilon^2/16>0$. It gives $\bsum_{\kappa,L}(G,W)(x)\ne0$
and $\bigl\lvert\phase\bigl(\bsum_{\kappa,L}(G,W)(x)\bigr)-u\bigr\rvert\le
\sqrt{\varepsilon^2/4+3\varepsilon^2/4}=\varepsilon$.

(a) We first choose the constants. The compact set $K$ lies in the closed ball of some radius $r$
about $0$ for the maximum norm. Put $B=\max(r,\eta)$; then $K\subseteq[\eta,B]^2$. Let $\mu>0$ be
given by (P4) for $B+1$. The square $[\eta,B+1]^2$ is compact and contained in $[\eta,\infty)^2$, so
$f$ is uniformly continuous on it; let $\delta_f>0$ be such that $\abs{f(y)-f(y')}<\varepsilon/4$
for $y,y'\in[\eta,B+1]^2$ at distance less than $\delta_f$ in the maximum metric. Let $\rho_W>0$ be
given by (P5) for $B+1$ and $\varepsilon'=\varepsilon/4$. Put
\[
\rho=\min(\delta_f/2,\rho_W,1)>0,\qquad
\delta=\min\Bigl(\frac\rho{4(1+2B)^2},\,\frac1{4(1+2B)}\Bigr)>0.
\]
Then $4\delta(1+2B)\le1$, $4\delta(1+2B)^2\le\rho$ and $\delta\le1$. Let $L_1$ be given by (P2) for
$B$ and $\varepsilon_0=\delta/4$; by the tail bounds of \cref{sec:concentration-tools} let $L_2$ be
such that $(1+L2^{2B})2^{-(\kappa\delta^2/40)L}\le\mu\cdot3\varepsilon^2/16$ for $L\ge L_2$, and
$L_3$ such that $(1+L)2^{-(\kappa/10)L}\le\frac12$ for $L\ge L_3$. Put $L_0=\max(L_1,L_2,L_3)$.

Let $L\ge L_0$ and $x\in K$. We apply (b) with $D=2B$, $G=G_L$, $W=W_L$, $u=f(x)$ and the
numbers $\delta,\rho,\mu$ above. (i) is the hypothesis on $\kappa$ at $x$; (ii) holds since
$x\in[\eta,B]^2$; (iii) is (P1); (iv) was shown above; in (v), $\btot{\kappa,L}(G_L)\le\frac12$ by
\cref{lem:exponent}(i), since $L\ge L_3$; (vi) holds since $L\ge L_2$. For (vii), (P2) gives
$g\in G_L$ with $\abs{x_i-g_i}\le\delta/4$, and \cref{lem:exponent}(j) gives
$\nds(x,g)\le\delta^2/2$. (viii) follows from (P3) and (P4), and (x) is $\abs{f(x)}=1$. For (ix),
let $g\in G_L$ with $\abs{x_i-g_i}\le\rho$ for $i=1,2$. Then $g\in[\eta,B+1]^2$, so (P5) and (P6)
give $\abs{\phase(W_L(g,x))-f(g)}=\abs{\phase(W_L(g,x))-\phase(W_L(g,g))}\le\varepsilon/4$, and
$\abs{f(g)-f(x)}<\varepsilon/4$ because $\rho<\delta_f$. Hence
$\abs{\phase(W_L(g,x))-f(x)}\le\varepsilon/2$, and (b) gives the claim.

(c) We apply (a) with $W_L=W$ for every $L$. Condition (P3) holds by
\cref{lem:marked-overlap}(d), because $x_1,x_2\ge\eta>0$ and $s(g)\in[0,1]$. For (P4), given $B$,
take $\mu=\mu_B^N$ with $\mu_B=\frac{\cpl(B)^2}2(\frac12)^{1+2B}$, which is positive since
$\cpl(B)>0$ (\cref{prop:argument-bound}(b)); then $\mu\le\abs{W(g,x)}$ for $x\in[\eta,B]^2$ by
\cref{lem:marked-overlap}(e). For (P5), given $B$ and $\varepsilon'>0$, take $\rho$ from
\cref{prop:marker-sweep}(e) for $\eta,B,N,\varepsilon'$ and apply it with $s=s(g)$ and
$\sigma=\sigma(g)$. Condition (P6) is the hypothesis on $f$, since $W(g,g)=\Mk(g_1,g_2,s(g),\sigma(g))^N$.
Then (a) with $\min(\varepsilon,1)\in(0,1]$ in place of $\varepsilon$ gives $L_0$.
\end{proof}

\section{Lattice realisation and the one-site reset}\label{sec:lattice}

This section defines the lattice vectors and computes everything about them that the later
sections need, in exact form. \Cref{sec:lattice-vectors} defines them and describes them as tensor
products over the fibres of a block map. The fibre of a bond qubit is a two-qubit block and the fibre of a site qubit a six-qubit block
(\cref{lem:blocks}(d),(e)); since the target of the block map is the whole set of qubits, fibres may
be empty, and empty fibres contribute the scalar one. \Cref{lem:blocks} verifies the geometry of the
blocks, factorises the replica overlap of a lattice vector over them, and shows that the label
sites distinguish the branches in the sense of \cref{prop:branch-additivity}(e).
\Cref{prop:closed-form} evaluates the overlaps of the reference vector and the branch vectors on
the regions of the main theorems, writes the overlap of the superposed vector as a sum over
branches and then in closed form as a branch sum of \cref{def:branch-coeff}; in
\cref{sec:assembly} the concentration estimates of \cref{sec:concentration} are applied to this
closed form. Finally \cref{prop:reference-defect} computes the entropies and bounds the A1 defect
of the reference vector, which is the starting point of \cref{sec:dynamics}.

\subsection{The lattice vectors}\label{sec:lattice-vectors}

Throughout, $L,N\in\N$, the box $\Lambda_L$ and the regions $A_L$, $B_L$, $C_L$ and the site $P_L$
are those of \cref{thm:main}, and every site of $\Lambda_L$ carries $2N$ qubits; the qubits are
$\Qbt{2N}{\Lambda_L}$, and a qubit $(y,i)$ has the \emph{site} $y$ and the \emph{index} $i$.
\Cref{fig:lattice} shows the sites used below for $L=1$.

A site $y$ is \emph{top inner} if $y_2=55L-1$ and $y_1\in[45L,46L)\cup[50L,51L)$;
\emph{bottom inner} if $y_2=45L$ and $y_1\in[50L,51L)$; \emph{top outer} if $y_2=55L$ and
$y_1\in[45L,46L)\cup[50L,51L)$; \emph{bottom outer} if $y_2=45L-1$ and $y_1\in[50L,51L)$. The
\emph{paired site} is $\pair_L(y)=(y_1,y_2+1)$ if $y$ is top inner and $\pair_L(y)=(y_1,y_2-1)$
otherwise. A qubit $(y,i)$ is a \emph{bond qubit} if $i=0$ and $y$ is top inner or bottom inner,
and a \emph{site qubit} if $y=(45L,50L)$ and $i$ is even. For a bond qubit $x=(y,0)$ the
\emph{paired qubit} is $(\pair_L(y),0)$, a qubit by \cref{lem:blocks}(d).

For a site $y$ and $i\in\N$ the \emph{block representative}
$\brep_{L,N}(y,i)\in\Z^2\times\N$ is given by the first of the following rules that applies:
\begin{enumerate}[label=(\arabic*)]
\item if $i=0$ and $y$ is top outer, it is $((y_1,y_2-1),0)$;
\item if $i=0$ and $y$ is bottom outer, it is $((y_1,y_2+1),0)$;
\item if $y\in\{(45L,50L),(50L,50L)\}$, it is $((45L,50L),2\fl{i/2})$;
\item if $y\in\{(50L,50L-1),(45L-1,50L)\}$ and $i<N$, it is $((45L,50L),2i)$;
\item otherwise it is $(y,i)$.
\end{enumerate}
The \emph{block map} $\blk_{L,N}$ sends a qubit $(y,i)$ to the qubit $\brep_{L,N}(y,i)$
(\cref{lem:blocks}(b)); its fibres are the blocks of \cref{def:block-product}, and the target of
$\blk_{L,N}$ is the whole set of qubits. For $m\in\nset6$ and $n\in\N$ the \emph{copy sites} and
\emph{copy indices} are
\begin{align*}
(\cs_L(0),\dots,\cs_L(5))&=\bigl((45L,50L),(50L,50L),(45L,50L),(50L,50L-1),(50L,50L),(45L-1,50L)\bigr),\\
(\ci_n(0),\dots,\ci_n(5))&=(2n,\,2n,\,2n+1,\,n,\,2n+1,\,n),
\end{align*}
and for $L\ge1$ and $n<N$ the \emph{copy qubit} is $\cq_n(m)=(\cs_L(m),\ci_n(m))$, the $m$-th copy
of block $n$ (a qubit by \cref{lem:blocks}(e)).

Let $\mathit{bond}$ be a predicate on sites, $p$ a configuration on
$\Qbt{2N}{\Lambda_L}$ and $F$ a vector on the qubits $\nset6$. For a qubit $x$ and a configuration
$c$ the \emph{lattice factor} $\lfac(x,c)=\lfac_{L,N}(\mathit{bond},p,F)(x,c)$ is:
\begin{enumerate}[label=(\roman*)]
\item if $x=(y,0)$ is a bond qubit and $\mathit{bond}(y)$ holds: $1/\sqrt2$ if $c(x)$ equals $c$
at the paired qubit of $x$, and $0$ otherwise;
\item otherwise, if $x=(y,i)$ is a site qubit: $F\bigl(m\mapsto c(\cq_{i/2}(m))\bigr)$;
\item otherwise: $1$ if $c(q)=p(q)$ for every qubit $q$ with $\blk_{L,N}(q)=x$, and $0$ otherwise.
\end{enumerate}
The \emph{lattice vector} is $\lat_{L,N}(\mathit{bond},p,F)(c)=\prod_x\lfac(x,c)$, the product
running over all qubits $x$. By \cref{lem:blocks}(f) and \cref{prop:block-product}(j) it is the block product, over the blocks
of $\blk_{L,N}$, of the Bell vector on each two-qubit block of a bond with $\mathit{bond}$, of $F$
on each six-qubit block, read through $m\mapsto\cq_n(m)$, and of the basis vector of $p$ on every
other block; an empty block contributes the factor $1$.

Let $\lowb_L(y)$ be the predicate $y_2=45L$, and for
$n_A,n_C\in\N$ let $\upb_{L,n_A,n_C}(y)$ be the predicate that $y_2=55L-1$ and
$y_1\in[45L,45L+n_A)\cup[50L,50L+n_C)$. For $j\in\N$ the \emph{label sites} are
$a_{L,j}=(50L-2-j,\,50L+1)$ and $c_{L,j}=(50L+1+j,\,50L+1)$, and the \emph{label pattern}
$\lpat_{L,N,j}$ is the configuration that is $1$ at the qubits $(y,0)$ with
$y\in\{a_{L,j},c_{L,j}\}$ and $0$ at all other qubits. The \emph{reference vector} and, for
$s\in\R$ and $\sigma\in\{+,-\}$, the \emph{branch vector} are
\[
R_{L,N}=\lat_{L,N}(\lowb_L,0,e_{000000}),\qquad
\Bv_{L,N}(n_A,n_C,j,s,\sigma)=\lat_{L,N}(\upb_{L,n_A,n_C},\lpat_{L,N,j},m_{s,\sigma}),
\]
with $m_{s,\sigma}$ of \cref{def:marked-vector} and $0$ the configuration that is $0$ at every
qubit. So $R_{L,N}$ carries a Bell pair on the block of every bond qubit $(y,0)$ with
$\lowb_L(y)$, between the rows $45L$ and $45L-1$, and the configuration $0$ on every other block;
a branch vector carries a Bell pair on the block of every bond qubit $(y,0)$ with
$\upb_{L,n_A,n_C}(y)$, between the rows $55L-1$ and $55L$, the marked vector $m_{s,\sigma}$ on every
six-qubit block, and the label pattern on every other block.

Let $\kappa\in\R$, let $G\subset\R^2$ be finite, enumerated as
$g_0,\dots,g_{\card G-1}$ by the bijection $\nset{\card G}\to G$ that Mathlib fixes for $G$, and let
$s\colon\R^2\to\R$ and $\sigma\colon\R^2\to\{+,-\}$. For $g\in\R^2$ put
\[
\wt_{\kappa,L}(g)=2^{-L\wex\kappa(g)},\qquad n_A(g)=\fl{L\lbf\kappa(g)},\qquad
n_C(g)=\fl{L\rbf\kappa(g)}.
\]
For $j<\card G$ the \emph{grid branch} is
$B_j=\Bv_{L,N}\bigl(n_A(g_j),n_C(g_j),j,s(g_j),\sigma(g_j)\bigr)$, the \emph{tail vector} is
$T_{L,N}=\sum_{j<\card G}\sqrt{\wt_{\kappa,L}(g_j)}\,B_j$, and the \emph{superposed vector} is
\[
\Psi_{L,N}=\sqrt{1-\btot{\kappa,L}(G)}\;R_{L,N}+T_{L,N}.
\]
When the dependence on the data matters we write $T_{L,N}(\kappa,G,s,\sigma)$ and
$\Psi_{L,N}(\kappa,G,s,\sigma)$.
% Lean: IsTopInner, IsBottomInner (B0122/Lattice/Blocks.lean), IsTopOuter, IsBottomOuter, IsSiteAC, IsSiteBP, blockRepresentative (B0122/Lattice/Geometry.lean), pairedSite, IsBondQubit, IsSiteQubit, pairedQubit, blockMap, copySite, copyIndex, copyQubit (B0122/Lattice/QubitBlocks.lean), latticeFactor, latticeVector (B0122/Lattice/ProductState.lean), lowerBond, upperBond, referenceVector, branchVector (B0122/Lattice/BranchOverlap.lean), labelSiteA, labelSiteC, labelPattern (B0122/Lattice/LabelSites.lean), bondCountA, bondCountC, branchWeight, gridBranch, tailVector, superposedVector (B0122/Lattice/Superposition.lean)

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
\pgfmathtruncatemacro{\LL}{1}
\pgfmathtruncatemacro{\lo}{45*\LL-1}
\pgfmathtruncatemacro{\hi}{55*\LL}
\pgfmathtruncatemacro{\Lm}{\LL-1}
\fill[gray!10] ({45*\LL-0.5},{45*\LL-0.5}) rectangle ({50*\LL-0.5},{55*\LL-0.5});
\fill[gray!25] ({50*\LL-0.5},{45*\LL-0.5}) rectangle ({55*\LL-0.5},{50*\LL-0.5});
\fill[gray!17] ({50*\LL-0.5},{50*\LL-0.5}) rectangle ({55*\LL-0.5},{55*\LL-0.5});
\draw ({45*\LL-0.5},{45*\LL-0.5}) rectangle ({55*\LL-0.5},{55*\LL-0.5});
\draw ({50*\LL-0.5},{45*\LL-0.5}) -- ({50*\LL-0.5},{55*\LL-0.5});
\draw ({50*\LL-0.5},{50*\LL-0.5}) -- ({55*\LL-0.5},{50*\LL-0.5});
\foreach \i in {\lo,...,\hi} \foreach \j in {\lo,...,\hi} \fill (\i,\j) circle (1pt);
\foreach \t in {0,...,\Lm} {
  \draw[line width=1.6pt] ({45*\LL+\t},{55*\LL-1}) -- ({45*\LL+\t},{55*\LL});
  \draw[line width=1.6pt] ({50*\LL+\t},{55*\LL-1}) -- ({50*\LL+\t},{55*\LL});
  \draw[line width=1.6pt] ({50*\LL+\t},{45*\LL}) -- ({50*\LL+\t},{45*\LL-1});
  \node[draw,circle,fill=white,inner sep=1.8pt] at ({50*\LL-2-\t},{50*\LL+1}) {};
  \node[draw,circle,fill=white,inner sep=1.8pt] at ({50*\LL+1+\t},{50*\LL+1}) {};
}
\node[draw,rectangle,fill=white,inner sep=2.2pt] at ({45*\LL},{50*\LL}) {};
\node[draw,rectangle,fill=white,inner sep=2.2pt] at ({50*\LL},{50*\LL}) {};
\node[draw,rectangle,fill=white,inner sep=2.2pt] at ({50*\LL},{50*\LL-1}) {};
\node[draw,rectangle,fill=white,inner sep=2.2pt] at ({45*\LL-1},{50*\LL}) {};
\node[fill=gray!10,inner sep=1pt] at ({47*\LL},{47.5*\LL}) {$A_L$};
\node[fill=gray!25,inner sep=1pt] at ({53*\LL},{47.5*\LL}) {$B_L$};
\node[fill=gray!17,inner sep=1pt] at ({53*\LL},{52.5*\LL}) {$C_L$};
\node[left] at ({45*\LL-1.3},{50*\LL}) {$P_L$};
\end{tikzpicture}
\caption{The sites of $\Lambda_L$ in the rows and columns $45L-1,\dots,55L$ for $L=1$, with the
central square $\csq L$ split into $A_L$, $B_L$ and $C_L$. Thick segments join each top inner site to
its paired site in row $55L$ (columns $[45L,46L)$ and $[50L,51L)$) and each bottom inner site to its
paired site in row $45L-1$ (columns $[50L,51L)$). Squares mark the four copy sites $(45L,50L)$,
$(50L,50L)$, $(50L,50L-1)$ and $(45L-1,50L)=P_L$ of the six-qubit blocks, circles the label sites
$a_{L,j}$ and $c_{L,j}$, $j<L$, in row $50L+1$.}\label{fig:lattice}
\end{figure}

\subsection{Geometry and blocks}\label{sec:lattice-blocks}

For finite $X,Y\subset\Z^2$ and $a,b\in\R$ the \emph{bond weight} of a site $y$ is
$w_{X,Y,a,b}(y)=u^av^b$ with $u=\frac12$ if $y\in X$ and $u=1$ otherwise, and $v=\frac12$ if
$y\in Y$ and $v=1$ otherwise. For a configuration $c$ on $\Qbt{2N}{\Lambda_L}$, a site $y$ and
$i\in\N$ put $c[y,i]=c(y,i)$ if $y\in\Lambda_L$ and $i<2N$, and $c[y,i]=0$ otherwise. For $M\in\N$
and a map $r\colon\nset M\to\Z^2$ the \emph{label word} of $c$ is
$\ell_r(c)=\bigl(c[r(j),0]\bigr)_{j<M}\in\{0,1\}^M$. We write $\ell_A=\ell_r$ for $r(j)=a_{L,j}$ and
$\ell_C=\ell_r$ for $r(j)=c_{L,j}$ (with $M$ fixed by the context), and $\epsilon_j\in\{0,1\}^M$ is
the word of \cref{sec:overlaps-branches}, $1$ at $j$ and $0$ elsewhere. The notions
\emph{determined on} and \emph{determined off} are those of the paragraph after
\cref{def:extension}, for labels with values in $\{0,1\}^M$.

\begin{lemma}\label{lem:blocks}
Let $L,N\in\N$.
\begin{enumerate}[label=(\alph*)]
\item A site $x$ lies in $\Lambda_L$ if and only if $0\le x_1<100L$ and $0\le x_2<100L$, and then
$L\ge1$. Moreover $x\in A_L$ if and only if $x\in\Lambda_L$, $45L\le x_1<50L$ and $45L\le x_2<55L$;
$x\in B_L$ if and only if $x\in\Lambda_L$, $50L\le x_1<55L$ and $45L\le x_2<50L$; $x\in C_L$ if and
only if $x\in\Lambda_L$, $50L\le x_1<55L$ and $50L\le x_2<55L$; and $P_L=(45L-1,50L)$.
\item For every site $y$ and $i\in\N$, $\brep_{L,N}(y,i)$ is given by exactly one of the rules (1)
to (5) of \cref{sec:lattice-vectors}, namely the first that applies. If $y\in\Lambda_L$, the site of
$\brep_{L,N}(y,i)$ lies in $\Lambda_L$; if $i<2N$, its index is less than $2N$.
\item Let $L\ge1$, let $z$ be a site and $i\in\N$. If $y$ is top inner, then
$\brep_{L,N}(z,i)=(y,0)$ if and only if $z_1=y_1$, $z_2\in\{y_2,y_2+1\}$ and $i=0$. If $y$ is
bottom inner, then $\brep_{L,N}(z,i)=(y,0)$ if and only if $z_1=y_1$, $z_2\in\{y_2,y_2-1\}$ and
$i=0$. If $n<N$, then $\brep_{L,N}(z,i)=((45L,50L),2n)$ if and only if either
$z\in\{(45L,50L),(50L,50L)\}$ and $i\in\{2n,2n+1\}$, or $z\in\{(50L,50L-1),(45L-1,50L)\}$ and $i=n$.
\item For qubits $q,x$, $\blk_{L,N}(q)=x$ if and only if $\brep_{L,N}$ of the site and index of $q$
is the site and index of $x$. Let $x=(y,0)$ be a bond qubit. Then $\pair_L(y)\in\Lambda_L$, the
paired qubit of $x$ differs from $x$, and $\blk_{L,N}(q)=x$ if and only if $q$ is $x$ or the paired
qubit of $x$.
\item If $L\ge1$, then $\cs_L(m)\in\Lambda_L$ for every $m\in\nset6$; if $n<N$, then $\ci_n(m)<2N$
for every $m$; and if $L\ge1$ and $n<N$, the map $m\mapsto\cq_n(m)$ is injective on $\nset6$. Let
$x=((45L,50L),2n)$ be a site qubit; then $L\ge1$ and $n<N$, and $\blk_{L,N}(q)=x$ if and only if
$q=\cq_n(m)$ for some $m\in\nset6$.
\end{enumerate}
In (f) to (k), let $\mathit{bond}$ be a predicate on sites, $p$ a configuration on
$\Qbt{2N}{\Lambda_L}$ and $F$ a vector on $\nset6$, and write $\lat=\lat_{L,N}(\mathit{bond},p,F)$
and $\lfac=\lfac_{L,N}(\mathit{bond},p,F)$.
\begin{enumerate}[label=(\alph*),resume]
\item For every qubit $x$, $\lfac(x,c)=\lfac(x,c')$ whenever $c$ and $c'$ agree on the block
$\blk_{L,N}^{-1}(x)$. Let $\tilde G_x$ be the block factor of $\lfac(x,\cdot)$ as in
\cref{sec:overlaps-products}. If $x=(y,0)$ is a bond qubit and $\mathit{bond}(y)$ holds, then
$\tilde G_x$ is the Bell vector of the qubits $x$ and its paired qubit, which are distinct and
are the two elements of the block. If $x$ is a site qubit $((45L,50L),2n)$, then
$m\mapsto\cq_n(m)$ is a bijection of $\nset6$ onto the block of $x$ and
$\lfac(x,c)=F\bigl(m\mapsto c(\cq_n(m))\bigr)$ for every $c$. In all other cases $\tilde G_x$ is
the basis vector, on the block of $x$, of the restriction of $p$ to that block.
\item For all $S,T\subseteq\Qbt{2N}{\Lambda_L}$ and $a,b\in\R$,
\[
\Zrep(\lat;S,T;a,b)=\prod_x\Zrep\bigl(\tilde G_x;S\cap\blk_{L,N}^{-1}(x),
T\cap\blk_{L,N}^{-1}(x);a,b\bigr),
\]
the product over all qubits $x$. The factor of $x$ equals $u^av^b$, with $u=\frac12$ if $x\in S$ and
$u=1$ otherwise and $v=\frac12$ if $x\in T$ and $v=1$ otherwise, if $x=(y,0)$ is a bond qubit with
$\mathit{bond}(y)$ whose paired qubit lies neither in $S$ nor in $T$; it equals
$\Zrep(F;\{m:\cq_n(m)\in S\},\{m:\cq_n(m)\in T\};a,b)$ if $x=((45L,50L),2n)$ is a site qubit; and it
equals $1$ if $x$ is neither a site qubit nor a bond qubit $(y,0)$ with $\mathit{bond}(y)$.
\item Let $X,Y\subset\Z^2$ be finite with $\pair_L(y)\notin X$ and $\pair_L(y)\notin Y$ for every
bond qubit $(y,0)$ with $\mathit{bond}(y)$, and let $a,b\in\R$. Then, with $n_s$ the number of site
qubits,
\[
\Zrep(\lat;\qon X,\qon Y;a,b)=\prod_{\substack{(y,0)\text{ bond qubit}\\\mathit{bond}(y)}}w_{X,Y,a,b}(y)
\cdot\Zrep\bigl(F;\{m:\cs_L(m)\in X\},\{m:\cs_L(m)\in Y\};a,b\bigr)^{n_s}.
\]
\item If $L\ge1$, there are exactly $N$ site qubits.
\item Let $N\ge1$ and $L\ge1$, let $X,Y\subset\Z^2$ be finite with $\pair_L(y)\notin X$ and
$\pair_L(y)\notin Y$ for every bond qubit $(y,0)$, and let $a,b\in\R$. Then
\[
\Zrep(\lat;\qon X,\qon Y;a,b)=\prod_{\substack{(y,0)\text{ bond qubit}\\\mathit{bond}(y)}}w_{X,Y,a,b}(y)
\cdot\Zrep\bigl(F;\{m:\cs_L(m)\in X\},\{m:\cs_L(m)\in Y\};a,b\bigr)^N.
\]
\item If $\ip FF=1$, then $\ip\lat\lat=1$.
\item If $L\ge1$ and $j<L$, then $a_{L,j}\in\Lambda_L$, $c_{L,j}\in\Lambda_L$, $a_{L,j}\in A_L$ and
$c_{L,j}\in C_L$. For all $j,j'\in\N$: $a_{L,j}\notin B_L$, $a_{L,j}\notin C_L$, $c_{L,j}\notin A_L$,
$c_{L,j}\notin B_L$, $c_{L,j}\ne P_L$ and $a_{L,j}\ne c_{L,j'}$; moreover $a_{L,j}=a_{L,j'}$ if and
only if $j=j'$, and $c_{L,j}=c_{L,j'}$ if and only if $j=j'$.
\item Let $y$ be a site with $y_2\notin\{55L,45L-1,50L,50L-1\}$; then $\brep_{L,N}(y,i)=(y,i)$ for
every $i$. A qubit whose site is not in row $55L-1$ or row $45L$ is not a bond qubit; a qubit whose
site is not in row $50L$ is not a site qubit; and a qubit $x$ whose site is in none of the rows
$55L$, $45L-1$, $50L$, $50L-1$ satisfies $\blk_{L,N}(x)=x$.
\item Let $c,c'$ be configurations. If $y\in\Lambda_L$ and $i<2N$, then $c[y,i]=c(y,i)$. If $c$ and
$c'$ agree at every qubit with site $y$, then $c[y,i]=c'[y,i]$. Let $r\colon\nset M\to\Z^2$ and let
$X\subset\Z^2$ be finite. If $r(j)\in X$ for all $j$ and $c,c'$ agree on $\qon X$, then
$\ell_r(c)=\ell_r(c')$; if $r(j)\notin X$ for all $j$ and $c,c'$ agree outside $\qon X$, then
$\ell_r(c)=\ell_r(c')$.
\item Let $\mathit{bond}$ be a predicate on sites, $p$ a configuration, $F$ a vector on $\nset6$,
and let $c$ be a configuration with $\lat_{L,N}(\mathit{bond},p,F)(c)\ne0$. If a qubit $x$ is
neither a bond qubit nor a site qubit and $\blk_{L,N}(x)=x$, then $c(x)=p(x)$. If $N\ge1$,
$y\in\Lambda_L$ and $y_2=50L+1$, then $c[y,0]=p(y,0)$.
\item Let $M\le L$ and $N\ge1$, and let $\mathit{bond}$ and $F$ be as in (o). If $j<M$ and
$\lat_{L,N}(\mathit{bond},\lpat_{L,N,j},F)(c)\ne0$, then $\ell_A(c)=\epsilon_j$ and $\ell_C(c)=\epsilon_j$. If
$r\colon\N\to\Z^2$ satisfies $r(j)\in\Lambda_L$ and $r(j)_2=50L+1$ for all $j<L$, and
$\lat_{L,N}(\mathit{bond},0,F)(c)\ne0$, then $\ell_{r'}(c)=0$ for the restriction $r'$ of $r$ to
$\nset M$.
\item Let $X\subset\Z^2$ be finite. If $M\le L$ and $A_L\subseteq X$, then $\ell_A$ is determined
on $\qon X$. The label $\ell_A$ is determined off $\qon{B_L\cup C_L}$. If $M\le L$, then $\ell_C$ is
determined on $\qon{B_L\cup C_L}$. If every $y\in X$ lies in $A_L$ or in $B_L$ or equals $P_L$, then
$\ell_C$ is determined off $\qon X$.
\item Let $\kappa\in\R$, let $G$, $s$ and $\sigma$ be as in \cref{sec:lattice-vectors}, let $N\ge1$,
$\card G\le L$, $M=\card G$ and $z\in\C$. If $(zR_{L,N})(c)\ne0$, then $\ell_A(c)=0$ and
$\ell_C(c)=0$. If $j<\card G$ and $(zB_j)(c)\ne0$, then $\ell_A(c)=\epsilon_j$ and $\ell_C(c)=\epsilon_j$. In both
cases the vector without the factor $z$ is nonzero at $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) to (e) and (l) to (n) are statements about integer coordinates, proved by unfolding the
definitions of \cref{thm:main,sec:lattice-vectors} and comparing integers. The comparisons use that
for $L\ge1$ the six rows $55L$, $55L-1$, $50L$, $50L-1$, $45L$ and $45L-1$ are pairwise distinct,
and that the columns of the top and bottom inner and outer sites lie in $[45L,46L)\cup[50L,51L)$.

(a) If $x\in\Lambda_L$ then $0\le x_1<100L$, so $L\ge1$. The regions are subsets of the central
square $\csq L$, whose conditions combine with those of the region; for $A_L$ the condition
$45L\le x_1<55L$ of $\csq L$ and $x_1<50L$ give $45L\le x_1<50L$.

(b) Let $y\in\Lambda_L$, so $L\ge1$. Rule (1) moves a top outer site from row $55L$ to row $55L-1$
and rule (2) a bottom outer site from row $45L-1$ to row $45L$, in the same column of $[45L,51L)$;
rules (3) and (4) give the site $(45L,50L)\in\Lambda_L$; rule (5) keeps $y$. Rules (1) and (2) give
the index $0$, rule (3) gives $2\fl{i/2}\le i$, rule (4) applies only for $i<N$ and gives $2i<2N$,
and rule (5) gives $i$.

(c) Let $y$ be top inner, so $y_2=55L-1$. The value $(y,0)$ arises from rule (1) only for $i=0$ and
$z=(y_1,y_2+1)$, which is top outer; not from rule (2), whose values lie in row $45L$, nor from rules
(3) and (4), whose values lie in row $50L$; and from rule (5) only for $(z,i)=(y,0)$, to which rule
(5) applies because $y$ is neither outer nor one of the four sites of rules (3) and (4). The bottom
inner case is the same with rule (2) and row $45L-1$. The value $((45L,50L),2n)$ arises from rule
(3) exactly for $z\in\{(45L,50L),(50L,50L)\}$ and $2\fl{i/2}=2n$, from rule (4) exactly for
$z\in\{(50L,50L-1),(45L-1,50L)\}$ and $i=n<N$, and from no other rule.

(d) The first claim is the definition of $\blk_{L,N}$. The site of a bond qubit lies in
$\Lambda_L$, so $L\ge1$; the paired site lies in row $55L<100L$ or in row $45L-1\ge0$, so it lies in
$\Lambda_L$ and differs from $y$. The last claim is (c) for the site and index of $q$.

(e) The copy sites have coordinates in $[45L-1,50L]\subseteq[0,100L)$ for $L\ge1$, and the copy
indices $2n$, $2n+1$, $n$ are less than $2N$ for $n<N$. The copy sites separate $\{0,2\}$,
$\{1,4\}$, $\{3\}$ and $\{5\}$, and within $\{0,2\}$ and $\{1,4\}$ the indices $2n$ and $2n+1$
differ, so $m\mapsto\cq_n(m)$ is injective. For the site qubit $x$, $L\ge1$ because its site lies
in $\Lambda_L$, and $2n<2N$. By (c), $\blk_{L,N}(q)=x$ if and only if the site and index of $q$ are
one of $((45L,50L),2n)$, $((45L,50L),2n+1)$, $((50L,50L),2n)$, $((50L,50L),2n+1)$,
$((50L,50L-1),n)$ and $((45L-1,50L),n)$, which are $\cq_n(0)$, $\cq_n(2)$, $\cq_n(1)$, $\cq_n(4)$,
$\cq_n(3)$ and $\cq_n(5)$.

(f) By (d), a bond qubit $x$ and its paired qubit are distinct and are the elements of the block of
$x$; by (e), for a site qubit $x=((45L,50L),2n)$ the copy qubits $\cq_n(m)$ are pairwise distinct
and are the elements of its block. A site qubit is not a bond qubit, since it lies in row $50L$ and
bond qubits lie in the rows $55L-1$ and $45L$ (with $L\ge1$ by (a)). In case (i) of
\cref{sec:lattice-vectors}, $\lfac(x,c)$ depends only on $c$ at $x$ and at the paired qubit; in
case (ii) only on the values $c(\cq_{i/2}(m))$; in case (iii) only on the values $c(q)$ with
$\blk_{L,N}(q)=x$; in each case on $c$ on the block of $x$. The block factor is
$\tilde G_x(d)=\lfac(x,\bar d)$, with $\bar d$ equal to $d$ on the block and $0$ elsewhere. In
case (i) it is $1/\sqrt2$ if $d$ takes the same value at $x$ and at the paired qubit and $0$
otherwise, the Bell vector of \cref{def:extension}; a site qubit falls under case (ii); in the
remaining case $\tilde G_x(d)=1$ if $d(q)=p(q)$ on the block and $0$ otherwise.

(g) By (f) and $\lat(c)=\prod_x\lfac(x,c)$, the product formula is \cref{prop:block-product}(j).
For a bond qubit $x$ with $\mathit{bond}(y)$, assume also that its paired qubit $x'$ lies outside
$S\cup T$. Then the factor of $x$ is the replica overlap of the Bell vector $\beta=\bell x{x'}$ on the block
$\{x,x'\}$, and the Bell vector satisfies $\sum_c\abs{\beta(c)}^2=1$,
$\ext S{\rd\beta S}\beta=\frac12\beta$ for $x\in S\not\ni x'$, and
$\Zrep(\beta;S,T;a,b)=\lambda_S^a\lambda_T^b$ for $x'\notin S\cup T$, with
$\lambda_X=\frac12$ if $x\in X$ and $\lambda_X=1$ otherwise; this is $u^av^b$. For a site qubit, the
bijection $m\mapsto\cq_n(m)$ of (f) and \cref{prop:block-product}(k) give
$\Zrep(F;\{m:\cq_n(m)\in S\},\{m:\cq_n(m)\in T\};a,b)$. In the remaining case the factor is the
replica overlap of a basis vector $e_p$, which is $1$, since $\ext S{\rd{e_p}S}e_p=e_p$ and
$\ip{e_p}{e_p}=1$.

(h) Apply (g) with $S=\qon X$ and $T=\qon Y$; a qubit lies in $\qon X$ if and only if its site lies
in $X$ (\cref{def:sites}). For a bond qubit $x=(y,0)$ with $\mathit{bond}(y)$ the paired qubit has
the site $\pair_L(y)\notin X\cup Y$, so the factor of $x$ is $w_{X,Y,a,b}(y)$. The other qubits that
are not site qubits contribute $1$, and since no site qubit is a bond qubit, the remaining qubits are
the site qubits; for each of them $\cq_n(m)\in\qon X$ if and only if $\cs_L(m)\in X$, so each
contributes $\Zrep(F;\{m:\cs_L(m)\in X\},\{m:\cs_L(m)\in Y\};a,b)$.

(i) The map $n\mapsto((45L,50L),2n)$ is defined on $\nset N$, because $(45L,50L)=\cs_L(0)\in\Lambda_L$
by (e) and $2n<2N$; it is injective, and every site qubit is its value at $n=i/2$.

(j) The hypothesis contains that of (h), and $n_s=N$ by (i).

(k) By \cref{prop:block-product}(j), $\ip\lat\lat=\prod_x\ip{\tilde G_x}{\tilde G_x}$. By
(f), each factor is the norm of a Bell vector on two distinct qubits or of a basis vector, which is
$1$, or, for a site qubit, $\ip FF=1$ by \cref{prop:block-product}(k).

(l) Here $a_{L,j}=(50L-2-j,50L+1)$ and $c_{L,j}=(50L+1+j,50L+1)$. For $L\ge1$ and $j<L$ the first
coordinate of $a_{L,j}$ lies in $[49L-1,50L-2]\subseteq[45L,50L)$, that of $c_{L,j}$ in
$[50L+1,51L]\subseteq[50L,55L)$, and the row $50L+1$ lies in $[50L,55L)$; (a) gives the four
memberships. For all $j$, $a_{L,j}$ has first coordinate at most $50L-2$, so it lies neither in $B_L$
nor in $C_L$; $c_{L,j}$ has first coordinate at least $50L+1$, so it is not in $A_L$, and its row
$50L+1$ excludes $B_L$ and $P_L$. The first coordinates of $a_{L,j}$ and $c_{L,j'}$ differ, and
$j\mapsto50L-2-j$ and $j\mapsto50L+1+j$ are injective.

(m) Rules (1) to (4) apply only to sites in the rows $55L$, $45L-1$, $50L$ and $50L-1$, so rule (5)
applies. Bond qubits lie in the rows $55L-1$ and $45L$, site qubits in row $50L$, and the last claim
follows from the first.

(n) The first two claims are the definition of $c[y,i]$. Each entry of $\ell_r(c)$ is $c[r(j),0]$,
which depends only on $c$ at the qubits with site $r(j)$; these lie in $\qon X$ if $r(j)\in X$ and
outside $\qon X$ otherwise.

(o) Since $\lat_{L,N}(\mathit{bond},p,F)(c)=\prod_q\lfac(q,c)\ne0$, $\lfac(x,c)\ne0$; by case (iii)
it equals $1$, so $c(q)=p(q)$ for every $q$ with $\blk_{L,N}(q)=x$, in particular for $q=x$. For the
second claim, $y\in\Lambda_L$ gives $L\ge1$ and $N\ge1$ gives $0<2N$, so $c[y,0]=c(y,0)$; the row $50L+1$ differs from the six rows of
the beginning of the proof, so by (m) the qubit $(y,0)$ is neither a bond nor a site qubit and is
fixed by $\blk_{L,N}$, and the first claim applies.

(p) Since $j<M\le L$, $L\ge1$. For $j'<M$, $a_{L,j'}\in\Lambda_L$ lies in row $50L+1$ by (l), so by (o)
$c[a_{L,j'},0]=\lpat_{L,N,j}(a_{L,j'},0)$, which is $1$ exactly for $j'=j$ by (l). Hence
$\ell_A(c)=\epsilon_j$, and likewise $\ell_C(c)=\epsilon_j$. For the second claim, (o) gives
$c[r(j'),0]=0$ for $j'<M\le L$.

(q) Let $j<M$. If $M\le L$, then $a_{L,j}\in A_L\subseteq X$ and $c_{L,j}\in C_L$ by (l), and (n)
gives the first and the third claim. For all $j$, $a_{L,j}\notin B_L\cup C_L$, and $c_{L,j}\notin X$
because $c_{L,j}$ lies neither in $A_L$ nor in $B_L$ and differs from $P_L$; (n) gives the second and
the fourth claim.

(r) If $(zv)(c)\ne0$, then $v(c)\ne0$. Since $R_{L,N}=\lat_{L,N}(\lowb_L,0,e_{000000})$, the second
claim of (p), for $r(j)=a_{L,j}$ and for $r(j)=c_{L,j}$ (admissible by (l)), gives
$\ell_A(c)=\ell_C(c)=0$. Since
$B_j=\lat_{L,N}(\upb_{L,n_A(g_j),n_C(g_j)},\lpat_{L,N,j},m_{s(g_j),\sigma(g_j)})$, the first claim of
(p) gives $\ell_A(c)=\ell_C(c)=\epsilon_j$.
\end{proof}

The counts of qubits used below are the following; each holds for $L,N\ge1$, the counts of the
upper bonds for $n_A,n_C\le L$.
\begin{center}
\begin{tabular}{lll}
set of qubits & number & proved in\\\hline
site qubits & $N$ & \cref{lem:blocks}(i)\\
bond qubits $(y,0)$ with $\lowb_L(y)$ & $L$ & \cref{prop:closed-form}(e)\\
bond qubits $(y,0)$ with $\upb_{L,n_A,n_C}(y)$ and $y_1<50L$ & $n_A$ & \cref{prop:closed-form}(e)\\
bond qubits $(y,0)$ with $\upb_{L,n_A,n_C}(y)$ and $y_1\ge50L$ & $n_C$ & \cref{prop:closed-form}(e)
\end{tabular}
\end{center}
Each bond qubit forms a two-qubit block with its paired qubit (\cref{lem:blocks}(d)) and each site
qubit a six-qubit block (\cref{lem:blocks}(e)).
% Lean: card_filter_isSiteQubit (B0122/Lattice/ProductOverlap.lean), card_bondRow, card_lowerBonds, card_upperBonds_left, card_upperBonds_right (B0122/Lattice/BranchOverlap.lean), blockMap_eq_bond_iff, blockMap_eq_site_iff (B0122/Lattice/QubitBlocks.lean)

\subsection{The replica overlaps in closed form}\label{sec:lattice-closed}

\begin{proposition}\label{prop:closed-form}
Let $L,N\in\N$ and $\kappa\in\R$, let $G$, $s$, $\sigma$, $g_j$, $B_j$, $T=T_{L,N}$ and
$\Psi=\Psi_{L,N}$ be as in \cref{sec:lattice-vectors}, and write $R=R_{L,N}$,
$Q=\btot{\kappa,L}(G)$ and $\wt=\wt_{\kappa,L}$. For $n_A,n_C,j\in\N$, $t\in\R$ and
$\tau\in\{+,-\}$ write $\Bv=\Bv_{L,N}(n_A,n_C,j,t,\tau)$, and put $S_1=\qon{A_L\cup B_L}$,
$S_2=\qon{A_L\cup\{P_L\}\cup B_L}$ and $T'=\qon{B_L\cup C_L}$.
\begin{enumerate}[label=(\alph*)]
\item For every $g\in\R^2$ and all $a,b\in\R$,
$\wt(g)^{1+a+b}\bigl((\frac12)^a\bigr)^{n_A(g)}\bigl((\frac12)^b\bigr)^{n_C(g)}=\bco{\kappa,L}(g,(a,b))$.
\item Let $N\ge1$, $L\ge1$, $\card G\le L$, $Q\le1$, $0\le\kappa\le1$, and $g_1,g_2\ge0$ and
$s(g)\in[0,1]$ for every $g=(g_1,g_2)\in G$, and let $a,b>0$. Then
\[
\rz ab(\Psi;A_L,B_L,C_L)=\bsum_{\kappa,L}(G,W)(a,b),\qquad
W(g,x)=\Mk\bigl(x_1,x_2,s(g),\sigma(g)\bigr)^N.
\]
\item Under the hypotheses of (b), the number
$\rz ab(\Psi;A_L\cup\{P_L\},B_L,C_L)$ has imaginary part $0$ and positive real part.
\item Let $N\ge1$ and $L\ge1$. For all $a,b\in\R$, the numbers $\rz ab(R;A_L,B_L,C_L)$ and
$\rz ab(R;A_L\cup\{P_L\},B_L,C_L)$ have imaginary part $0$ and positive real part.
\item Let $N\ge1$ and $L\ge1$. The number of bond qubits $(y,0)$ with $\lowb_L(y)$ is $L$. If
$n_A,n_C\le L$, the number of bond qubits $(y,0)$ with $\upb_{L,n_A,n_C}(y)$ and $y_1<50L$ is
$n_A$, and the number of those with $y_1\ge50L$ is $n_C$.
\item Let $N\ge1$ and $L\ge1$. For all $a,b\in\R$,
\[
\Zrep(R;S_1,T';a,b)=\Zrep(R;S_2,T';a,b)=\Bigl(\bigl(\tfrac12\bigr)^a\bigl(\tfrac12\bigr)^b\Bigr)^L.
\]
\item Let $N\ge1$, $L\ge1$, $n_A,n_C\le L$, $0\le t\le1$ and $a,b>0$. Then
\begin{align*}
\Zrep(\Bv;S_1,T';a,b)&=\Bigl(\bigl(\tfrac12\bigr)^a\Bigr)^{n_A}\Bigl(\bigl(\tfrac12\bigr)^b\Bigr)^{n_C}
\Mk(a,b,t,\tau)^N,\\
\Zrep(\Bv;S_2,T';a,b)&=\Bigl(\bigl(\tfrac12\bigr)^a\Bigr)^{n_A}\Bigl(\bigl(\tfrac12\bigr)^b\Bigr)^{n_C}
\Bigl((1-t)^{1+a+b}+t^{1+a+b}\bigl(\tfrac12\bigr)^a\,\frac{(\frac12)^b+(\frac16)^b}2\Bigr)^N,
\end{align*}
and the second number is real.
\item $\ip RR=1$, and $\ip\Bv\Bv=1$ whenever $0\le t\le1$.
\item $\wt(g)>0$ for every $g\in\R^2$, $Q=\sum_{j<\card G}\wt(g_j)$ and $Q\ge0$. If $0\le\kappa\le1$
and $g\in\R^2$ has $g_1,g_2\ge0$, then $n_A(g)\le L$ and $n_C(g)\le L$.
\item Let $N\ge1$, $\card G\le L$ and $Q\le1$, let $X\subset\Z^2$ be finite with $A_L\subseteq X$
and such that every $y\in X$ lies in $A_L$ or in $B_L$ or equals $P_L$, and let $a,b>0$. Then, with
$S=\qon X$,
\[
\Zrep(\Psi;S,T';a,b)=(1-Q)^{1+a+b}\,\Zrep(R;S,T';a,b)
+\sum_{j<\card G}\wt(g_j)^{1+a+b}\,\Zrep(B_j;S,T';a,b).
\]
\item If $s(g)\in[0,1]$ for every $g\in G$, then $\ip{B_j}{B_j}=1$ for every $j<\card G$. If $N\ge1$
and $\card G\le L$, then $\ip RT=0$; if moreover $s(g)\in[0,1]$ for every $g\in G$, then
$\ip TT=Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
(e) If $(x_0+t',y_0)\in\Lambda_L$ for all $t'<n$ and a set of qubits consists exactly of the qubits
with index $0$, row $y_0$ and first coordinate in $[x_0,x_0+n)$, then it has $n$ elements, since
$t'\mapsto((x_0+t',y_0),0)$ is a bijection from $\nset n$ onto it (index $0$ exists because $N\ge1$).
A bond qubit $(y,0)$ satisfies $\lowb_L(y)$ if and only if $y_2=45L$ and $50L\le y_1<51L$, because
top inner sites lie in row $55L-1\ne45L$; this gives $L$. If $n_A,n_C\le L$, a bond qubit $(y,0)$
satisfies $\upb_{L,n_A,n_C}(y)$ if and only if $y_2=55L-1$ and
$y_1\in[45L,45L+n_A)\cup[50L,50L+n_C)$, since these columns lie in $[45L,46L)\cup[50L,51L)$ and
bottom inner sites lie in row $45L$; splitting at $y_1<50L$ gives $n_A$ and $n_C$.

For (f) and (g) we apply \cref{lem:blocks}(j) with $X\in\{A_L\cup B_L,A_L\cup\{P_L\}\cup B_L\}$ and
$Y=B_L\cup C_L$. Its hypothesis holds: a paired site lies in row $55L$ or $45L-1$, outside $A_L$,
$B_L$ and $C_L$, whose sites have $45L\le x_2<55L$ by \cref{lem:blocks}(a), and different from $P_L$,
whose row is $50L$. The copy sites are $\cs_L(0)=\cs_L(2)=(45L,50L)\in A_L$,
$\cs_L(1)=\cs_L(4)=(50L,50L)\in C_L$, $\cs_L(3)=(50L,50L-1)\in B_L$ and $\cs_L(5)=P_L$, which lies in
none of the three regions. Hence
\begin{gather*}
\{m:\cs_L(m)\in A_L\cup B_L\}=\{0,2,3\},\qquad\{m:\cs_L(m)\in B_L\cup C_L\}=\{1,3,4\},\\
\{m:\cs_L(m)\in A_L\cup\{P_L\}\cup B_L\}=\{0,2,3,5\}.
\end{gather*}

(f) A bond qubit $(y,0)$ with $\lowb_L(y)$ is bottom inner, so $y\in B_L$ lies in $X$ and in $Y$,
and its weight is $(\frac12)^a(\frac12)^b$; there are $L$ of them by (e). The site factor is the
replica overlap of a basis vector $e_p$, which is $1$, since $\ext S{\rd{e_p}S}e_p=e_p$ and
$\ip{e_p}{e_p}=1$.

(g) A bond qubit $(y,0)$ with $\upb_{L,n_A,n_C}(y)$ is top inner. If $y_1<50L$, then $y\in A_L$
and $y\notin B_L\cup C_L$ (as $y_2=55L-1\ge50L$ and $y_1<50L$), so its weight is $(\frac12)^a$. If
$y_1\ge50L$, then $y\in C_L$, $y\notin A_L\cup B_L$ and $y\ne P_L$, so its weight is $(\frac12)^b$.
By (e) the product of the weights is $((\frac12)^a)^{n_A}((\frac12)^b)^{n_C}$. The site factors are
$\Zrep(m_{t,\tau};\{0,2,3\},\{1,3,4\};a,b)=\Mk(a,b,t,\tau)$ and
$\Zrep(m_{t,\tau};\{0,2,3,5\},\{1,3,4\};a,b)=(1-t)^{1+a+b}+t^{1+a+b}(\frac12)^a\bigl((\frac12)^b
+(\frac16)^b\bigr)/2$ by \cref{prop:marked}, for $0\le t\le1$ and $a,b>0$; the second is real.

(h) By \cref{lem:blocks}(k), with $\ip{e_{000000}}{e_{000000}}=1$ and, for $0\le t\le1$,
$\ip{m_{t,\tau}}{m_{t,\tau}}=1$ (\cref{prop:marked}).

(i) $\wt(g)=2^{-L\wex\kappa(g)}>0$, and the enumeration $j\mapsto g_j$ is a bijection
$\nset{\card G}\to G$, so $Q=\sum_j\wt(g_j)\ge0$. If $g_1,g_2\ge0$, then
$y_1=g_1/(1+g_1+g_2)\ge0$, so $\lbf\kappa(g)=\kappa(\frac15-\frac{y_1}{10})\le\frac\kappa5\le1$ for
$0\le\kappa\le1$, and $n_A(g)=\fl{L\lbf\kappa(g)}\le L$; likewise for $n_C(g)$.

(j) Write $\Psi=R'+\sum_jB'_j$ with $R'=\sqrt{1-Q}\,R$ and $B'_j=\sqrt{\wt(g_j)}\,B_j$, and apply
\cref{prop:branch-additivity}(e) with $M=\card G$ and the labels $\ell_A$, $\ell_C$. Its hypotheses
hold by \cref{lem:blocks}(q),(r): $\ell_A$ is determined on $S$ (as $M\le L$ and $A_L\subseteq X$)
and off $T'$, $\ell_C$ is determined on $T'$ and off $S$ (by the hypothesis on $X$), $R'$ is
supported where $\ell_A=\ell_C=0$ and $B'_j$ where $\ell_A=\ell_C=\epsilon_j$. By
\cref{prop:branch-additivity}(d), $\Zrep(zv;S,T';a,b)=(\abs z^2)^{1+a+b}\Zrep(v;S,T';a,b)$ for
$a,b>0$, and $\abs{\sqrt x}^2=x$ for $x=1-Q\ge0$ and $x=\wt(g_j)>0$.

(k) The first assertion follows from (h). Independently of the marker values,
\cref{lem:blocks}(r) and \cref{prop:branch-additivity}(f) give $\ip RT=0$ when $N\ge1$ and
$\card G\le L$. Under the additional marker hypothesis, the same label argument, with the vector
$0$ in place of $R$, and the first assertion give
$\ip TT=\sum_j\wt(g_j)\ip{B_j}{B_j}=\sum_j\wt(g_j)=Q$ by (i).

(a) Since $((\frac12)^a)^n=2^{-an}$ for $n\in\N$, the left side is
$(2^{-L\wex\kappa(g)})^{1+a+b}2^{-(an_A(g)+bn_C(g))}$, the branch coefficient of
\cref{def:branch-coeff} at $x=(a,b)$.

(b) By \cref{def:extension}, $\rz ab(\Psi;A_L,B_L,C_L)=\Zrep(\Psi;S_1,T';a,b)$, and $X=A_L\cup B_L$
satisfies the hypotheses of (j). By (f), the reference term is
$(1-Q)^{1+a+b}2^{-(a+b)L}=\rco{\kappa,L}(G,(a,b))$. For $j<\card G$, (i) gives
$n_A(g_j),n_C(g_j)\le L$, and $s(g_j)\in[0,1]$, so (g) and (a) give
$\wt(g_j)^{1+a+b}\Zrep(B_j;S_1,T';a,b)=\bco{\kappa,L}(g_j,(a,b))\Mk(a,b,s(g_j),\sigma(g_j))^N$.
Reindexing the sum over $j$ by $j\mapsto g_j$ gives the branch sum.

(c) Here $\rz ab(\Psi;A_L\cup\{P_L\},B_L,C_L)=\Zrep(\Psi;S_2,T';a,b)$, and
$X=A_L\cup\{P_L\}\cup B_L$ satisfies the hypotheses of (j). By (f), the reference term is the real
number $(1-Q)^{1+a+b}((\frac12)^a(\frac12)^b)^L\ge0$, positive if $Q<1$. By (g), as in (b), the
term of $j$ is $\wt(g_j)^{1+a+b}$ times the second product of (g) for $t=s(g_j)$, which is real; it
is positive, since $\wt(g_j)>0$ by (i) and the base of its $N$-th power is positive: its first
summand $(1-t)^{1+a+b}$ is positive for $t<1$, and for $t=1$ it equals
$(\frac12)^a((\frac12)^b+(\frac16)^b)/2>0$. If $Q=1$, then $G\ne\emptyset$, since the empty sum is
$0$. Hence the sum is real with positive real part.

(d) By \cref{def:extension} and (f), both numbers equal $((\frac12)^a(\frac12)^b)^L>0$.
\end{proof}

\subsection{Entropies and the A1 defect of the reference vector}\label{sec:lattice-reference}

For a finite set $X\subset\Z^2$ of sites, the set of \emph{cut bonds} $\mathrm{cut}_{L,N}(X)$ is the
set of bond qubits $(y,0)$ with $\lowb_L(y)$ such that exactly one of $y$ and $\pair_L(y)$ lies in
$X$, that is, $y\in X$ if and only if $\pair_L(y)\notin X$. For a finite set $Z\subset\Z^2$ and
sites $y,y'$ put $\chi_Z(y,y')=1$ if exactly one of $y,y'$ lies in $Z$ and $\chi_Z(y,y')=0$
otherwise. The \emph{lower bond qubits} are the bond qubits $(y,0)$ with $\lowb_L(y)$.

\begin{proposition}\label{prop:reference-defect}
Let $L,N\in\N$, write $R=R_{L,N}$ and $\Sigma$ for the sum over the lower bond qubits $(y,0)$, and
let $B,C,D\subset\Z^2$ be finite. Put
$f(y,y')=\chi_{B\cup C}(y,y')+\chi_{C\cup D}(y,y')-\chi_B(y,y')-\chi_D(y,y')$, and let $K$ be the set
of lower bond qubits $(y,0)$ such that $y\in C$ and $\pair_L(y)\notin B\cup C\cup D$, or
$\pair_L(y)\in C$ and $y\notin B\cup C\cup D$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{cut}_{L,N}(X)$ is the set of lower bond qubits $(y,0)$ with $\chi_X(y,\pair_L(y))=1$,
and $\card{\mathrm{cut}_{L,N}(X)}=\Sigma\,\chi_X(y,\pair_L(y))$, for every finite $X\subset\Z^2$.
Moreover $\dfct R{B,C,D}=\Sigma\,f(y,\pair_L(y))$.
\end{enumerate}
In (b), (e) and the last claim of (d), let $B$, $C$ and $D$ be pairwise disjoint.
\begin{enumerate}[label=(\alph*),resume]
\item Every site lies in exactly one of $B$, $C$, $D$ and $\Z^2\setminus(B\cup C\cup D)$. For all
sites $y,y'$, $f(y,y')\le2$ if $y\in C$ and $y'\notin B\cup C\cup D$, or $y'\in C$ and $y\notin
B\cup C\cup D$, and $f(y,y')\le0$ otherwise. Consequently $\dfct R{B,C,D}\le2\card K$.
\item For all sites $x,y$, $\dist(y,\pair_L(y))=1$ and $\dist(x,y)=\dist(y,x)$. If $\ell\in\R$
satisfies $\ell\ge2$ and $\ell\le\dist(x,y)$ for all $x\in C$ and $y\in\Lambda_L\setminus(B\cup
C\cup D)$, then $K=\emptyset$.
\item If $L\ge1$ and $\lowb_L(y)$, then $\pair_L(y)=(y_1,y_2-1)$. The number of lower bond qubits
$(y,0)$ with $y\in C$ and the number of those with $\pair_L(y)\in C$ are at most $\card C$, and
$\dfct R{B,C,D}\le4\card C$.
\item Let $c,\ell\in\R$ with $c\ge0$, $\ell\ge0$ and $\ell\le\dist(x,y)$ for all $x\in C$ and
$y\in\Lambda_L\setminus(B\cup C\cup D)$. Then
$\dfct R{B,C,D}\le4e^{2c}\card C\,e^{-c\ell}$.
\item For every finite $X\subset\Z^2$,
\[
\rd RX\,\rd RX=\bigl(\tfrac12\bigr)^{\card{\mathrm{cut}_{L,N}(X)}}\rd RX
\qquad\text{and}\qquad\SX RX=\card{\mathrm{cut}_{L,N}(X)}.
\]
\item If $L\ge1$ and $N\ge1$, then for every finite $X\subset\Z^2$, $\SX RX$ is the number of
integers $x_1$ with $50L\le x_1<51L$ such that exactly one of the sites $(x_1,45L)$ and
$(x_1,45L-1)$ lies in $X$.
\item Let $B$, $C$ and $D$ be pairwise disjoint, and let $\ell\in\R$ satisfy $\ell\ge2$ and
$\ell\le\dist(x,y)$ for all $x\in C$ and $y\in\Lambda_L\setminus(B\cup C\cup D)$. Then
$\dfct R{B,C,D}=0$.
\end{enumerate}
\end{proposition}
% Lean: lowerBondQubits, cutBonds_eq_filter, card_cutBonds, region_cases, cut_combination_le, a1Defect_referenceVector, a1Defect_referenceVector_le, latticeDist_pairedSite, latticeDist_comm, filter_crossing_eq_empty, card_filter_site_le, pairedSite_of_lowerBond, card_filter_paired_le, a1Defect_referenceVector_le_card, a1Defect_referenceVector_le_exp (B0122/Lattice/ReferenceDefect.lean), cutBonds, bellVector_comm, eigen_bellVector_of_mem, eigen_bellVector_of_notMem, eigen_bellVector_of_notMem_mem, eigen_of_basisVector, blockFactor_reference_of_site, qubitState_blockFactor_reference_mul_self, referenceVector_eq_blockProduct, prod_ite_cutBonds, siteReducedState_referenceVector_mul_self, siteEntropy_referenceVector (B0122/Lattice/ReferenceEntropy.lean), isHermitian_qubitState (B0122/States/Extension.lean), trace_reducedState (B0077/States/Reduced.lean), pairedSite_lower, P0040.card_cutBonds, cor_reference_entropy, cor_reference_defect (P0040/Reference.lean), a1Defect_nonneg (B0122/Entropy/A1Defect.lean), operatorExtension_qubitState_basisVector, bellVector, sum_norm_sq_bellVector, operatorExtension_qubitState_bellVector, operatorExtension_qubitState_of_forall_notMem, operatorExtension_qubitState_of_forall_mem, star_dotProduct_self_eq (B0122/States/BasisState.lean), qubitState_mul_self_of_eigen, qubitState_blockProduct_mul_self (B0122/States/MarginalSquare.lean)

\begin{proof}
(f) By \cref{lem:blocks}(f) and \cref{prop:block-product}(j), $R$ is the block product of the block
factors $\tilde G_x$ of its lattice factors. Put $S=\qon X$, $S_x=S\cap\blk_{L,N}^{-1}(x)$, and
let $\lambda_x=\frac12$ if $x\in\mathrm{cut}_{L,N}(X)$ and $\lambda_x=1$ otherwise. First,
$\ext{S_x}{\rd{\tilde G_x}{S_x}}\tilde G_x=\lambda_x\tilde G_x$ for every $x$. Let
$x=(y,0)$ be a lower bond qubit with paired qubit $x'$; then $\tilde G_x$ is the Bell vector
$\beta=\bell x{x'}$ on $\{x,x'\}$, and $x\in S_x$ if and only if $y\in X$, $x'\in S_x$ if and only if
$\pair_L(y)\in X$. If both or neither lie in $S_x$, then $x\notin\mathrm{cut}_{L,N}(X)$, and the
eigenvalue is $\sum_c\abs{\beta(c)}^2=1$, since $\ext S{\rd\psi S}\psi=(\sum_c\abs{\psi(c)}^2)\psi$
whenever $S$ is empty or the whole set of qubits. If exactly one lies in $S_x$, then
$x\in\mathrm{cut}_{L,N}(X)$, and the eigenvalue is $\frac12$, since $\ext S{\rd\beta S}\beta=\frac12\beta$
when $S$ contains exactly one of the two qubits (the Bell vector is symmetric in them). Every other
$x$ is not in $\mathrm{cut}_{L,N}(X)$, and $\tilde G_x$ is a basis vector by \cref{lem:blocks}(f):
for a site qubit $x=((45L,50L),2n)$, $\tilde G_x(d)=e_{000000}(m\mapsto d(\cq_n(m)))$ is $1$ if
$d$ vanishes on the block and $0$ otherwise. A basis vector $e_p$ has the eigenvalue $1$, since
$\ext S{\rd{e_p}S}e_p=e_p$.

Next, $\ext S{\rd\psi S}\psi=\mu\psi$ gives $\rd\psi S\rd\psi S=\mu\rd\psi S$: with
$M(x,z)=\psi(x\sqcup z)$, $\rd\psi S=MM^*$, the hypothesis says $\rd\psi SM=\mu M$, and
$\rd\psi S\rd\psi S=(\rd\psi SM)M^*$. So each block satisfies
$\rd{\tilde G_x}{S_x}^2=\lambda_x\rd{\tilde G_x}{S_x}$. For a block product whose block
marginals satisfy $\rho_x^2=c_x\rho_x$, the marginal $\rho$ satisfies $\rho^2=(\prod_xc_x)\rho$: the
map $O\mapsto\ext SO$ is injective and multiplicative, and by \cref{prop:block-product}(c),(d),
applied twice, $\ext S\rho\,\ext S\rho$ and $(\prod_xc_x)\ext S\rho$ agree on every basis vector. With
$\prod_x\lambda_x=(\frac12)^{\card{\mathrm{cut}_{L,N}(X)}}$ this is the first claim, since
$\rd RX=\rd RS$. The matrix $\rd RX$ is Hermitian with trace $\ip RR=1$ (\cref{prop:closed-form}(h)),
and the flat-spectrum formula of \cref{sec:entropy-sign} with
$c=(\frac12)^{\card{\mathrm{cut}_{L,N}(X)}}>0$ gives $\SX RX=-\log c/\log2=\card{\mathrm{cut}_{L,N}(X)}$.

(a) The first claim is the definition of $\mathrm{cut}_{L,N}(X)$, and counting gives the second. By
(f), each entropy in $\dfct R{B,C,D}$ is the number of cut bonds of its set, so
$\dfct R{B,C,D}=\Sigma\bigl(\chi_{B\cup C}+\chi_{C\cup D}-\chi_B-\chi_D\bigr)(y,\pair_L(y))
=\Sigma\,f(y,\pair_L(y))$.

(b) The first claim holds because $B$, $C$, $D$ are pairwise disjoint. Write $r(y)\in\{B,C,D,O\}$
for the part containing $y$, with $O=\Z^2\setminus(B\cup C\cup D)$; then $f(y,y')$ depends only on
the unordered pair $\{r(y),r(y')\}$. If $r(y)=r(y')$, all four values of $\chi$ vanish. Otherwise
the values $(\chi_{B\cup C},\chi_{C\cup D},\chi_B,\chi_D)$ and $f$ are:
\[
\begin{array}{c|cccccc}
\{r(y),r(y')\}&\{B,C\}&\{B,D\}&\{B,O\}&\{C,D\}&\{C,O\}&\{D,O\}\\\hline
(\chi_{B\cup C},\chi_{C\cup D},\chi_B,\chi_D)&(0,1,1,0)&(1,1,1,1)&(1,0,1,0)&(1,0,0,1)&(1,1,0,0)&(0,1,0,1)\\
f&0&0&0&0&2&0
\end{array}
\]
So $f(y,y')=2$ if $\{r(y),r(y')\}=\{C,O\}$, which is the stated condition, and $f(y,y')=0$
otherwise. By (a), $\dfct R{B,C,D}\le\Sigma\,2[(y,0)\in K]=2\card K$.

(c) The paired site has the same first coordinate and a second coordinate differing by $1$, and
$\abs u=\abs{-u}$ gives the symmetry. Let $(y,0)\in K$. If $y\in C$ and
$\pair_L(y)\notin B\cup C\cup D$, then $\pair_L(y)\in\Lambda_L$ (\cref{lem:blocks}(d)) and
$\ell\le\dist(y,\pair_L(y))=1$; if $\pair_L(y)\in C$ and $y\in\Lambda_L\setminus(B\cup C\cup D)$,
then $\ell\le\dist(\pair_L(y),y)=1$. Both contradict $\ell\ge2$.

(d) For $L\ge1$ a site in row $45L$ is not top inner, so $\pair_L(y)=(y_1,y_2-1)$. The map
$(y,0)\mapsto y$ is injective, and so is $(y,0)\mapsto\pair_L(y)=(y_1,y_2-1)$ on lower bond qubits
(which exist only for $L\ge1$); they map the two sets of the claim into $C$. As $K$ lies in their
union, $\card K\le2\card C$, and (b) gives $\dfct R{B,C,D}\le4\card C$.

(e) If $\ell\ge2$, then $K=\emptyset$ by (c), so $\dfct R{B,C,D}\le0$ by (b), and the right side is
nonnegative. If $\ell<2$, then $e^{2c}e^{-c\ell}=e^{c(2-\ell)}\ge1$, and (d) gives the claim.

(g) By (f), $\SX RX=\card{\mathrm{cut}_{L,N}(X)}$. A site $y$ with $y_2=45L$ is not top inner, since
$45L\ne55L-1$, so $\pair_L(y)=(y_1,45L-1)$. For a site $y\in\Lambda_L$ with $y_2=45L$, the qubit
$(y,0)$ exists since $N\ge1$, and is a bond qubit exactly when $50L\le y_1<51L$. Conversely, every
site in this interval on that row belongs to $\Lambda_L$. Therefore $(y,0)\mapsto y_1$ is a
bijection from $\mathrm{cut}_{L,N}(X)$ onto the set of integers $x_1\in[50L,51L)$ with
$(x_1,45L)\in X$ if and only if $(x_1,45L-1)\notin X$.

(h) By (c), $K=\emptyset$, and by (b), $\dfct R{B,C,D}\le2\card K=0$. By the nonnegativity of the A1
defect for pairwise disjoint regions (\cref{sec:entropy-sign}), $\dfct R{B,C,D}\ge0$.
\end{proof}

\section{A1-preservation and phase equivalence}\label{sec:dynamics}

This section proves that the reference family and the phase family of \cref{def:phase-families}
are in the same phase in the sense of \cref{def:samephase}. The interaction is the box interaction
$\bint(\gen)$ of \cref{def:box-families} built from the phase generators $\gen_L$, each of which is
a multiple of a rotation generator. \Cref{sec:dynamics-rotation} computes the rotation path, shows
that it is the only propagator of a constant rotation generator and bounds its distance from the
identity. \Cref{sec:dynamics-box} treats box families and gives a criterion for quasi-locality.
\Cref{sec:dynamics-preserving} converts the defect bound of \cref{cor:defect-continuity} into the
statement that rotation box interactions with small angles are A1-preserving, and
\cref{sec:dynamics-phase} defines the phase families. The proofs of the main theorems in
\cref{sec:assembly} verify the hypotheses of these results for the phase generators.

\subsection{The rotation path}\label{sec:dynamics-rotation}

\begin{definition}\label{def:rotation}
For vectors $u,v$ on a finite set the \emph{rotation generator} is the matrix
$\rotK uv=i\bigl(\ket v\langle u\rvert-\ket u\langle v\rvert\bigr)$, and for $\theta,s\in\R$ the
\emph{rotation path} is
\[
\rotU uv(\theta,s)=\one+\bigl(\cos(s\theta)-1\bigr)\rotK uv^2-i\sin(s\theta)\,\rotK uv.
\]
\end{definition}
% Lean: rotationGenerator, rotationPath (B0122/Analysis/RotationPath.lean)

We use the following facts, for vectors $u,v$ on a finite set $n$, $K=\rotK uv$ and
$\theta,s,t\in\R$.
\begin{enumerate}[label=(R\arabic*)]
\item $K$ is Hermitian, $Kw=i\bigl(\ip uw\,v-\ip vw\,u\bigr)$ for every vector $w$,
$\rotU uv(\theta,0)=\one$, and $t\mapsto\rotU uv(\theta,t)$ has at $s$ the derivative
$-\theta\sin(s\theta)\,K^2-i\theta\cos(s\theta)\,K$. For real $\theta$, $\theta K$ is Hermitian.
\item Let $\ip uu=\ip vv=1$ and $\ip uv=0$. Then $Ku=iv$, $Kv=-iu$, $K^2w=\ip uw\,u+\ip vw\,v$ for
every $w$, and $K(KK)=K$; thus $K$ acts on the span of $u$ and $v$ by the matrix
$\bigl(\begin{smallmatrix}0&-i\\i&0\end{smallmatrix}\bigr)$ in the basis $u,v$. Moreover
$\rotU uv(\theta,s)\,u=\cos(s\theta)\,u+\sin(s\theta)\,v$, and the derivative in (R1) equals
$-i(\theta K)\rotU uv(\theta,s)$.
\item Let $k\in\N$, let $\Lambda$ be a volume and let $G$ be a map from $\R$ to the matrices indexed
by $\Cfg k\Lambda$. If $G(s)=0$ for every $s$, then the constant map $\one$ is a propagator of $G$
and every propagator $U$ of $G$ satisfies $U(s)=\one$ for $s\in[0,1]$. If $u,v\in\Hil k\Lambda$
satisfy $\ip uu=\ip vv=1$ and $\ip uv=0$ and $G(s)=\theta K$ for every $s$, then
$\rotU uv(\theta,\cdot)$ is a propagator of $G$, and every propagator $U$ of $G$ satisfies
$U(s)=\rotU uv(\theta,s)$ for $s\in[0,1]$.
\item Let $\ip uu=\ip vv=1$ and $\ip uv=0$. Then $\rotU uv(\theta,t)$ is unitary, $\nrm K\le1$ for
the operator norm, and for every vector $w$
\[
\Re\bigl\langle(\rotU uv(\theta,t)-\one)w,(\rotU uv(\theta,t)-\one)w\bigr\rangle\le(t\theta)^2\Re\ip ww,
\]
and the same with $\rotU uv(\theta,t)^*$ in place of $\rotU uv(\theta,t)$; so the rotation path
moves every vector by at most $\abs{t\theta}$ times its norm. Finally, for a matrix $M$ indexed by
$\Cfg k\Lambda$ and $w\in\Hil k\Lambda$,
$\sum_c\abs{w(c)-(Mw)(c)}^2=\Re\ip{(M-\one)w}{(M-\one)w}$, and $\ip{Mw}{Mw}=1$ if $M^*M=\one$ and
$\ip ww=1$.
\end{enumerate}
% Lean: rotationGenerator, rotationPath, vecMulVec_mulVec_eq, matrix_eq_of_mulVec_eq, isHermitian_rotationGenerator, star_dotProduct_swap, rotationGenerator_mulVec, rotationGenerator_mulVec_left, rotationGenerator_mulVec_right, rotationGenerator_sq_mulVec, rotationGenerator_cube, rotationPath_mulVec_left, rotationPath_zero, hasDerivAt_rotationPath, rotationPath_derivative_eq, hasDerivWithinAt_rotationPath, lipschitzWith_mul_left, eqOn_of_hasDerivWithinAt_mul_left, eqOn_rotationPath, eqOn_one_of_hasDerivWithinAt_zero (B0122/Analysis/RotationPath.lean), eqOn_one_of_isPropagator, eqOn_rotationPath_of_isPropagator, isPropagator_one, isPropagator_rotationPath, sum_norm_sq_sub_mulVec, star_mulVec_dotProduct_self_of_unitary (B0122/Lattice/PathInteraction.lean), star_mulVec_dotProduct_mulVec, re_star_dotProduct_self_nonneg, re_star_dotProduct_mulVec_le, isHermitian_mul_self, mul_self_mul_self_of_cube, conjTranspose_rotationError, rotationError_conjTranspose_mul, rotationError_mul_conjTranspose, cos_sub_one_sq_add_sin_sq, cos_sub_one_sq_add_sin_sq_le, one_add_mul_one_add, unitary_one_add_rotationError, re_star_rotationError_le, re_star_conjTranspose_rotationError_le, norm_le_one_of_cube, rotationPath_eq_one_add, unitary_rotationPath, re_star_rotationPath_sub_le, re_star_conjTranspose_rotationPath_sub_le, norm_rotationGenerator_le (B0122/Analysis/RotationBounds.lean), isHermitian_real_smul_rotationGenerator (B0122/Lattice/PhaseFamilies.lean)

These facts are proved as follows. A matrix $\ket a\langle b\rvert$ satisfies
$(\ket a\langle b\rvert)w=\ip bw\,a$, $\cj{\ip xy}=\ip yx$, and two matrices that agree on every
standard basis vector are equal.

(R1) The conjugate transpose of $\ket v\langle u\rvert-\ket u\langle v\rvert$ is its negative and
$\cj i=-i$, so $K^*=K$, and $(\theta K)^*=\theta K$ for real $\theta$. The formula for $Kw$ is the
rule for $\ket a\langle b\rvert w$ applied to both terms. At $s=0$, $\cos0-1=0=\sin0$. The scalar
functions $t\mapsto\cos(t\theta)-1$ and $t\mapsto i\sin(t\theta)$ have at $s$ the derivatives
$-\theta\sin(s\theta)$ and $i\theta\cos(s\theta)$.

(R2) By (R1) and $\ip vu=0$, $Ku=iv$ and $Kv=-iu$, hence
$K^2w=i\bigl(\ip uw\,Kv-\ip vw\,Ku\bigr)=\ip uw\,u+\ip vw\,v$, and applying $K$ once more gives
$K(K^2w)=Kw$. Since $K^2u=u$ and $Ku=iv$,
$\rotU uv(\theta,s)\,u=u+(\cos(s\theta)-1)u+\sin(s\theta)v$. With $K^3=K$,
$\theta K\,\rotU uv(\theta,s)=\theta\cos(s\theta)\,K-i\theta\sin(s\theta)\,K^2$, and multiplying by
$-i$ gives the derivative of (R1).

(R3) For a matrix $A$ the map $X\mapsto AX$ is Lipschitz with constant $\nrm A$. If $V$ and $W$
take the value $\one$ at $0$ and have at every $s\in[0,1]$ the derivatives $AV(s)$ and $AW(s)$
within $[0,1]$, they are continuous on $[0,1]$ and have these right derivatives on $[0,1)$; the
uniqueness theorem for solutions of a differential equation with Lipschitz right-hand side
(Gr\"onwall's inequality, in the form of Mathlib) gives $V=W$ on $[0,1]$. By \cref{def:interaction},
a propagator $U$ of $G$ has $U(0)=\one$ and the derivative $-i\,G(s)U(s)$ within $[0,1]$ at every
$s\in[0,1]$. For $G=0$ apply this with $A=0$ and $W=\one$; for $G=\theta K$ apply it with
$A=-i\theta K$ and $W=\rotU uv(\theta,\cdot)$, which is a propagator by (R1) and (R2).

(R4) Put $c=\cos(t\theta)-1$, $s'=\sin(t\theta)$ and $E=cK^2-is'K$, so that
$\rotU uv(\theta,t)=\one+E$. Since $K$ is Hermitian with $K^3=K$, $K^2$ is Hermitian and idempotent,
$E^*=cK^2+is'K$, and $E^*E=EE^*=(c^2+s'^2)K^2=-2cK^2$, because $c^2+s'^2=2-2\cos(t\theta)$. Hence
$(\one+E)^*(\one+E)=\one+2cK^2+(c^2+s'^2)K^2=\one$, and likewise $(\one+E)(\one+E)^*=\one$. For a
vector $w$, $\Re\ip{Ew}{Ew}=(c^2+s'^2)\Re\ip w{K^2w}\le(t\theta)^2\Re\ip ww$, by
$\Re\ip w{K^2w}\le\Re\ip ww$ for the Hermitian idempotent $K^2$ and $2-2\cos x\le x^2$; the same
holds for $E^*$. The C$^*$-identity gives $\nrm{KK}^2=\nrm{KK}$ and $\nrm K^2=\nrm{KK}$, so
$\nrm K\le1$. The last two claims are $\Re\ip yy=\sum_c\abs{y(c)}^2$ for $y=Mw-w$ and
$\ip{Mw}{Mw}=\ip w{M^*Mw}$.

\subsection{Box families and quasi-locality}\label{sec:dynamics-box}

\begin{definition}\label{def:box-families}
Let $k\in\N$. For a map $v$ that assigns to every $L\in\N$ a vector $v_L\in\Hil k{\Lambda_L}$, the
\emph{box family} $\bfam(v)$ is the family with $\bfam(v)_\Lambda=v_L$ if $\Lambda=\Lambda_L$ for
some $L\in\N$, and $\bfam(v)_\Lambda=0$ if $\Lambda$ is not a box; this is well defined because
$L\mapsto\Lambda_L$ is injective (\cref{lem:box-families}). For a map $\gen$ that assigns to every $L$
a matrix $\gen_L$ indexed by $\Cfg k{\Lambda_L}$, the matrices $\bmat(\gen)_\Lambda$ are defined in
the same way, and the \emph{box interaction} $\bint(\gen)$ is the interaction with
$\bint(\gen)_\Lambda(s,Z)=\bmat(\gen)_\Lambda$ if $Z=\Lambda$ and $\bint(\gen)_\Lambda(s,Z)=0$ if
$Z\ne\Lambda$, for all $s\in\R$.
\end{definition}
% Lean: box_injective, boxFamily, boxFamily_box, boxMatrix, boxMatrix_box, boxMatrix_of_not_box, boxInteraction (B0122/Lattice/BoxFamily.lean)

The interaction of the proof is a box interaction: on the box $\Lambda_L$ it has the single term
$Z=\Lambda_L$, equal to $\gen_L$, and it vanishes on volumes that are not boxes.

\begin{lemma}\label{lem:box-families}
Let $k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $L,L'\in\N$ and every site of $\Lambda_L$ lies in $\Lambda_{L'}$, then $L\le L'$. The map
$L\mapsto\Lambda_L$ is injective.
\item For every map $v$ that assigns to every $L\in\N$ a vector $v_L\in\Hil k{\Lambda_L}$ and every
$L\in\N$, $\bfam(v)_{\Lambda_L}=v_L$. For every map $\gen$ that assigns to every $L$ a matrix
$\gen_L$ indexed by $\Cfg k{\Lambda_L}$, $\bmat(\gen)_{\Lambda_L}=\gen_L$ for every $L$,
$\bmat(\gen)_\Lambda=0$ for every volume $\Lambda$ that is not a box, and hence every volume
$\Lambda$ is a box or satisfies $\bmat(\gen)_\Lambda=0$.
\item For all volumes $\Lambda$ and finite $Z\subset\Z^2$, $\amp Z0=0$. Every matrix indexed by
$\Cfg k\Lambda$ is supported on $\Lambda$.
\item For every map $\gen$ as in (b), every volume $\Lambda$, every finite $D\subset\Z^2$ and every
$s\in\R$, the restricted generator of $\bint(\gen)$ is
\[
\rg\Lambda Ds=\begin{cases}\bmat(\gen)_\Lambda&\text{if }\Lambda\subseteq D,\\0&\text{otherwise.}\end{cases}
\]
\item For $L\in\N$ and $x,y\in\Lambda_L$, $1+\dist(x,y)\le1+200L$.
\item Let $\gen$ be as in (b). If $\gen_L$ is Hermitian for every $L$ and for every $n\in\N$ there
is $M\in\R$ with $(1+200L)^n\nrm{\gen_L}\le M$ for every $L\in\N$, then $\bint(\gen)$ is
quasi-local.
\end{enumerate}
\end{lemma}
% Lean: box_subset_le, box_injective, boxFamily, boxFamily_box, boxMatrix, boxMatrix_box, boxMatrix_of_not_box, boxMatrix_cases, boxInteraction, ampliation_zero, supportedOn_self, restrictedGenerator_boxInteraction, one_add_latticeDist_le, isQuasiLocal_boxInteraction (B0122/Lattice/BoxFamily.lean)

\begin{proof}
(a) If $L'<L$, the site $(100L',0)$ lies in $\Lambda_L$ and not in $\Lambda_{L'}$. Injectivity
follows by applying this in both directions.

(b) If $\Lambda=\Lambda_L$, the number $L'$ chosen in \cref{def:box-families} with
$\Lambda_{L'}=\Lambda_L$ equals $L$ by (a). If $\Lambda$ is not a box, $\bmat(\gen)_\Lambda=0$ by
definition.

(c) Every entry of $\amp Z0$ is an entry of the zero matrix. Since $\qon\Lambda$ is the set of all
qubits of $\Lambda$, restriction to $\qon\Lambda$ identifies the configurations on $\qon\Lambda$
with $\Cfg k\Lambda$, and any two configurations agree on the empty complement; transporting a
matrix $M$ indexed by $\Cfg k\Lambda$ through this identification gives $O'$ with
$\amp\Lambda{O'}=M$.

(d) The restricted generator is $\sum_{Z\subseteq D}\bint(\gen)_\Lambda(s,Z)$, and the only possibly
nonzero summand is the one with $Z=\Lambda$, which occurs exactly when $\Lambda\subseteq D$.

(e) The coordinates of $x$ and $y$ lie in $[0,100L)$, so $\abs{x_1-y_1}+\abs{x_2-y_2}\le200L$.

(f) We verify the three conditions of \cref{def:quasilocal}. (i) For $Z=\Lambda$ the term is
$\bmat(\gen)_\Lambda$, which by (b) is $\gen_L$ or $0$, hence Hermitian, and it is supported on
$\Lambda$ by (c). For $Z\ne\Lambda$ the term is $0=\amp Z0$. (ii) No term depends on $s$. (iii) Let
$p>2$, $n=\ceil p\in\N$, and let $M$ be the number of the hypothesis for this $n$. Let $\Lambda$ be
a volume, $\sigma$ a map from the finite subsets of $\Z^2$ to $[0,1]$, and $x,y\in\Lambda$. Among
the sets $Z\subseteq\Lambda$ with $x,y\in Z$ only $Z=\Lambda$ gives a nonzero term, so the sum in
\cref{def:quasilocal}(iii) equals $\nrm{\bmat(\gen)_\Lambda}$. It is $0$ if $\Lambda$ is not a box,
and if $\Lambda=\Lambda_L$, then $(1+\dist(x,y))^p\le(1+\dist(x,y))^n\le(1+200L)^n$ by (e), so the
sum times $(1+\dist(x,y))^p$ is at most $M$. Thus $\max(M,0)$ is a bound.
\end{proof}

\subsection{Perturbation of the A1 defect and A1-preservation}\label{sec:dynamics-preserving}

The next proposition compares the A1 defects of two unit vectors on a box whose distance is
exponentially small in the side length. The bound of \cref{cor:defect-continuity} grows only
polynomially with the volume, so it is exponentially small in $L$; when $C$ and
$\Lambda_L\setminus(B\cup C\cup D)$ are nonempty, every admissible $\ell$ is at most $200L$, so
smallness in $L$ is smallness in $\ell$.

\begin{proposition}\label{prop:defect-perturbation}
Let $k\in\N$ and $r\in\R$ with $0<r<1$. There are real numbers $c_0>0$ and $C_1\ge0$ such that for
every $L\in\N$, all $\psi,\varphi\in\Hil k{\Lambda_L}$ with $\ip\psi\psi=\ip\varphi\varphi=1$,
every real $t\ge0$ with
\[
\sum_c\abs{\psi(c)-\varphi(c)}^2\le t^2,\qquad t^2\le4Lr^L,\qquad2t\le e^{-1},
\]
all finite $B,C,D\subset\Z^2$ with $C\subseteq\Lambda_L$ and $B\cap C=B\cap D=C\cap D=\emptyset$, and
every real $\ell$ with $\ell\le\dist(x,y)$ for all $x\in C$ and $y\in\Lambda_L\setminus(B\cup C\cup D)$,
\[
\dfct\varphi{B,C,D}\le\dfct\psi{B,C,D}+C_1e^{-c_0\ell}.
\]
\end{proposition}
% Lean: card_box, negMulLog_le_two_sqrt, entropyBound_le, sqrt_le_of_sq_le_pow, exists_defect_perturbation (B0122/Lattice/DefectPerturbation.lean)

\begin{proof}
Put $\rho=\sqrt{\sqrt r}$, so that $0<\rho<1$, $\rho^4=r$ and $\log\sqrt\rho<0$. By the tail bounds
of \cref{sec:concentration-tools} there is $C_0\ge0$ with $L^3\rho^L\le C_0(\sqrt\rho)^L$ for every
$L\in\N$. We take
\[
c_0=-\frac{\log\sqrt\rho}{200}=-\frac{\log r}{1600}>0,\qquad C_1=8\,(10000k+5)\,C_0\ge0.
\]
Let $L,\psi,\varphi,t,B,C,D,\ell$ be as in the statement. If $C=\emptyset$, or if
$\Lambda_L\setminus(B\cup C\cup D)=\emptyset$, then $\dfct\varphi{B,C,D}=0$ and
$\dfct\psi{B,C,D}\ge0$ (\cref{sec:entropy-sign}), which gives the claim. Otherwise choose $x\in C$
and $y\in\Lambda_L\setminus(B\cup C\cup D)$. Then $\ell\le\dist(x,y)\le200L$ by
\cref{lem:box-families}(e), and $L\ge1$ because $\Lambda_0$ is empty.

From $\sum_c\abs{\psi(c)-\varphi(c)}^2\le t^2$ we get $2\nrm{\psi-\varphi}\le2t\le e^{-1}$, so
\cref{cor:defect-continuity}(b) with $s=2t$ gives
$\abs{\dfct\psi{B,C,D}-\dfct\varphi{B,C,D}}\le4\,\eb k(\card{\Lambda_L},2t)$. We bound the
right-hand side by four facts. First, $\card{\Lambda_L}=10000L^2$. Second, $\nml(s)\le2\sqrt s$ for
$s\ge0$: for $s>0$, $\log y\le y-1$ at $y=s^{-1/2}$ gives $-\frac12\log s\le s^{-1/2}-1$, and
multiplying by $s$ gives $\frac12\nml(s)\le\sqrt s$. Third, $\eb k(n,s)\le(kn+5)\sqrt s$ for $n\in\N$
and $0\le s\le1$: there $s\le\sqrt s$, so the numerator of $\eb k(n,s)$ is at most
$\sqrt s\,kn\log2+3\sqrt s$, and $3\le5\log2$. Fourth, if $s\ge0$, $L\ge1$, $\rho'\ge0$ and
$s^2\le16L\rho'^4$, then $\sqrt s\le2L\rho'$, because $16L\rho'^4\le16L^4\rho'^4=\bigl((2L\rho')^2\bigr)^2$.

Now $0\le2t\le1$ and the third fact give $\eb k(\card{\Lambda_L},2t)\le(10000kL^2+5)\sqrt{2t}$, and
$(2t)^2\le16Lr^L=16L(\rho^L)^4$ and the fourth fact give $\sqrt{2t}\le2L\rho^L$. Since
$(10000kL^2+5)L\le(10000k+5)L^3$,
\[
4\,\eb k(\card{\Lambda_L},2t)\le8(10000k+5)L^3\rho^L\le8(10000k+5)C_0(\sqrt\rho)^L.
\]
Finally $\ell\le200L$ and $\log\sqrt\rho<0$ give
$(\sqrt\rho)^L=e^{L\log\sqrt\rho}\le e^{(\ell/200)\log\sqrt\rho}=e^{-c_0\ell}$.
\end{proof}

\begin{proposition}\label{prop:a1-preserving}
Let $k\in\N$ and let $I$ be a set of volumes.
\begin{enumerate}[label=(\alph*)]
\item If $\psi$ is uniformly A1-admissible on $I$ and $\varphi$ is a family with
$\varphi_\Lambda=\psi_\Lambda$ for every $\Lambda\in I$, then $\varphi$ is uniformly
A1-admissible on $I$.
\item Let $\psi$ be uniformly A1-admissible on $I$ and let $\varphi$ be a family with
$\ip{\varphi_\Lambda}{\varphi_\Lambda}=1$ for every $\Lambda\in I$. Suppose that there are real
numbers $c_0>0$ and $C_1\ge0$ such that for every $\Lambda\in I$, all finite $B,C,D\subset\Z^2$ with
$C\subseteq\Lambda$ and $B\cap C=B\cap D=C\cap D=\emptyset$, and every real $\ell$ with
$\ell\le\dist(x,y)$ for all $x\in C$ and $y\in\Lambda\setminus(B\cup C\cup D)$,
\[
\dfct{\varphi_\Lambda}{B,C,D}\le\dfct{\psi_\Lambda}{B,C,D}+C_1e^{-c_0\ell}.
\]
Then $\varphi$ is uniformly A1-admissible on $I$.
\end{enumerate}
Let $\gen$ be a map that assigns to every $L\in\N$ a matrix $\gen_L$ indexed by
$\Cfg k{\Lambda_L}$, and let $\theta\colon\N\to\R$. Call $\gen$ a \emph{rotation family with
angles $\theta$} if for every $L\in\N$ either $\gen_L=0$ or there are $u,v\in\Hil k{\Lambda_L}$
with $\ip uu=\ip vv=1$, $\ip uv=0$ and $\gen_L=\theta_L\rotK uv$, and let $\gen$ be one.
\begin{enumerate}[label=(\alph*),resume]
\item Let $\Lambda$ be a volume, let $D\subset\Z^2$ be finite, let $V$ be a propagator of
$s\mapsto\rg\Lambda Ds$ for the interaction $\bint(\gen)$, and let $t\in[0,1]$. Then $V(t)=\one$,
or there are $L\in\N$ with $\Lambda_L=\Lambda$ and $u,v\in\Hil k{\Lambda_L}$ with
$\ip uu=\ip vv=1$, $\ip uv=0$ and $V(t)=\rotU uv(\theta_L,t)$.
\item Let $r\in\R$ with $0<r<1$, and suppose that for every $L\in\N$
\[
\theta_L\ge0,\qquad\theta_L^2\le4Lr^L,\qquad2\theta_L\le e^{-1}.
\]
Then $\bint(\gen)$ is A1-preserving.
\item For every volume $\Lambda$, the map $s\mapsto\rg\Lambda\Lambda s$ of $\bint(\gen)$ has a
propagator.
\end{enumerate}
\end{proposition}
% Lean: IsRotationFamily, uniformlyA1Admissible_congr, uniformlyA1Admissible_of_close, propagator_cases, isA1Preserving_boxInteraction, exists_isPropagator_boxInteraction (B0122/Lattice/PathInteraction.lean)

\begin{proof}
(a) The conditions of \cref{def:admissible} involve the family only through its vectors on $I$.

(b) Let $c>0$ and $p$ be the constants of $\psi$ in \cref{def:admissible}; we show that $\varphi$
satisfies \cref{def:admissible} with $\min(c,c_0)$ and the polynomial $p+C_1$. Let $\Lambda\in I$,
let $B,C,D\subseteq\Lambda$ be pairwise disjoint and let $\ell\ge0$ satisfy the distance condition.
Both defects are nonnegative (\cref{sec:entropy-sign}), so the bound
$\dfct{\psi_\Lambda}{B,C,D}\le p(\card C)e^{-c\ell}$ forces $p(\card C)\ge0$, and as $\ell\ge0$,
\[
\dfct{\varphi_\Lambda}{B,C,D}\le p(\card C)e^{-c\ell}+C_1e^{-c_0\ell}
\le\bigl(p(\card C)+C_1\bigr)e^{-\min(c,c_0)\ell}.
\]

(c) By \cref{lem:box-families}(d), the generator is $\bmat(\gen)_\Lambda$ for every $s$ if
$\Lambda\subseteq D$, and $0$ otherwise. If it is $0$, which by \cref{lem:box-families}(b) is the
case also when $\Lambda$ is not a box or $\Lambda=\Lambda_L$ with $\gen_L=0$, then $V(t)=\one$ by
(R3) of \cref{sec:dynamics-rotation}. Otherwise $\Lambda=\Lambda_L$ and the generator is constantly
$\gen_L=\theta_L\rotK uv$ for an orthonormal pair $u,v$, and $V(t)=\rotU uv(\theta_L,t)$ by (R3).

(d) Let $\psi$ be uniformly A1-admissible on a set $I'$ of volumes, $D$ a map with
$D(\Lambda)\subseteq\Lambda$, $V$ a map that assigns to every volume $\Lambda$ a propagator
$V_\Lambda$ of $s\mapsto\rg\Lambda{D(\Lambda)}s$, and $t\in[0,1]$. Let $c_0$ and $C_1$ be the
constants of \cref{prop:defect-perturbation} for $k$ and $r$. Let $\Lambda\in I'$ and let $M$ be
$V_\Lambda(t)$ or $V_\Lambda(t)^*$. By (c), either $M=\one$, or $\Lambda=\Lambda_L$ and, by (R4) and
$0\le t\theta_L\le\theta_L$, $M^*M=\one$ and $\Re\ip{(M-\one)w}{(M-\one)w}\le\theta_L^2\Re\ip ww$ for
every $w$. Here $\ip{\psi_\Lambda}{\psi_\Lambda}=1$ because $\psi$ is admissible on $I'$. In the
first case $M\psi_\Lambda=\psi_\Lambda$, and the inequality below holds because
$C_1e^{-c_0\ell}\ge0$. In the second, (R4) gives
$\ip{M\psi_\Lambda}{M\psi_\Lambda}=1$ and
$\sum_c\abs{\psi_\Lambda(c)-(M\psi_\Lambda)(c)}^2\le\theta_L^2$, and
\cref{prop:defect-perturbation} with $\varphi=M\psi_\Lambda$ and $t=\theta_L$, whose three conditions
on $t$ are the hypotheses on $\theta_L$, gives
$\dfct{M\psi_\Lambda}{B,C,D'}\le\dfct{\psi_\Lambda}{B,C,D'}+C_1e^{-c_0\ell}$ for all $B,C,D'$ and
$\ell$ as in (b). By (b), $\Lambda\mapsto V_\Lambda(t)\psi_\Lambda$ and
$\Lambda\mapsto V_\Lambda(t)^*\psi_\Lambda$ are uniformly A1-admissible on $I'$.

(e) By \cref{lem:box-families}(d), $\rg\Lambda\Lambda s=\bmat(\gen)_\Lambda$ for every $s$; it is
$0$ or $\theta_L\rotK uv$ with $u,v$ orthonormal, and (R3) gives a propagator in both cases.
\end{proof}

\subsection{The phase families}\label{sec:dynamics-phase}

\begin{definition}\label{def:phase-families}
Let $N,L_0\in\N$, $\kappa,\eta\in\R$, $s\colon\R^2\to\R$ and $\sigma\colon\R^2\to\{+,-\}$, and
write $T_L=T_{L,N}(\kappa,G_{\eta,L},s,\sigma)$ and $Q_L=\btot{\kappa,L}(G_{\eta,L})$ for $L\in\N$.
The \emph{tail direction} is $v_L=Q_L^{-1/2}\,T_L$, read as $\bigl(\sqrt{Q_L}\bigr)^{-1}T_L$, so
that $v_L=0$ if $Q_L=0$. The \emph{rotation angle} is $\rang_L=\arcsin\sqrt{Q_L}$ if $L\ge L_0$
and $\rang_L=0$ if $L<L_0$, with the arcsine of \cref{sec:conventions}. The \emph{phase vector} is
$\Psi_L=\Psi_{L,N}(\kappa,G_{\eta,L},s,\sigma)$ if $L\ge L_0$ and $\Psi_L=R_{L,N}$ if $L<L_0$, and
the \emph{phase generator} is $\gen_L=\rang_L\,\rotK{R_{L,N}}{v_L}$.
\end{definition}
% Lean: tailDirection, rotationAngle, phaseVector, phaseGenerator (B0122/Lattice/PhaseFamilies.lean), Real.arcsin_of_one_le (Mathlib/Analysis/SpecialFunctions/Trigonometric/Inverse.lean)

\subsection{Proofs of the main theorems}\label{sec:assembly}

We prove \cref{thm:general} from the results of \cref{sec:concentration,sec:lattice,sec:dynamics}
and deduce \cref{thm:main,cor:integer} from it.

\begin{proof}[Proof of \cref{thm:general}]
Let $\eta>0$, let $N\in\N$ with $N\ge1$ and $\pi<N\arg\Zom(a,b)$ for all $a,b\ge\eta$, and let
$f\colon\R\times\R\to\C$ be continuous on $[\eta,\infty)^2$ with $\abs{f(x)}=1$ for
$x\in[\eta,\infty)^2$. Write $I=\{\Lambda_{L+1}:L\in\N\}$ and $k=2N$.

We first choose the data. Put $\kappa=2\eta/(1+2\eta)$; then $0<\kappa<1$, and
$\kappa\le(x_1+x_2)/(1+x_1+x_2)$ for all $x_1,x_2\ge\eta$, since $x_1+x_2\ge2\eta$ gives
$2\eta(1+x_1+x_2)\le(x_1+x_2)(1+2\eta)$. Put $r=2^{-\kappa/10}\in(0,1)$. By
\cref{prop:marker-sweep}(f) there are $s\colon\R^2\to\R$ and $\sigma\colon\R^2\to\{+,-\}$ with
$s(g)\in[0,1]$ and $\phase\bigl(\Mk(g_1,g_2,s(g),\sigma(g))^N\bigr)=f(g)$ for every
$g\in[\eta,\infty)^2$. By the tail bounds of \cref{sec:concentration-tools} there is $L_1$ with
$Lr^L\le1/4096$ for every $L\ge L_1$; put $L_0=\max(L_1,1)$. By the grid bounds after
\cref{def:grid}, $G_{\eta,L}\subset[\eta,\infty)^2$ and $\card{G_{\eta,L}}\le L$; hence $s(g)\in[0,1]$
and $g_1,g_2\ge\eta>0$ for every $L$ and every $g\in G_{\eta,L}$. Let $Q_L$, $T_L$, $v_L$,
$\rang_L$, $\Psi_L$ and $\gen_L$ be the objects of \cref{def:phase-families} for
$N,L_0,\kappa,\eta,s,\sigma$, and put
\[
R=\bfam(L\mapsto R_{L,N}),\qquad\Psi=\bfam(L\mapsto\Psi_L),\qquad\Phi=\bint(\gen),
\]
with $k$ qubits per site. We verify seven properties of these objects.

(a) For every $L$, $Q_L\le\card{G_{\eta,L}}\,2^{-\kappa L/10}\le Lr^L$, since every summand of $Q_L$
is at most $2^{-\kappa L/10}$ by \cref{lem:exponent}(b); in particular $Q_L\le1/4096$ for $L\ge L_0$.
If $Q_L=0$, then $T_L=0$: by \cref{prop:closed-form}(i), $Q_L$ is the sum of the positive weights
$\wt_{\kappa,L}(g_j)$, $j<\card{G_{\eta,L}}$, so there is no such $j$ and $T_L$ is the empty sum.

(b) For every $L$, $\rang_L\ge0$, $\rang_L^2\le4Lr^L$ and $2\rang_L\le e^{-1}$. For $L<L_0$,
$\rang_L=0$. For $L\ge L_0$, (a) gives $0\le\sqrt{Q_L}\le1/64$, so $\rang_L=\arcsin\sqrt{Q_L}$ lies in
$[0,\pi/2]$ and $\sin\rang_L=\sqrt{Q_L}$; Jordan's inequality $\frac2\pi\rang_L\le\sin\rang_L$ and
$\pi\le4$ give $\rang_L\le2\sqrt{Q_L}$, hence $\rang_L^2\le4Q_L\le4Lr^L$ and
$2\rang_L\le4\sqrt{Q_L}\le1/16<e^{-1}$.

(c) If $Q_L>0$, then $\ip{v_L}{v_L}=1$ and $\ip{R_{L,N}}{v_L}=0$, because $\ip{T_L}{T_L}=Q_L$ and
$\ip{R_{L,N}}{T_L}=0$ by \cref{prop:closed-form}(k), which applies since $N\ge1$,
$\card{G_{\eta,L}}\le L$ and $s(g)\in[0,1]$ on $G_{\eta,L}$. Hence $\gen$ is a rotation family with
angles $\rang$ (\cref{prop:a1-preserving}): if $\rang_L\ne0$, then $L\ge L_0$ and $Q_L>0$, since
$\arcsin0=0$, and $\gen_L=\rang_L\rotK{R_{L,N}}{v_L}$ with $\ip{R_{L,N}}{R_{L,N}}=1$
(\cref{prop:closed-form}(h)); if $\rang_L=0$, then $\gen_L=0$.

(d) For every $L$ and every propagator $U$ of $s'\mapsto\rg{\Lambda_L}{\Lambda_L}{s'}$,
$U(1)R_{L,N}=\Psi_L$. By \cref{lem:box-families}(b) and (d) the generator is constantly $\gen_L$. If
$L<L_0$, or $L\ge L_0$ and $Q_L=0$, then $\gen_L=0$, $U(1)=\one$ by (R3) of
\cref{sec:dynamics-rotation}, and $\Psi_L=R_{L,N}$, by definition or by $T_L=0$ in (a). If $L\ge L_0$
and $Q_L>0$, then (c) and (R3) give $U(1)=\rotU{R_{L,N}}{v_L}(\rang_L,1)$, and (R2) gives
$U(1)R_{L,N}=\cos\rang_L\,R_{L,N}+\sin\rang_L\,v_L$. Since $0<\sqrt{Q_L}\le1$,
$\sin\rang_L=\sqrt{Q_L}$ and $\cos\rang_L=\sqrt{1-Q_L}$, and $\sqrt{Q_L}\,v_L=T_L$; hence
$U(1)R_{L,N}=\sqrt{1-Q_L}\,R_{L,N}+T_L=\Psi_L$.

(e) $R$ is uniformly A1-admissible on $I$, with $c_0=1$ and the polynomial $p(X)=4e^2X$. Indeed,
$R_{\Lambda_{L+1}}=R_{L+1,N}$ by \cref{lem:box-families}(b) and has norm $1$ by
\cref{prop:closed-form}(h); for pairwise disjoint $B,C,D\subseteq\Lambda_{L+1}$ and $\ell\ge0$ with
the distance condition of \cref{def:admissible}, the defect is nonnegative (\cref{sec:entropy-sign})
and at most $4e^2\card C\,e^{-\ell}$ by \cref{prop:reference-defect}(e) with $c=1$.

(f) $\Phi$ is quasi-local. We apply \cref{lem:box-families}(f). Each $\gen_L$ is $0$ or
$\rang_L\rotK uv$ with $u,v$ orthonormal, hence Hermitian by (R1), and
$\nrm{\gen_L}\le\rang_L$ because $\rang_L\ge0$ and $\nrm{\rotK uv}\le1$ by (R4). So for $n\in\N$ and
$M$ as in (g) below, $(1+200L)^n\nrm{\gen_L}\le\max(M,0)$ for every $L$.

(g) For every $n\in\N$ there is $M\in\R$ with $(1+200L)^n\rang_L\le M$ for every $L$. By the tail
bounds there is $C\ge0$ with $L^{n+1}(\sqrt r)^L\le C$ for every $L$; put $M=2\cdot201^nC$. By (b),
$\rang_L^2\le4Lr^L\le\bigl(2L(\sqrt r)^L\bigr)^2$, so $\rang_L\le2L(\sqrt r)^L$, and
$(1+200L)^nL\le201^nL^{n+1}$ (both sides vanish for $L=0$, and $1+200L\le201L$ for $L\ge1$); hence
$(1+200L)^n\rang_L\le2\cdot201^nL^{n+1}(\sqrt r)^L\le M$.

Conclusion (1). By (b), (c) and \cref{prop:a1-preserving}(d), $\Phi$ is A1-preserving, and by
\cref{prop:a1-preserving}(e) we may choose, for every volume $\Lambda$, a propagator $U_\Lambda$ of
$s'\mapsto\rg\Lambda\Lambda{s'}$. A1-preservation, applied to $R$ (admissible by (e)), to
$D(\Lambda)=\Lambda$, to these propagators and to $s'=1$, shows that
$\Lambda\mapsto U_\Lambda(1)R_\Lambda$ is uniformly A1-admissible on $I$. By
\cref{lem:box-families}(b) and step (d), $U_{\Lambda_{L+1}}(1)R_{\Lambda_{L+1}}=\Psi_{L+1}=\Psi_{\Lambda_{L+1}}$,
so $\Psi$ is uniformly A1-admissible on $I$ by \cref{prop:a1-preserving}(a). The interaction $\Phi$
is quasi-local by (f), and for every family $U'$ of propagators of
$s'\mapsto\rg\Lambda\Lambda{s'}$ and every $\Lambda\in I$, (d) gives $U'_\Lambda(1)R_\Lambda=\Psi_\Lambda$,
so the two rank-one matrices of \cref{def:samephase} coincide. Hence $R$ and $\Psi$ are in the same
phase on $I$.

Conclusion (2). For $L\ge1$ and $a,b>0$, $R_{\Lambda_L}=R_{L,N}$, and
$\rz ab(R_{L,N};A_L,B_L,C_L)$ is real and positive by \cref{prop:closed-form}(d), since $N\ge1$.

Conclusion (3). Let $K\subseteq[\eta,\infty)^2$ be compact and $\varepsilon>0$. The grids
$G_{\eta,L}$ satisfy (P1) and (P2) of \cref{prop:uniform}(a) by the grid bounds after
\cref{def:grid}, and $s$, $\sigma$ and $f$ satisfy the remaining hypotheses of
\cref{prop:uniform}(c). Hence \cref{prop:uniform}(c) gives $L_2$ such that for all $L\ge L_2$ and
$x\in K$, with $W(g,x)=\Mk(x_1,x_2,s(g),\sigma(g))^N$,
\[
\bsum_{\kappa,L}(G_{\eta,L},W)(x)\ne0,\qquad
\bigl\lvert\phase\bigl(\bsum_{\kappa,L}(G_{\eta,L},W)(x)\bigr)-f(x)\bigr\rvert\le\varepsilon.
\]
Let $L\ge\max(L_2,L_0)$ and $x\in K$. Then $\Psi_{\Lambda_L}=\Psi_L=\Psi_{L,N}(\kappa,G_{\eta,L},s,\sigma)$
and $x_1,x_2>0$, and \cref{prop:closed-form}(b), whose hypotheses $N\ge1$, $L\ge1$,
$\card{G_{\eta,L}}\le L$, $Q_L\le1$, $0\le\kappa\le1$, $g_1,g_2\ge0$ and $s(g)\in[0,1]$ on
$G_{\eta,L}$ hold, gives $\rz{x_1}{x_2}(\Psi_L;A_L,B_L,C_L)=\bsum_{\kappa,L}(G_{\eta,L},W)(x)$.

Conclusion (4). Let $L\ge1$ and $a,b>0$. If $L\ge L_0$, then $Q_L\le1/4096<1$, and
\cref{prop:closed-form}(c) shows that $\rz ab(\Psi_L;A_L\cup\{P_L\},B_L,C_L)$ is real and
positive. If $L<L_0$, then $\Psi_{\Lambda_L}=R_{L,N}$, and \cref{prop:closed-form}(d) gives the
same.

We record what the proof constructs, since \cref{sec:consequences} uses these families: for $\eta$,
$N$ and $f$ as in \cref{thm:general} there are $L_0\in\N$, $s$ and $\sigma$ with $L_0\ge1$,
$Lr^L\le1/4096$ for every $L\ge L_0$ and $s(g)\in[0,1]$ for every $L$ and every $g\in G_{\eta,L}$,
such that $R=\bfam(L\mapsto R_{L,N})$ and $\Psi=\bfam(L\mapsto\Psi_L)$, with $\Psi_L$ the phase
vector of \cref{def:phase-families} for $N,L_0,\kappa,\eta,s,\sigma$, satisfy conclusions (1) to
(4).
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{prop:argument-bound}(b), $\swr(1)=1/2$, so $r_1=1/4$ and
$\theta_1^2=\frac{3/64}{13/16}=\frac3{52}$. Since $(3.15/14)^2=0.050625<3/52<9.8596/169=(3.14/13)^2$
and $3.14<\pi<3.15$, we get $13\theta_1<\pi<14\theta_1$, so $\fl{\pi/\theta_1}=13$ and
$k(1)=2(13+1)=28$.

Let $\eta>0$ and let $f$ be as in the statement. By \cref{prop:argument-bound}(c), $\swr(\eta)>0$,
so $r_\eta>0$; since $1-r_\eta+r_\eta^2=(r_\eta-\frac12)^2+\frac34>0$, $\theta_\eta>0$. Put
$N=\fl{\pi/\theta_\eta}+1\ge1$; then $\pi<N\theta_\eta$, and for $a,b\ge\eta$,
\cref{prop:argument-bound}(a) gives $\theta_\eta\le\arg\Zom(a,b)$, hence $\pi<N\arg\Zom(a,b)$. Since
$k(\eta)=2N$, \cref{thm:general} for $\eta$, $N$ and $f$ gives the families $R$ and $\Psi$.
\end{proof}

\begin{proof}[Proof of \cref{cor:integer}]
Let $g\colon\N\times\N\to\C$ satisfy $\abs{g(x)}=1$ for every $x$. With the discrete topology on
$\N\times\N$, the inclusion into $\R\times\R$ is a closed embedding and $p\mapsto\arg g(p)$ is
continuous, so the Tietze extension theorem (in the form of Mathlib, with values in $\R$) gives a
continuous $F\colon\R\times\R\to\R$ with $F(a,b)=\arg g(a,b)$ for $a,b\in\N$. Then
$f=\exp(iF)$ is continuous with $\abs f=1$, and $f(a,b)=\abs{g(a,b)}e^{i\arg g(a,b)}=g(a,b)$. By
\cref{prop:argument-bound}(a) with $\eta=1$ and the computation in the proof of \cref{thm:main},
$\arg\Zom(a,b)\ge\theta_1>3.15/14>\pi/14$ for all $a,b\ge1$. Hence \cref{thm:general} applies with
$\eta=1$, $N=14$ and $f$, and gives families $R$ and $\Psi$ with $28$ qubits per site that are in
the same phase on $I$ and satisfy (2) to (4) of \cref{thm:main}.

Let $\alpha,\beta\in\N$ with $\alpha,\beta\ge1$ and let $\varepsilon>0$. The set
$\{(\alpha,\beta)\}$ is compact and contained in $[1,\infty)^2$, so (3) gives $L_0$ with
$\bigl\lvert\phase\bigl(\rz\alpha\beta(\Psi_{\Lambda_L};A_L,B_L,C_L)\bigr)-g(\alpha,\beta)\bigr\rvert
\le\varepsilon$ for every $L\ge L_0$, since $f(\alpha,\beta)=g(\alpha,\beta)$. This is
conclusion (1). Conclusion (2) is (2) and (4) of \cref{thm:main} at the real numbers
$\alpha,\beta>0$.
\end{proof}

\section{Quantitative consequences}\label{sec:consequences}

This section proves further properties of the families of \cref{thm:general,thm:main}. Throughout,
for $\eta>0$ we write $\kappa=2\eta/(1+2\eta)$, $r=2^{-\kappa/10}$ and $N_\eta=\fl{\pi/\theta_\eta}+1$,
so that $k(\eta)=2N_\eta$ (\cref{thm:main}); by the proof of \cref{thm:main}, $N_\eta\ge1$ and
$\pi<N_\eta\arg\Zom(a,b)$ for all $a,b\ge\eta$. For $\eta$, $N$ and $f$ as in \cref{thm:general}, the
proof of \cref{thm:general} in \cref{sec:assembly} gives $L_0$, $s$, $\sigma$ and families
$R=\bfam(L\mapsto R_{L,N})$ and $\Psi=\bfam(L\mapsto\Psi_L)$ with the properties recorded at its end.
These are the families of the corollaries below, with $N=N_\eta$ for \cref{thm:main}.

\begin{corollary}\label{cor:close}
Let $\eta$, $N$ and $f$ be as in \cref{thm:general}. Then there are families $R$ and $\Psi$ with
$2N$ qubits per site that satisfy conclusions (1) to (4) of \cref{thm:main}, with $2N$ in place of
$k(\eta)$, and
\[
\nrm{\Psi_{\Lambda_L}-R_{\Lambda_L}}^2=\sum_c\abs{\Psi_{\Lambda_L}(c)-R_{\Lambda_L}(c)}^2
\le2L\,2^{-\kappa L/10}\qquad\text{for every }L\in\N.
\]
\end{corollary}
% Lean: cor_distance_to_reference_general, distance_family (P0040/Joint.lean), two_rpow_neg_eq_pow (P0040/Corollaries.lean), explicit_families (P0040/Families.lean), sum_norm_sq_superposedVector_sub_eq, cor_distance_exact (P0040/Rotation.lean), superposedVector_sub_referenceVector, sum_norm_sq_superposedVector_sub_le (B0122/Lattice/Perturbation.lean), card_gridFamily_le, branchTotal_le_pow (B0122/Lattice/PhaseFamilies.lean)

\begin{proof}
Take the families recorded in the proof of \cref{thm:general} and let $L\in\N$. By
\cref{lem:box-families}(b), $R_{\Lambda_L}=R_{L,N}$ and $\Psi_{\Lambda_L}=\Psi_L$, and
$2^{-\kappa L/10}=r^L$. If $L<L_0$, then $\Psi_L=R_{L,N}$ and the sum is $0$. Let $L\ge L_0$. Then
$\Psi_L=\Psi_{L,N}(\kappa,G_{\eta,L},s,\sigma)$, and $Q=\btot{\kappa,L}(G_{\eta,L})$ satisfies
$0\le Q\le Lr^L\le1/4096$ by \cref{prop:closed-form}(i) and step (a) of the proof in
\cref{sec:assembly}. By the definition of $\Psi_{L,N}$ in \cref{sec:lattice-vectors},
$\Psi_L-R_{L,N}=(\sqrt{1-Q}-1)R_{L,N}+T_{L,N}$, and $\ip{R_{L,N}}{R_{L,N}}=1$,
$\ip{R_{L,N}}{T_{L,N}}=0$ and $\ip{T_{L,N}}{T_{L,N}}=Q$ by \cref{prop:closed-form}(h) and~(k). Hence
$\nrm{\Psi_L-R_{L,N}}^2=(\sqrt{1-Q}-1)^2+Q=2\bigl(1-\sqrt{1-Q}\bigr)$. With $u=\sqrt{1-Q}\in[0,1]$,
$u^2\le u$ gives $(u-1)^2\le1-u^2=Q$, so $\nrm{\Psi_L-R_{L,N}}^2\le2Q\le2Lr^L$.
\end{proof}

\begin{corollary}\label{cor:small-overlap}
Let $\eta$, $N$ and $f$ be as in \cref{thm:general}. Then there are families $R$ and $\Psi$ with
$2N$ qubits per site that satisfy conclusions (1) to (4) of \cref{thm:main}, with $2N$ in place of
$k(\eta)$, and
\[
\abs{\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)}\le(1+L)\,2^{-\kappa L(1+a+b)/10}
\]
for every $L\ge1$ and all real $a,b\ge\eta$.
\end{corollary}
% Lean: cor_overlap_small_general, overlap_family (P0040/Joint.lean), two_rpow_le_of_kappa, norm_branchSum_le, kappa_mul_le (P0040/Overlap.lean), explicit_families (P0040/Families.lean), projective_sum_ge (B0122/Lattice/MainTheorem.lean)

\begin{proof}
Take the families recorded in the proof of \cref{thm:general}. Let $L\ge1$
and $a,b\ge\eta$; then $a,b>0$, and $\kappa(1+a+b)\le a+b$ since $a+b\ge2\eta$ gives
$2\eta(1+a+b)\le(a+b)(1+2\eta)$. Put $E=2^{-\kappa L(1+a+b)/10}$; then $2^{-(a+b)L}\le E$, because
$\kappa L(1+a+b)/10\le(a+b)L$.

If $L<L_0$, then $\Psi_{\Lambda_L}=R_{L,N}$, and by \cref{def:extension} and
\cref{prop:closed-form}(f) the overlap is $\bigl((\frac12)^a(\frac12)^b\bigr)^L=2^{-(a+b)L}\le E$.

Let $L\ge L_0$, and write $G=G_{\eta,L}$ and $Q=\btot{\kappa,L}(G)$. As in the proof of
\cref{cor:close}, $0\le Q\le1$, and $g_1,g_2\ge\eta>0$ for $g\in G$ by the grid bounds after
\cref{def:grid}. Hence \cref{prop:closed-form}(b) gives
$\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)=\bsum_{\kappa,L}(G,W)(a,b)$ with
$W(g,x)=\Mk(x_1,x_2,s(g),\sigma(g))^N$. The reference term
$\rco{\kappa,L}(G,(a,b))=(1-Q)^{1+a+b}2^{-(a+b)L}$ lies in $[0,E]$. For $g\in G$,
\cref{lem:exponent}(b) and~(c) give $\bco{\kappa,L}(g,(a,b))=2^{-E_g}$ with
$E_g\ge L(1+a+b)\wex\kappa(g)\ge\kappa L(1+a+b)/10$, since the floors are nonnegative; so
$0\le\bco{\kappa,L}(g,(a,b))\le E$. Moreover $\abs{W(g,(a,b))}\le1$ by \cref{lem:marked-overlap}(d).
As $\card G\le L$, $\abs{\bsum_{\kappa,L}(G,W)(a,b)}\le E+LE$.
\end{proof}

\begin{corollary}\label{cor:rate}
Let $\eta$, $N$ and $f$ be as in \cref{thm:general}, and put
\[
c_\eta=\frac{\kappa\log2}{16000},\qquad
C_{\eta,N}=8\,\bigl(10000\cdot2N+5\bigr)\sup_{L\in\N}L^3\bigl(2^{-\kappa/80}\bigr)^L.
\]
Then there are families $R$ and $\Psi$ with $2N$ qubits per site that satisfy conclusions (1) to
(4) of \cref{thm:main}, with $2N$ in place of $k(\eta)$, and the following. For every $L\in\N$, all finite
$B,C,D\subset\Z^2$ with $C\subseteq\Lambda_L$ and $B\cap C=B\cap D=C\cap D=\emptyset$, and every real
$\ell\ge0$ with $\ell\le\dist(x,y)$ for all $x\in C$ and $y\in\Lambda_L\setminus(B\cup C\cup D)$,
\[
0\le\dfct{R_{\Lambda_L}}{B,C,D}\le4e^2\card C\,e^{-\ell},\qquad
0\le\dfct{\Psi_{\Lambda_L}}{B,C,D}\le\bigl(4e^2\card C+C_{\eta,N}\bigr)e^{-c_\eta\ell}.
\]
\end{corollary}
% Lean: admissibilityConstantOf, cor_admissibility_rate_general, admissibility_family (P0040/Joint.lean), admissibilityRate, defect_perturbation_explicit, admissibilityRate_pos, admissibilityRate_le_one (P0040/Admissibility.lean), explicit_families (P0040/Families.lean), star_superposedVector_dotProduct (B0122/Lattice/Superposition.lean), sum_norm_sq_superposedVector_sub_le (B0122/Lattice/Perturbation.lean), exp_neg_one_ge (B0122/Lattice/PhaseFamilies.lean)

\begin{proof}
Put $q=2^{-\kappa/80}$, so that $0<q<1$ and $q^8=r$, and $M=\sup_{L\in\N}L^3q^L$, which is finite
by the tail bounds of \cref{sec:concentration-tools} and nonnegative since the term of $L=0$ is $0$.
Thus $C_{\eta,N}=8(10000\cdot2N+5)M\ge0$, $0<c_\eta\le1$, and $c_\eta=-(\log q)/200$.

Take the families recorded in the proof of \cref{thm:general}, and let $L$, $B$,
$C$, $D$ and $\ell$ be as in the statement. By \cref{lem:box-families}(b), $R_{\Lambda_L}=R_{L,N}$
and $\Psi_{\Lambda_L}=\Psi_L$. Both defects are nonnegative (\cref{sec:entropy-sign}). By
\cref{prop:reference-defect}(e) with $c=1$, $\dfct{R_{L,N}}{B,C,D}\le4e^2\card C\,e^{-\ell}$, and
$e^{-\ell}\le e^{-c_\eta\ell}$. If $L<L_0$, then $\Psi_L=R_{L,N}$ and the claim for $\Psi$ follows.

Let $L\ge L_0$, so that $\Psi_L=\Psi_{L,N}(\kappa,G_{\eta,L},s,\sigma)$, and let
$Q=\btot{\kappa,L}(G_{\eta,L})$; as in the proof of \cref{cor:close}, $0\le Q\le Lr^L\le1/4096$, so
$\ip{\Psi_L}{\Psi_L}=(1-Q)+Q=1$ by \cref{prop:closed-form}(h) and~(k), and
$\sum_c\abs{R_{L,N}(c)-\Psi_L(c)}^2\le2Q$. Put $t=\sqrt{2Q}$; then $t^2\le4Lr^L$ and
$2t\le1/16\le e^{-1}$. We follow the proof of \cref{prop:defect-perturbation} for $k=2N$, this
$r$, $\psi=R_{L,N}$, $\varphi=\Psi_L$ and this $t$, with $\rho=q^2$, so that $\rho^4=r$ and
$\sqrt\rho=q$, and with $C_0=M$, which is admissible there because
$L^3\rho^L=(L^3q^L)\,q^L\le M\,(\sqrt\rho)^L$. That proof uses no other property of $C_0$, and its
rate is $-(\log\sqrt\rho)/200=c_\eta$. It gives
\[
\dfct{\Psi_L}{B,C,D}\le\dfct{R_{L,N}}{B,C,D}+C_{\eta,N}\,e^{-c_\eta\ell}
\le\bigl(4e^2\card C+C_{\eta,N}\bigr)e^{-c_\eta\ell}.
\qedhere
\]
\end{proof}

For the families of \cref{thm:main}, one reference family serves all targets, together with the
three bounds.

\begin{corollary}\label{cor:joint}
Let $\eta>0$. There is a family $R$ with $k(\eta)$ qubits per site such that for every
$f\colon\R\times\R\to\C$ that is continuous on $[\eta,\infty)^2$ with $\abs{f(x)}=1$ for every
$x\in[\eta,\infty)^2$ there is a family $\Psi$ with $k(\eta)$ qubits per site such that $R$ and
$\Psi$ satisfy conclusions (1) to (4) of \cref{thm:main} and the inequalities of
\cref{cor:close,cor:small-overlap,cor:rate} with $N=N_\eta$.
\end{corollary}
% Lean: cor_joint_families, admissibilityConstant_eq (P0040/Joint.lean), admissibilityConstant (P0040/Admissibility.lean), explicit_families_qubitsPerSite, qubitsPerSite_eq_blockCount, one_le_blockCount (P0040/Families.lean)

\begin{proof}
The family $R=\bfam(L\mapsto R_{L,N_\eta})$ does not depend on $f$. For every $f$, the family
$\Psi$ recorded in the proof of \cref{thm:general} for $\eta$, $N_\eta$ and $f$ satisfies
conclusions (1) to (4) with it, and the proofs of \cref{cor:close,cor:small-overlap,cor:rate} apply
to these families.
\end{proof}

The exponents of the construction satisfy the following bounds; in (b), $w_*$ bounds the
exponents of the branch weights from below, and the gap in (c) and~(d) compares the reference
term with the profile $\Fpr\kappa$.

\begin{corollary}\label{cor:exponents}
\begin{enumerate}[label=(\alph*)]
\item Let $\eta>0$. The least value of $(a+b)/(1+a+b)$ over all real $a,b\ge\eta$ is
$\kappa=(\eta+\eta)/(1+\eta+\eta)$.
\item Let $\eta>0$ and $w_*=\kappa\bigl(\frac1{10}+\frac{\kappa^2}{40}\bigr)$. Then
$\wex\kappa(g)\ge w_*$ for every $g\in\R^2$ with $g_1,g_2\ge\eta$, and
$\btot{\kappa,L}(G_{\eta,L})\le L\,2^{-w_*L}$ for every $L\in\N$.
\end{enumerate}
For $\kappa\in\R$ put $\gamma=\kappa\bigl(\frac9{10}-\frac\kappa5+\frac{\kappa^2}{40}\bigr)$; then $\frac\kappa2+\frac\kappa2-\Fpr\kappa(\frac\kappa2,\frac\kappa2)=\gamma$. In (c) and~(d), let $0\le\kappa\le1$.
\begin{enumerate}[label=(\alph*),resume]
\item If $p_1,p_2\ge0$ and $p_1+p_2\ge\kappa$, then $p_1+p_2-\Fpr\kappa(p_1,p_2)\ge\gamma$, and
$\gamma\ge29\kappa/40$.
\item If $L\in\N$, $G\subset\R^2$ is finite with $0\le\btot{\kappa,L}(G)\le1$, and $x\in\R^2$ has
$x_1,x_2\ge0$ and $\kappa\le(x_1+x_2)/(1+x_1+x_2)$, then
$\abs{\rco{\kappa,L}(G,x)}\le2^{-L(1+x_1+x_2)(\Fpr\kappa(\pj(x))+\gamma)}$.
\end{enumerate}
\end{corollary}
% Lean: cor_kappa_least, weightExponent_ge_sharp, cor_branchTotal_le, reference_gap, reference_gap_attained, referenceCoefficient_le_sharp (P0040/Concentration.lean), kappa_le (P0040/Families.lean), mem_gridPoints_ge (B0122/Analysis/Grid.lean), card_gridFamily_le (B0122/Lattice/PhaseFamilies.lean)

\begin{proof}
(a) At $a=b=\eta$ the value is $\kappa$. For $a,b\ge\eta$, $a+b\ge2\eta$ gives
$2\eta(1+a+b)\le(a+b)(1+2\eta)$, that is, $\kappa\le(a+b)/(1+a+b)$.

(b) Write $\pj(g)=(y_1,y_2)$. By (a), $y_1+y_2=(g_1+g_2)/(1+g_1+g_2)\ge\kappa\ge0$, so
$y_1^2+y_2^2\ge(y_1+y_2)^2/2\ge\kappa^2/2$ and $\wex\kappa(g)\ge w_*$. Every $g\in G_{\eta,L}$ has
$g_1,g_2\ge\eta$ and $\card{G_{\eta,L}}\le L$ (the grid bounds after \cref{def:grid}), so each of the
at most $L$ summands of $\btot{\kappa,L}(G_{\eta,L})$ is at most $2^{-w_*L}$ by
\cref{lem:exponent}(e).

(c) Put $\sigma=p_1+p_2$. Since $p_1^2+p_2^2\ge\sigma^2/2$,
$\sigma-\Fpr\kappa(p_1,p_2)\ge\varphi(\sigma)$ with
$\varphi(t)=t(1-\frac\kappa5)-\frac\kappa{10}+\frac{\kappa t^2}{40}$, and
$\varphi(\sigma)-\varphi(\kappa)=(\sigma-\kappa)\bigl(1-\frac\kappa5+\frac{\kappa(\sigma+\kappa)}{40}\bigr)\ge0$,
while $\varphi(\kappa)=\gamma$. Further $\gamma-\frac{29\kappa}{40}=\kappa(1-\kappa)(7-\kappa)/40\ge0$.
The identity before (c) is a direct computation, since $\Fpr\kappa(\frac\kappa2,\frac\kappa2)
=\kappa(\frac1{10}+\frac\kappa5-\frac{\kappa^2}{40})$.

(d) Put $Q=\btot{\kappa,L}(G)$, $d=1+x_1+x_2$ and $p=\pj(x)$. As in the proof of
\cref{lem:exponent}(h), $\abs{\rco{\kappa,L}(G,x)}\le2^{-(x_1+x_2)L}$ and $x_1+x_2=d(p_1+p_2)$, with
$p_1,p_2\ge0$ and $p_1+p_2\ge\kappa$. By (c), $\Fpr\kappa(p)+\gamma\le p_1+p_2$, and
\cref{lem:exponent}(e) gives the claim.
\end{proof}

The bound of \cref{cor:small-overlap} has the following variant, with the exponent given by the profile $\Fpr\kappa$.

\begin{corollary}\label{cor:overlap-profile}
Let $\eta>0$, and let $f\colon\R\times\R\to\C$ be continuous on $[\eta,\infty)^2$ with
$\abs{f(x)}=1$ for every $x\in[\eta,\infty)^2$. Then there are families $R$ and $\Psi$ with
$k(\eta)$ qubits per site that satisfy conclusions (1) to (4) of \cref{thm:main} and
\[
\abs{\rz ab(\Psi_{\Lambda_L};A_L,B_L,C_L)}\le\bigl(1+L\,2^{a+b}\bigr)\,
2^{-L(1+a+b)\Fpr\kappa(\pj(a,b))}
\]
for every $L\ge1$ and all real $a,b\ge\eta$.
\end{corollary}
% Lean: cor_overlap_profile, overlap_family_profile, norm_branchSum_le_profile (P0040/Joint.lean), reference_gap (P0040/Concentration.lean), explicit_families_qubitsPerSite, kappa_le (P0040/Families.lean), exponent_le (B0122/Analysis/BranchEstimates.lean), referenceCoefficient_le (B0122/Analysis/BranchConvergence.lean), norm_markedOverlap_pow_le (B0122/Analysis/CubeRootOverlapUniform.lean), renyiOverlap_superposedVector (B0122/Lattice/OverlapFormula.lean)

\begin{proof}
Take the families recorded in the proof of \cref{thm:general} for $N=N_\eta$, let $L\ge1$ and
$a,b\ge\eta$, and put $d=1+a+b$, $p=\pj(a,b)$ and $E=2^{-Ld\Fpr\kappa(p)}$. Then $a,b>0$,
$p_1,p_2\ge0$ and $p_1+p_2\ge\kappa$ by \cref{cor:exponents}(a), so $\Fpr\kappa(p)\le p_1+p_2$ by
\cref{cor:exponents}(c), and $d(p_1+p_2)=a+b$.

If $L<L_0$, the overlap is $2^{-(a+b)L}$ as in the proof of \cref{cor:small-overlap}, and
$2^{-(a+b)L}\le E$.

Let $L\ge L_0$. As in the proof of \cref{cor:small-overlap}, the overlap is the branch sum
$\bsum_{\kappa,L}(G,W)(a,b)$ with $G=G_{\eta,L}$, $\card G\le L$ and $\abs{W(g,(a,b))}\le1$. By
\cref{lem:exponent}(h), $\abs{\rco{\kappa,L}(G,(a,b))}\le2^{-Ld(\Fpr\kappa(p)+7\kappa/10)}\le E$. For $g\in G$, \cref{lem:exponent}(c)
and~(d) give $\bco{\kappa,L}(g,(a,b))=2^{-E_g}$ with $E_g\ge Ld\Fpr\kappa(p)-(a+b)$, since
$\nds\ge0$; so $0\le\bco{\kappa,L}(g,(a,b))\le2^{a+b}E$. Hence the overlap has absolute value at most
$E+L\,2^{a+b}E$.
\end{proof}

The number $k(\eta)$ of qubits per site behaves as follows.

\begin{corollary}\label{cor:size-k}
\begin{enumerate}[label=(\arabic*)]
\item For every $\eta>0$, $k(\eta)\ge8$.
\item For all $\eta,\eta'\in\R$ with $0<\eta\le\eta'$, $k(\eta')\le k(\eta)$.
\item For every $\eta\ge29/10$, $k(\eta)=8$.
\item $\eta^2k(\eta)\to16\pi/\bigl(\sqrt3\,(\log3)^2\bigr)$ as $\eta\to0$ with $\eta>0$.
\end{enumerate}
\end{corollary}
% Lean: angleBound, qubitsPerSite_eq_angleBound, denom_pos, ratio_mono, angleBound_pos, angleBound_lt_one, cor_qubitsPerSite_ge, cor_qubitsPerSite_antitone, three_rpow_ge_twentyfour, swapRatio_ge_of_ge, angleBound_twentynine, cor_qubitsPerSite_eq_eight_of_ge, three_rpow_neg_eq, tendsto_swapRatio_div, angleBound_div_eq, tendsto_angleBound_div, limit_constant, cor_qubitsPerSite_asymptotic (P0040/QubitCount.lean), qubitsPerSite_eq (B0122/Lattice/MainTheorem.lean), swapRatio_mono (B0122/Analysis/CubeRootOverlap.lean)

\begin{proof}
By \cref{thm:main}, $k(\eta)=2(\fl{\pi/\theta_\eta}+1)$ with $\theta_\eta=\sqrt{h(r_\eta)}$,
$h(x)=\frac34x^2/(1-x+x^2)$ and $r_\eta=\swr(\eta)^2$, and $1-x+x^2=(x-\frac12)^2+\frac34>0$.

(1) By \cref{prop:argument-bound}(b) and~(c), $0<\swr(\eta)<1$, so $0<r_\eta<1$ and $\theta_\eta>0$.
Since $1-r_\eta+r_\eta^2-\frac34r_\eta^2=(1-r_\eta/2)^2>0$, $\theta_\eta<1$, so
$\pi/\theta_\eta>3$ and $k(\eta)\ge8$.

(2) For $0\le x\le x'\le1$,
$x'^2(1-x+x^2)-x^2(1-x'+x'^2)=(x'-x)\bigl(x+x'(1-x)\bigr)\ge0$, so $h(x)\le h(x')$. By
\cref{prop:argument-bound}(b) and~(c), $0<\swr(\eta)\le\swr(\eta')<1$, so
$\theta_\eta\le\theta_{\eta'}$, and the floor of $\pi/\theta$ is nonincreasing in $\theta>0$.

(3) Since $3^{29}\ge24^{10}$, $3^{29/10}\ge24$, so
$\swr(29/10)\ge(1-\frac1{24})/(1+\frac1{24})=\frac{23}{25}$. By the monotonicity of $h$ in (2),
$\theta_{29/10}^2\ge h\bigl(\frac{529}{625}\bigr)=\frac{839523}{1359364}>\bigl(\frac{3.1416}4\bigr)^2
>\bigl(\frac\pi4\bigr)^2$. Hence $\fl{\pi/\theta_{29/10}}\le3$ and $k(29/10)\le8$, and (2) and (1)
give $k(\eta)=8$ for $\eta\ge29/10$.

(4) Write $\lambda=\log3$. Since $t\mapsto e^{-\lambda t}$ has derivative $-\lambda$ at $0$,
$\swr(\eta)/\eta\to\lambda/2$ and $\swr(\eta)\to0$ as $\eta\to0^+$. Hence
\[
\frac{\theta_\eta}{\eta^2}=\sqrt{\frac{\frac34\bigl(\swr(\eta)/\eta\bigr)^4}
{1-\swr(\eta)^2+\swr(\eta)^4}}\to\gamma=\frac{\sqrt3}8\lambda^2>0.
\]
With $x=\pi/\theta_\eta$, $2\eta^2x\le\eta^2k(\eta)\le2\eta^2x+2\eta^2$, and
$2\eta^2x=2\pi(\theta_\eta/\eta^2)^{-1}\to2\pi/\gamma=16\pi/(\sqrt3\lambda^2)$.
\end{proof}

The exact least value of $\arg\Zom$ on $[\eta,\infty)^2$ gives the following number of qubits per
site.

\begin{corollary}\label{cor:minimal}
For $\eta\in\R$ put $\alpha_\eta=\arctan\bigl(\sqrt3\,r_\eta/(2-r_\eta)\bigr)$, with
$r_\eta=\swr(\eta)^2$ as in \cref{thm:main}.
\begin{enumerate}[label=(\arabic*)]
\item For every $t\in\R$, $\swr(t)=\tanh(t\log3/2)$.
\item Let $\eta>0$ and let $a,b\in\R$ with $a\ge\eta$ and $b\ge\eta$. Then
$\alpha_\eta\le\arg\Zom(a,b)$, and $\arg\Zom(\eta,\eta)=\alpha_\eta$.
\item Let $\eta>0$, and let $f$ be as in \cref{thm:main}. Then there are families $R$ and $\Psi$
with $2(\fl{\pi/\alpha_\eta}+1)$ qubits per site that satisfy conclusions (1) to (4) of
\cref{thm:main}, with $2(\fl{\pi/\alpha_\eta}+1)$ in place of $k(\eta)$.
\item $2(\fl{\pi/\alpha_1}+1)=26$, and \cref{cor:integer} holds with $26$ in place of $28$.
\end{enumerate}
\end{corollary}
% Lean: minimalArgument, swapRatio_eq_tanh, arg_one_add_mul_eq_arctan, arg_cubeRootOverlap_eq_arctan, cor_minimal_argument, minimalArgument_pos, minimal_hypothesis, thm_phase_approximation_minimal, sin_arg_one_add_mul_sq, arg_one_add_mul_mem, sin_pi_div_thirteen_le, sin_pi_div_twelve_ge, minimalArgument_one_bounds, cor_minimal_count_one, pi_lt_thirteen_mul_arg, cor_integer_replica_phases_minimal (P0040/QubitCount.lean), thm_general (P0040/Theorems.lean), exists_phase_families, exists_continuous_circle_extension (B0122/Lattice/MainTheorem.lean), cubeRootOverlap_eq, swapRatio_mono, swapRatio_one (B0122/Analysis/CubeRootOverlap.lean)

\begin{proof}
(1) Put $u=t\log3/2$, so that $3^{-t}=e^{-2u}$; multiplying numerator and denominator of
$\swr(t)$ by $e^u$ gives $(e^u-e^{-u})/(e^u+e^{-u})=\tanh u$.

(2) For $r<2$, $\Re(1+\om r)=1-r/2>0$ and $\Im(1+\om r)=\sqrt3r/2$ by
\cref{prop:argument-bound}(e), so $\arg(1+\om r)=\arctan\bigl(\sqrt3r/(2-r)\bigr)$. By
\cref{prop:argument-bound}(b), (c) and~(e), $\Zom(a,b)=\cpl(a)\cpl(b)(1+\om r)$ with
$\cpl(a)\cpl(b)>0$ and $r=\swr(a)\swr(b)\in[r_\eta,1)$, and multiplication by a positive number does
not change the argument. Since $x\mapsto\sqrt3x/(2-x)$ is increasing on $[0,2)$ and the arctangent is
increasing, $\alpha_\eta\le\arg\Zom(a,b)$, with equality for $a=b=\eta$.

(3) Since $r_\eta>0$, $\alpha_\eta>0$. With $N=\fl{\pi/\alpha_\eta}+1$, $\pi<N\alpha_\eta\le
N\arg\Zom(a,b)$ for all $a,b\ge\eta$ by (2), and \cref{thm:general} applies.

(4) By \cref{prop:argument-bound}(b), $r_1=\frac14$, so $\alpha_1=\arg(1+\om/4)$. Its real and
imaginary parts are nonnegative, so $0\le\alpha_1\le\pi/2$, and
$\sin^2\alpha_1=\frac34r_1^2/(1-r_1+r_1^2)=\frac3{52}$ by \cref{prop:argument-bound}(e). From
$3.1415<\pi<3.1416$ and the Taylor bounds of the sine in Mathlib, $\sin(\pi/13)\le0.2395$ and
$\sin(\pi/12)\ge0.2572$, and $0.2395^2<\frac3{52}<0.2572^2$. As the sine is increasing on
$[0,\pi/2]$, $\pi/13<\alpha_1\le\pi/12$, so $\fl{\pi/\alpha_1}=12$. By (2), $\pi<13\alpha_1\le
13\arg\Zom(a,b)$ for all $a,b\ge1$, and the proof of \cref{cor:integer} in \cref{sec:assembly}
with $N=13$ in place of $14$ gives the last claim.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{cor:integer,thm:main,thm:general} they are declarations of batch
\texttt{B0122} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake
project \texttt{papers/P0040/lean} of \cite{li2026math}, which restates them; for
\cref{rem:single-term,cor:not-invariant,prop:closed-form,prop:reference-defect} and the numbered statements of \cref{sec:consequences}
they are declarations of that Lake project and of batch \texttt{B0122};
for all other numbered statements they are declarations of batch \texttt{B0122}, including its
copies of files of batch \texttt{B0077}, and for \cref{def:rpow,def:phase-families} also of
Mathlib.

A path such as \texttt{B0122/Statements/Main.lean} denotes the file
\path{batches/B0122/B0122/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0122}, and the names in it are relative to the namespace \texttt{B0122}. Batch
\texttt{B0122} contains, in its directory \texttt{batches/B0122/B0077}, unchanged copies of those
files of batch \texttt{B0077} of \cite{clarelab2026math} that its files import directly or
indirectly; a path such as \texttt{B0077/Statements/Main.lean} denotes the file
\path{batches/B0122/B0077/Statements/Main.lean} of \cite{clarelab2026math} at the same commit, and
the names in it are relative to the namespace \texttt{B0077}. A path such as
\texttt{P0040/Theorems.lean} denotes the file \path{papers/P0040/lean/P0040/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0040}. A path such as
\path{Mathlib/Analysis/Matrix/HermitianFunctionalCalculus.lean} denotes that file of Mathlib at the
commit recorded in \path{papers/P0040/lean/lake-manifest.json}.

\input{leanmap}

\end{document}